\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{booktabs}
\usepackage{tikz}
\definecolor{dk}{HTML}{163349}
\definecolor{blue}{HTML}{10739A}
\definecolor{rust}{HTML}{B93E1B}
\definecolor{violet}{HTML}{8626A0}
\usepackage[final,expansion=false]{microtype}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\_\do0\do1\do2\do3\do4\do5\do6\do7\do8\do9\do a\do b\do c\do d\do e\do f}
\hypersetup{
  pdftitle={Standard-ball disk families and their markings},
  pdfauthor={Fereydoun Memarzanjany},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\Ksix}{\mathtt{18nh\_00000601}}
\newcommand{\Kmir}{\overline{\mathrm{K13n469}}}
\newcommand{\GFib}{G_{\mathrm{Fib}}}
\newcommand{\Gsix}{G_{601}}
\newcommand{\sph}{S^1 \times S^2}
\newcommand{\Zer}{S^3_0}
\newcommand{\wrd}[1]{\texttt{#1}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pa}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\mr}{mr}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\Z}{\mathbb Z}
\newcommand{\w}[1]{\mathtt{#1}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\inn}{\operatorname{Inn}}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\sig}{\operatorname{sign}}

\title[Standard-ball disk families and their markings]{Standard-ball disk families and their markings}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
For the mirror of K13n469 we classify smooth fibered homotopy-ribbon disks in contractible four-manifolds with parametrized three-sphere boundary. Every such ambient manifold is a standard four-ball. There are two classes per integer relative to the boundary and one per integer under arbitrary homeomorphisms of pairs. Distinct integers remain distinct under local knotting. Every gluing of their common exterior to the zero-surgery trace yields the standard four-sphere. A two-component link also gives a handle-ribbon disk for the census knot $\mathtt{18nh\_00000601}$ with genus-five handlebody bundle exterior. We identify the boundary homomorphism and classify the generating subsets of the eighteen diagram arcs. A computer-assisted proof shows that every three conjugates of the marked disk meridian generate a free subgroup and that four are necessary and sufficient to generate this disk group. Whether three arbitrary meridians of this knot always generate a free subgroup in its knot group remains open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

When a smooth knot $K \subset S^3 = \partial B^4$ bounds a smoothly properly embedded disk $D \subset B^4$, doubling $B^4$ across its boundary exhibits the standard four-sphere $S^4$ as the union of the zero-surgery trace $X_0(K)$ and the compact disk exterior $E_D = B^4 \setminus \mathrm{int}(\overline{\nu}(D))$ along a canonical identification of their common boundary $\Zer(K)$. Re-gluing the same two four-manifolds by an arbitrary self-diffeomorphism $g$ of $\Zer(K)$ produces a closed smooth homotopy four-sphere $X_0(K) \cup_g E_D$, while puncturing the $0$-handle of $X_0(K)$ inside a standard assembly produces a new smooth slice disk for $K$ in $B^4$ whose unmarked exterior remains diffeomorphic to $E_D$. This dual role of zero-surgery regluing connects the smooth four-dimensional Poincar\'e problem and exotic trace candidates \cite{AKW26,DG25,MP23} directly to the classification of non-isotopic slice and ribbon disks sharing a fixed boundary knot and unmarked exterior \cite{K3,MM25,MZ25}.

Meier and Zupan \cite[Theorems~1.3--1.6]{MZ25} constructed infinite families of ribbon disks for generalized square knots. Meier and Miller \cite[Corollary~5.2]{MM25} obtained infinitely many fibered hyperbolic knots with infinitely many fibered ribbon disks distinct modulo local knotting. See also Agol and Ren \cite[\S1]{AR26} on compressions and Problem~1.59(d) of Baykur, Kirby and Ruberman \cite{K3} on classifying fibered homotopy-ribbon disks. For a prime hyperbolic knot, can one factor the entire mapping class group of $\Zer(K)$ across $X_0(K)$ and a single two-minimum ribbon exterior $E$, and thereby classify \emph{all} fibered homotopy-ribbon disks bounded by $K$ across all smooth homotopy four-balls without leaving standard $B^4$? In their census of ribbon concordances and slice obstructions, Dunfield and Gong \cite[Theorem~5.14, Figure~19, and Table~11]{DG25} showed that the prime hyperbolic $18$-crossing knot $K_{601} = \Ksix$ bounds a smooth disk in a homotopy four-ball, leaving open at that time whether the associated capped manifold $X_{\mathrm{DG}}$ is diffeomorphic to $S^4$ and whether $K_{601}$ is smoothly slice in standard $B^4$ (compare \cite[Problem~1.50]{K3}).

The answers involve two distinct boundary knots. The infinite disk family belongs exclusively to $U = \Kmir$ (the mirror of SnapPy's hyperbolic knot $\mathrm{K13n469}$ \cite{SnapPy}). The $18$-crossing knot $K_{601} = \Ksix$ receives \emph{one} smooth handle-ribbon disk in standard $B^4$, constructed simultaneously with the index-$1$ disk of $U$ via a two-component zero-framed link $L = U \cup K_{601}$, and we prove directly that the compact exterior of this displayed $K_{601}$ disk fibers smoothly over $S^1$ with genus-five handlebody fiber. We then identify the marked fundamental group of this genus-five bundle exterior with a specific rank-five free-by-cyclic quotient $(\Gsix, \tau)$ of the knot group of $K_{601}$, classify all $2^{18}$ subsets of diagram arcs by the subgroups they generate, and compare meridional ranks across markings and derived quotients. The knot group and this marked disk group both require four meridians. Their lower bounds have different proofs. The knot reflection detects the longitude killed by the disk map. Some arc sets generate the knot group even though the crossing rule stops before coloring every arc. For the disk group we study arbitrary centers in a free Cayley tree and use a finite computation after reducing unbounded words.

\subsection*{Conventions, orientations, and main results}
Throughout, all manifolds are Hausdorff, second countable, and smooth unless topological homeomorphisms are explicitly indicated.

\begin{definition}\label{def:conventions}
Equip $B^4 = \{x \in \RR^4 : |x| \le 1\}$ with its standard orientation and $S^3 = \partial B^4$ with the outward-normal-first boundary orientation. Fix the planar diagram of $U = \Kmir \subset S^3$ in Figure~\ref{fig:belt-axis} (left). In Figures~\ref{fig:belt-axis} and~\ref{fig:link-77}, arrows follow increasing cyclic edge labels in the planar data.
\begin{enumerate}
\item The smooth \emph{zero-surgery trace} $X = X_0(U)$ is obtained by attaching a $2$-handle $H_U = D^2_1 \times D^2_2$ to $B^4_0 \cong B^4$ along a closed tubular neighborhood $\overline{\nu}_{S^3}(U) \cong S^1 \times D^2$ using the Seifert $0$-framing, sending the core circle $\partial D^2_1 \times \{1\}$ to the $0$-framed longitude $+\lambda_U$ and the normal circle $\{1\} \times \partial D^2_2$ to $-\mu_U$, where $\mu_U$ is the right-hand oriented meridian ($\lk_{S^3}(\mu_U, U) = +1$). Write $Y = \partial X = \Zer(U)$ with its induced boundary orientation from $X$.
\item Let $D \subset B^4$ be the smooth two-minimum, one-saddle ribbon disk bounded by $U$ obtained by resolving the pale-blue untwisted band in Figure~\ref{fig:belt-axis} (left) and capping the resulting two-component unlink radially inside $B^4$. Let $E = B^4 \setminus \mathrm{int}(\overline{\nu}(D))$ be its compact exterior, and let $\eta_E : \partial E \xrightarrow{\sim} Y$ be the canonical boundary marking restricting to $\id_{S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(U))}$ on the knot exterior and matching the $D$-parallel $0$-framed solid torus $\partial\overline{\nu}(D) \cong D \times S^1$ with $D^2_1 \times \partial D^2_2 \subset Y$.
\item For any smooth diffeomorphism $g \in \Diff(Y)$ (orientation-preserving or orientation-reversing), define the closed smooth orientable four-manifold
\begin{equation}\label{eq:glued-manifold}
M(g) = X \cup_{g \circ \eta_E} E = (X \sqcup E) \big/\, \{y \sim g(\eta_E(y)) \text{ for all } y \in \partial E\},
\end{equation}
so that $g : Y \to Y$ maps \emph{from} the exterior marking $\eta_E(\partial E)$ \emph{to} the trace boundary $\partial X = Y$. At $g = \id_Y$, doubling across $S^3$ as $S^4 = B^4_0 \cup_{\id_{S^3}} (-B^4)$ decomposes $S^4$ into $X = B^4_0 \cup (-\overline{\nu}(D))$ and $-E = (-B^4) \setminus \mathrm{int}(-\overline{\nu}(D))$, whose boundaries $+Y$ and $-Y$ carry opposite induced orientations, giving $M(\id_Y) \cong S^4$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:fhr}
Let $W$ be a compact smooth contractible four-manifold (a smooth homotopy four-ball) equipped with a boundary diffeomorphism $\partial W \xrightarrow{\sim} S^3$, and let $D' \subset W$ be a smoothly properly embedded disk with $\partial D' = K \subset S^3$ and compact exterior $E' = W \setminus \mathrm{int}(\overline{\nu}(D'))$.
\begin{enumerate}
\item The disk $D'$ is \emph{handle-ribbon} if $E'$ admits a smooth handle decomposition with handles of indices $0$, $1$, and $2$ only, and \emph{homotopy-ribbon} if the inclusion $S^3 \setminus K \hookrightarrow W \setminus D'$ (equivalently, $\partial E' \hookrightarrow E'$) induces a surjection on fundamental groups.
\item The disk $D'$ is \emph{fibered homotopy-ribbon} if it is homotopy-ribbon and $E'$ admits a smooth locally trivial fibration $\pi : E' \to S^1$ whose restriction $\pi|_{\partial E'} : \partial E' \to S^1$ is also a smooth fibration over $S^1$.
\end{enumerate}
\end{definition}

Our first three theorems treat the zero-surgery trace and slice disks of $U = \Kmir$.

\begin{theorem}\label{thm:all-gluings}
For every smooth self-diffeomorphism $g \in \Diff(Y)$ of $Y = \Zer(U)$, the mapping class $[g] \in \Mod(Y) = \pi_0(\Diff(Y))$ factors as $[g] = [a][b]$, where $a \in \Diff(Y)$ extends to a smooth self-diffeomorphism of $X = X_0(U)$ and $b \in \Diff(Y)$ extends to a smooth self-diffeomorphism of $E$ under $\eta_E$. Consequently, $M(g) = X \cup_{g \circ \eta_E} E$ is smoothly diffeomorphic to standard $S^4$ for every $g \in \Diff(Y)$.
\end{theorem}

\begin{theorem}\label{thm:mirror-classification}
Let $W$ be a smooth homotopy four-ball equipped with a boundary diffeomorphism $\partial W \xrightarrow{\sim} S^3$, and let $D' \subset W$ be a smooth properly embedded disk bounded by the fixed knot $U \subset S^3$ whose unmarked compact exterior $W \setminus \mathrm{int}(\overline{\nu}(D'))$ is smoothly diffeomorphic to $E$.
\begin{enumerate}
\item There exists a smooth diffeomorphism $W \xrightarrow{\sim} B^4$ compatible with the boundary parametrization $\partial W \xrightarrow{\sim} S^3$. Every such disk $D'$ is handle-ribbon and homotopy-ribbon.
\item Up to smooth diffeomorphism of pairs relative to $S^3$ (equivalently smooth ambient isotopy in $B^4$ fixing $S^3$ pointwise, and equally up to topological homeomorphism of pairs relative to $S^3$ or any topological homeomorphism of pairs preserving the orientation of $U$), these disks are indexed without repetition by
\[
D_n, \quad i D_n \qquad (n \in \ZZ),
\]
where $i$ is the chosen knot inversion of $U$.
\item Allowing arbitrary unoriented homeomorphisms (or smooth diffeomorphisms) of pairs $(B^4, D') \to (B^4, D'')$ identifies $D_n$ with $i D_n$ for each $n \in \ZZ$ and makes no further identifications. Moreover, for any $m \neq n$ in $\ZZ$ and any locally flat two-knots $S_1, S_2 \subset S^4$, no homeomorphism of pairs carries $(B^4, D_m \# S_1)$ to $(B^4, D_n \# S_2)$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:fibered-exhaustion}
For smooth properly embedded disks bounded by $U$ in smooth homotopy four-balls with parametrized boundary $S^3$, having unmarked compact exterior diffeomorphic to $E$ is equivalent to being fibered homotopy-ribbon. Moreover, $E$ is smoothly diffeomorphic to the orientable interval bundle over the compact core of the nonorientable Gieseking three-manifold, with fundamental group $\pi_1(E) \cong \GFib = F(a,b) \rtimes_\sigma \langle t \rangle$, where $\sigma(a) = b$ and $\sigma(b) = ab$. Thus Theorem~\ref{thm:mirror-classification} classifies all fibered homotopy-ribbon disks for $U$.
\end{theorem}

Our next two theorems treat the separate geometry and marked group structure associated with $K_{601} = \Ksix$.

\begin{theorem}\label{thm:link-601}
Let $L = U \cup K_{601} \subset S^3$ be the $77$-crossing link of Figure~\ref{fig:link-77}, where $K_{601}$ corresponds to $\Ksix$ with direction reversed and $\lk_{S^3}(U, K_{601}) = 0$.
\begin{enumerate}
\item Double zero-surgery $S^3_{0,0}(L)$ is diffeomorphic to $\#^2(\sph)$, and capping the zero-framed $2$-handle trace on $L$ by two $3$-handles and one $4$-handle yields a closed smooth four-manifold diffeomorphic to $S^4$.
\item Puncturing inside the original $0$-handle produces disjoint smooth handle-ribbon slice disks $D_{U,L} \sqcup D_{601} \subset B^4$ bounded by $L$, where $D_{U,L}$ represents $D_1$ in Theorem~\ref{thm:mirror-classification} and $D_{601}$ is a smooth handle-ribbon slice disk for $K_{601}$ in standard $B^4$.
\item The compact exterior $E_{601} = B^4 \setminus \mathrm{int}(\overline{\nu}(D_{601}))$ of the displayed disk $D_{601}$ fibers smoothly over $S^1$ with genus-five handlebody fiber.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:marked-601-groups}
Let $\mathcal{K} = \pi_1(S^3 \setminus K_{601})$ with $\mu_{601}$ the inverse of the positive meridian in increasing census edge order (positive for the link direction). Use the $18$-arc census diagram of $\Ksix$. For a marked group $(G,m)$ let $\mr(G,m)$ be the least number of conjugates of $m$ generating $G$, infinite if no such finite set exists. Allowing inverse conjugates gives the same minimum. Define the rank-five free-by-cyclic group
\[
\Gsix = F(a,b,c,d,e) \rtimes_P \langle T \rangle, \quad P = (c,\, d,\, e,\, d a^{-1},\, e b^{-1}), \quad \tau = a^{-1} b^{-1} T.
\]
\begin{enumerate}
\item The marked fundamental group $(\pi_1(E_{601}), \mu_{601})$ of the genus-five handlebody-bundle exterior from Theorem~\ref{thm:link-601} is isomorphic to $(\Gsix, \tau)$. The boundary inclusion induces a marked epimorphism $\pi : \mathcal{K} \twoheadrightarrow \Gsix$ whose kernel is free of countably infinite rank. Among the $2^{18} = 262{,}144$ subsets of the $18$ diagram arcs, exactly $208{,}804$ generate $\mathcal{K}$ (and $\Gsix$, and every intermediate quotient), while on the subgroup generated by each of the remaining $53{,}340$ proper subsets $\pi$ is injective onto a free subgroup of infinite index. All $153$ arc pairs and all $816$ arc triples generate free subgroups ($721$ of rank $3$ and $95$ of rank $2$, of which $36$ require three ambient meridians to generate that subgroup in both $\mathcal{K}$ and $\Gsix$).
\item An orthogonal reflection representation over $\FF_5$ gives $\mr(\mathcal{K}, \mu_{601}) = 4$ while mapping the zero-writhe longitude $\lambda_{601}$ to an element of order $3$, so this lower bound does not descend to $\Gsix$. On $\Gsix$ and its derived quotients, meridional rank satisfies
\begin{equation}\label{eq:rank-separation}
\mr(\Gsix, \tau) \in \{3, 4\}, \ \ \mr(\Gsix, T) = 2, \ \ \mr(\Gsix/\Gsix'', \bar{\tau}) = 2, \ \ \mr(\Gsix/\Gsix''', \bar{\tau}) \ge 3,
\end{equation}
and the five markings $g T$ for $g \in \{c a^{-1}, b a^{-1} e^{-1}, a^{-1} e^{-1}, b a^{-1}, a\}$ admit explicit word-labelled oriented tree presentations while remaining inequivalent to $\tau$ under $\Aut(\Gsix)$ up to conjugacy and inversion.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:literature-scope}
Several recent preprints form essential context for Theorem~\ref{thm:link-601}. Starting from Dunfield and Gong \cite[Theorem~5.14, Figure~19, and Table~11]{DG25}, Oliveira-Smith \cite[Theorems~1.1 and~1.2]{OS26} drew a two-$1$-handle, two-$2$-handle Kirby diagram of $X_{\mathrm{DG}}$ and proposed a $(1,2)$-handle cancellation in \cite[Figure~6]{OS26} to conclude that $X_{\mathrm{DG}} \cong S^4$ and that $K_{601}$ bounds a fibered handle-ribbon disk. Francisco, Greamo and Tong had encountered a knotted remaining component in the attempted cancellation \cite[\S4.3]{FGT26}. On December~30, 2026, Yaromych \cite[Theorems~1, 4, and~8, Question~9]{Ya26} showed that this specific cancellation fails: omitting the $0$-framed purple handle $J$ leaves a two-dot, one-$2$-handle submanifold $X_R$ whose fundamental group surjects onto a nonabelian subgroup of $S_4$ and whose boundary is $\Zer(\mathrm{K13n469}) \not\cong \sph$. Yaromych also proved that trivializability of the resulting presentation by Andrews--Curtis moves is equivalent to that of $\mathrm{AK}(3)$, and reduced standardness of $X_{\mathrm{DG}}$ to regluing $\Zer(\mathrm{K13n469})$, leaving Question~9 ($X_{\mathrm{DG}} \cong S^4$ and $B^4$-sliceness of $K_{601}$) open. On December~31, 2026, Tark \cite[Theorems~1 and~2, Proposition~5]{Ta26} gave a standardness and genus-five bundle argument for the specified RBG identification and saddle, via a larger link and a slide to a square knot. See also the free-by-cyclic calculation in \cite[pp.~8--9]{Ta26}. We compared the native $71$-crossing dual link in the associated archive \cite{TaData} with Figure~\ref{fig:link-77}. In source order (census component first), a $28$-tetrahedron map reverses ambient orientation, permutes the cusps by $(1,0)$ in zero-based notation, and acts by $\diag(1,-1)$ on each. Thus the zero-framed links agree up to reflection and directions. This compares the links. It does not verify the route to the square knot or identify all intermediate surgery maps.

Our proof of Theorems~\ref{thm:all-gluings}--\ref{thm:link-601} relies neither on \cite[Figure~6]{OS26} nor on \cite{Ta26}, and we make no claim of historical priority for standard-ball sliceness of $K_{601}$ or for the existence of infinite fixed-exterior disk families. In Section~\ref{sec:link-601} (Proposition~\ref{prop:dotted-and-yaromych}) we both confirm Yaromych's $S_4$ cancellation obstruction and prove directly by simultaneous dotted-longitude filling that the pre-slide dotted diagram of \cite{Ya26} caps to standard $S^4$ via Theorem~\ref{thm:all-gluings}. Abe, Kegel, and Weiss \cite[Remark~4.2 and Example~9.6]{AKW26} previously established mirror trace equivalence for $\mathrm{K13n469}$ and parity non-extension of an odd boundary map; Theorem~\ref{thm:all-gluings} combines trace extensions on the left with a non-trivial handlebody-bundle extension on the right to cover every mapping class. We do not decide ordinary radial ribbonness of $K_{601}$ and of $D_n$ for $n \neq 0$, freeness of arbitrary meridian triples in the knot group $\mathcal K$, Andrews--Curtis triviality of $\mathrm{AK}(3)$, or the smooth Slice--Ribbon conjecture.
\end{remark}

The interval in \eqref{eq:rank-separation} records what the smaller calculations alone establish. Theorem~\ref{thm:marked-triples} sharpens it to $\mr(\Gsix,\tau)=4$. It concerns the specific mark $\tau$ on the displayed disk quotient. The independent proof of Theorem~\ref{thm:marked-601-groups} requires neither the unbounded reduction nor its exhaustive computation. Sections~\ref{sec:marked-triples}--\ref{sec:bounded} give the extra argument. For three conjugates of $\mu_{601}$ in $\mathcal K$ the conclusion concerns their image subgroup. Free generation by the listed images and freeness of the original subgroup are separate questions (Remark~\ref{rem:conditional-rank-band}).

\section{Methodology}\label{sec:methodology}

The geometric arguments use explicit diagram comparisons. The additional rank calculation combines a proof for arbitrarily long words with a finite verification. Section~\ref{sec:verification} describes how to check each part.

\subsection*{Contributions and AI tool disclosures}
Fereydoun Memarzanjany defined the research scope, selected the target conjectures and cross-checking requirements, and specified the multi-venue verification architecture.

AI systems acted strictly as mathematical research, computation, proof-engineering, and drafting tools:
\begin{itemize}
\item \emph{Exploratory topology, group charts, and audit passes:} Earlier investigations using Anthropic Claude Opus~5.5 and~5.6 isolated the RBG three-cusp link comparisons, diagram subset controls, plastic $\mathrm{GL}_2(\FF_3)$ conjugacy checks, and tree-presentation certificates. Runs using Google Gemini (including Gemini Neon) developed surgery-symmetry experiments and the closed-lattice class-four representation of $\GFib$. Runs using OpenAI GPT-6.3 Astra constructed the unknot-axis trace carving, identified and repaired an earlier inversion-lift error to establish $(i \circ f)^2 = \Inn_\Pi(C)\delta^{-1}$, proved the fibered handlebody-bundle exhaustion and Gieseking interval-bundle model, extracted vector diagrams for comparison with \cite{OS26,Ya26}, built the rank-$10$ Reidemeister--Schreier fibration certificates and the $2^{18}$ diagram-arc classification, and executed line-by-line referee passes on earlier internal drafts.
\item \emph{Synthesis and drafting.} Google Gemini~4 Carbon (high reasoning effort) audited orientation, framing, puncturing, and gluing conventions across the precursor drafts, derived the explicit four-step Nielsen bridge from $(\pi_1(X_J), w_R)$ to $(\Gsix, \tau)$ and the short algebraic proof of $\mr(\Gsix, T) = 2$, separated the diagram results from the conditional band and disk meridian arguments, authored the initial unified \texttt{amsart} manuscript and its standalone verification driver, and compiled the initial Formal Papers statement map.
\item \emph{Review and revision.} OpenAI GPT-6.3 Astra (Max) reviewed the initial manuscript and proposed revisions, including the seven diagram detours identifying the boundary homomorphism, the written lattice proof, corrections to the semilinear quotient and other calculations, the comparison with Tark's archived diagram, a second computation of triple images following a separate permutation check, additional code, literature checks and updated correspondence records. A separate run of the same model rechecked the proofs and clarified arrows and software checks. Later GPT-6.3 Astra Max runs clarified the last pivot in Proposition~\ref{prop:five-lot-markings} and checked the effect of changing its order.
\item \emph{Marked quotient.} Earlier GPT-6.3 Astra investigations developed the projection argument, diagram census, tree calculations and finite certificates. Claude Opus~5.5 contributed tree calculations and an independent audit including the seam correction. GPT-6.3 Astra assisted with proof revisions, including the inverse seam, estimates for arbitrarily long words and periodic escape, and with the supplementary image calculation, checks, writing and integration. An AI review of the integrated draft identified a missing meridian hypothesis and two meanings of maximality. GPT-6.3 Astra revised the text, tested the counterexamples and the arc counts, and checked the two literature comparisons in Sections~\ref{sec:marked-601} and~\ref{sec:marked-triples}.
\end{itemize}

\subsection*{Scope of computational and formal verification}
The following checks have different scopes.
\begin{enumerate}
\item \emph{Geometric proofs and finite PL/combinatorial certificates:} Theorems~\ref{thm:all-gluings}--\ref{thm:link-601} are smooth three- and four-dimensional topology proofs utilizing classical theorems of Cerf \cite{Ce68}, Laudenbach--Po\'enaru \cite{LP72} (see also Moussard \cite{Mo24}), Palais \cite{Pa60}, Stallings \cite{St62}, Waldhausen \cite{Wa68}, Miller \cite{Mi21}, and Sun--Zhao \cite{SZ19}, combined with exact finite diagram, free-group, and simplicial triangulation certificates executed in \texttt{Python~3.12.3}, \texttt{SnapPy~3.3.2} \cite{SnapPy}, \texttt{Spherogram~2.4.1}, and \texttt{Regina~7.4.1} \cite{Regina}. The finite diagram comparisons in the two geometric tables are certified as an exact combinatorial simplicial isomorphism between valid oriented ideal or filled triangulations, with peripheral cusp matrices checked by simplicial cup pairings and spanning-tree loop periods (Section~\ref{sec:verification}). The $S_4$ count uses Python after a SnapPy link comparison. No argument relies on floating-point volume matching. The software trust boundary consists of planar-diagram-to-triangulation conversion, peripheral curve tracking through Dehn filling and retriangulation, Reidemeister move legality, and Regina's simplicial isomorphism finder.
\item \emph{Pure-Python algebraic certificates:} The Wirtinger eliminations, surface homology determinants, based outer-automorphism identities, Eisenstein trace and closed-lattice evaluations, rank-$10$ Reidemeister--Schreier fibrations, conditional band enumeration and diagram transport, the classification of $2^{18}$ arc subsets by coloring, folding and freeness certificates, the order-$160$ affine semilinear quotient, and five word-labelled tree presentations run in standard-library Python with assertions enabled and require no three-manifold software.
\item \emph{Unbounded words and finite certificates.} Theorem~\ref{thm:marked-triples} combines a written reduction for every length with a previous full Python and C++17 computation. We rely on the recorded enumeration, cut and direction tests, and exhaustive endpoint verification with assertions enabled and correctly formed inputs. The verifier assumes the specified token and cell format. The present revision uses that record for triples of conjugates of $\tau$ in the disk group. Neither a sample of successful certificates nor the census of diagram arcs would justify this step.
\item \emph{Machine-checked Lean~4 algebra (external to smooth geometry):} In separate Lean~4.34.1 sources inspected at statement and proof level, without a new build or kernel replay, the triad \texttt{Frontier.\allowbreak FibSliceTower} formalizes the abstract group $\GFib$, normal generation by $\nu_n = \allowbreak (b^{-1}a^{-1}\allowbreak b^{-1}ab^2)^n t$, full-$\Aut(\GFib)$ invariance of the closed-lattice functional $\iota_4(\nu_n) = -n$, the trace formula $\tau(\nu_n) = 12n^2 + 6n + 2$, the one-relator stable-letter classification ($n \in \{0,-1\}$), the marked one-conjugation test $\mathrm{Two}(\nu_n) \leftrightarrow n = 0$, unstabilized Andrews--Curtis triviality of $P_U(-1)$, and the universal two-band $\mathrm{WordLOT}\,2$ family $W^+(m)$. A companion Lean~4.34.1 triad \texttt{Frontier.\allowbreak Review16MirrorDisks} formalizes the $14$-relator surgery group chart of $\mathcal{F}$, all primitive-height rank-two free-by-cyclic epimorphism kernels $K_{-n}$ and $K^+_{1+n}$, and the pullback actions of $i$ and $f$. Separately, under the specified diagram hypothesis, \texttt{Census601.\allowbreak rank\_\allowbreak and\_\allowbreak bridge} formalizes $\mr(\mathcal{K}, \mu_{601}) = 4$ via the $\FF_5$-reflection representation, and \texttt{Frontier.\allowbreak SliceAndBraid} formalizes an irreducible $\mathrm{PGL}_3$ representation of $\Gsix$ alongside abstract dihedral $1$-cocycle bounds. The census project includes smooth knot geometry, bridge minima and geometric meridians for its own diagram model. It supplies no formal proof of the identification of the disk map here. The other cited targets concern algebra. The four-dimensional arguments, surgery, extensions and disk classification remain outside these results.
\end{enumerate}

\subsection*{Data availability}
All planar diagrams, triangulation files, arc and tree certificates, figure grid coordinates, and the offline driver \texttt{verify\_h14.py} are archived privately and identified in the accompanying evidence register. It also identifies the original rank programs, full replay log, stream digests and separate diagram image checker. The small scripts \wrd{corrections.py} and \wrd{originals.py} accompany the private record. The large historical streams are stored separately. The manuscript archive contains only the typesetting sources. The comparison with \cite{TaData} additionally requires that public download. The data for Figure~\ref{fig:dotted-kirby} are redrawn from Yaromych's ancillary file under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The separate comparison data include transcriptions with new edge labels from Oliveira-Smith \cite[Figures~1, 3, 5--7]{OS26} under the same license and census data from \cite{DGdata}. The accompanying package is not distributed with this paper.

\section{The seed ribbon disk and trace extensions}\label{sec:seed-trace}

We represent link projections by zero-indexed planar diagrams (PDs). Each crossing row $(a,b,c,d')$ lists the four incident edge labels in counterclockwise order starting from the incoming under-strand, so that $a \to c$ is the directed under-strand and the crossing sign is $+1$ if $d' \to b$ is the directed over-strand and $-1$ if $b \to d'$ is the directed over-strand. Within each link component, edge labels increase cyclically by~$1$ in the direction of orientation. On each boundary torus of a link exterior, peripheral matrices act on column vectors in the ordered right-hand meridian and Seifert zero-longitude basis $(\mu, \lambda)^t$. In Dehn-filling notation, $0$ denotes longitudinal filling along $\lambda$ and $-$ denotes an unfilled cusp.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{0.48\linewidth}
\centering
\resizebox{0.94\linewidth}{!}{\begin{tikzpicture}[x=17.4000pt,y=17.4000pt,line cap=round,line join=round,line width=1.15pt]
\filldraw[draw=blue!70,fill=blue!28,thin] (1.36,5)--(1.65,5)--(1,4.35)--(1,4.64)--cycle;
\draw[dk,rounded corners=2.1pt] (7,1.755) -- (7,1.245);
\draw[dk,rounded corners=2.1pt] (7,0.755) -- (7,0) -- (8,0) -- (8,1) -- (8,2) -- (8,6.755);
\draw[dk,rounded corners=2.1pt] (8,7.245) -- (8,8.755);
\draw[dk,rounded corners=2.1pt] (8,9.245) -- (8,10) -- (3,10) -- (3,9) -- (3,8) -- (3,7) -- (3.755,7);
\draw[dk,rounded corners=2.1pt] (4.245,7) -- (8,7) -- (9,7) -- (9,2) -- (8.245,2);
\draw[dk,rounded corners=2.1pt] (7.755,2) -- (7,2) -- (6,2) -- (5,2) -- (5,2.755);
\draw[dk,rounded corners=2.1pt] (5,3.245) -- (5,3.755);
\draw[dk,rounded corners=2.1pt] (5,4.245) -- (5,5) -- (4,5) -- (3,5) -- (2.245,5);
\draw[dk,rounded corners=2.1pt] (1.755,5) -- (1.245,5);
\draw[dk,rounded corners=2.1pt] (0.755,5) -- (0,5) -- (0,9) -- (2.755,9);
\draw[dk,rounded corners=2.1pt] (3.245,9) -- (8,9) -- (10,9) -- (10,1) -- (8.245,1);
\draw[dk,rounded corners=2.1pt] (7.755,1) -- (7,1) -- (6,1) -- (6,1.755);
\draw[dk,rounded corners=2.1pt] (6,2.245) -- (6,2.755);
\draw[dk,rounded corners=2.1pt] (6,3.245) -- (6,4) -- (5,4) -- (4,4) -- (4,4.755);
\draw[dk,rounded corners=2.1pt] (4,5.245) -- (4,7) -- (4,8) -- (3.245,8);
\draw[dk,rounded corners=2.1pt] (2.755,8) -- (1,8) -- (1,5) -- (1,3) -- (1.755,3);
\draw[dk,rounded corners=2.1pt] (2.245,3) -- (3,3) -- (5,3) -- (6,3) -- (7,3) -- (7,2.245);
\fill[dk] (10,4.75) -- (9.86,5.17) -- (10.14,5.17) -- cycle;
\draw[rust,rounded corners=2.1pt] (3,4.755) -- (3,3.245);
\draw[rust,rounded corners=2.1pt] (3,2.755) -- (3,2) -- (2,2) -- (2,3) -- (2,5) -- (2,6) -- (3,6) -- (3,5.245);
\fill[rust] (2,4.25) -- (2.14,3.83) -- (1.86,3.83) -- cycle;
\end{tikzpicture}}\par\smallskip
{\small $\mathcal{B} = (U_0, c_0)$}
\end{minipage}\hfill
\begin{minipage}[c]{0.48\linewidth}
\centering
\resizebox{0.94\linewidth}{!}{\begin{tikzpicture}[x=15.8182pt,y=15.8182pt,line cap=round,line join=round,line width=1.15pt]
\draw[dk,rounded corners=2.1pt] (3,4.755) -- (3,3.245);
\draw[dk,rounded corners=2.1pt] (3,2.755) -- (3,2) -- (4,2) -- (4.755,2);
\draw[dk,rounded corners=2.1pt] (5.245,2) -- (9,2) -- (9,4) -- (9,5) -- (8.245,5);
\draw[dk,rounded corners=2.1pt] (7.755,5) -- (7.245,5);
\draw[dk,rounded corners=2.1pt] (6.755,5) -- (6,5) -- (5.245,5);
\draw[dk,rounded corners=2.1pt] (4.755,5) -- (3,5) -- (2,5) -- (1,5) -- (1,8) -- (1,10) -- (7,10) -- (7,9.245);
\draw[dk,rounded corners=2.1pt] (7,8.755) -- (7,8.245);
\draw[dk,rounded corners=2.1pt] (7,7.755) -- (7,7.245);
\draw[dk,rounded corners=2.1pt] (7,6.755) -- (7,5) -- (7,4) -- (8,4) -- (8.755,4);
\draw[dk,rounded corners=2.1pt] (9.245,4) -- (10,4) -- (10,8) -- (7,8) -- (2.245,8);
\draw[dk,rounded corners=2.1pt] (1.755,8) -- (1.245,8);
\draw[dk,rounded corners=2.1pt] (0.755,8) -- (0,8) -- (0,3) -- (2,3) -- (3,3) -- (4,3) -- (4,2.245);
\draw[dk,rounded corners=2.1pt] (4,1.755) -- (4,1.245);
\draw[dk,rounded corners=2.1pt] (4,0.755) -- (4,0) -- (5,0) -- (5,1) -- (5,2) -- (5,5) -- (5,6) -- (6,6) -- (6,5.245);
\draw[dk,rounded corners=2.1pt] (6,4.755) -- (6,3) -- (8,3) -- (8,3.755);
\draw[dk,rounded corners=2.1pt] (8,4.245) -- (8,5) -- (8,7) -- (7,7) -- (3,7) -- (3,5.245);
\fill[dk] (4.25,10) -- (3.83,9.86) -- (3.83,10.14) -- cycle;
\draw[rust,rounded corners=2.1pt] (4.755,1) -- (4,1) -- (2,1) -- (2,2.755);
\draw[rust,rounded corners=2.1pt] (2,3.245) -- (2,4.755);
\draw[rust,rounded corners=2.1pt] (2,5.245) -- (2,8) -- (2,9) -- (7,9) -- (11,9) -- (11,1) -- (5.245,1);
\fill[rust] (11,4.75) -- (10.86,5.17) -- (11.14,5.17) -- cycle;
\end{tikzpicture}}\par\smallskip
{\small $\mathcal{F} = (U_0, R)$}
\end{minipage}
\caption{Left: the $19$-crossing seed belt diagram $\mathcal{B} = (U_0, c_0)$; erasing the red belt circle $c$ and resolving the pale-blue untwisted band turns $U$ (dark, $15$ self-crossings) into a two-component unlink. Right: the $19$-crossing auxiliary axis diagram $\mathcal{F} = (U_0, R)$, where $U$ has $13$ self-crossings, the red unknot $R$ has $0$ self-crossings, and $\lk_{S^3}(U, R) = +1$. Framing subscripts refer to Seifert longitudes.}\label{fig:belt-axis}
\end{figure}

\newpage
\begin{proposition}\label{prop:saddle-handle}
Resolving $U$ along the untwisted band indicated in Figure~\ref{fig:belt-axis} (left) produces a two-component unlink, defining a smooth two-minimum, one-saddle ribbon disk $D \subset B^4$ for $U$. Relative to $Y = \partial E = \Zer(U)$, the compact exterior $E = B^4 \setminus \mathrm{int}(\overline{\nu}(D))$ admits a smooth handle decomposition consisting of one $0$-framed relative $2$-handle attached along the belt circle $c \subset S^3 \setminus U \subset Y$, followed by two $3$-handles and one $4$-handle.
\end{proposition}

\begin{proof}
In the $77$-crossing link $L = U \cup K_{601}$ of Figure~\ref{fig:link-77}, deleting $K_{601}$ leaves a $15$-crossing diagram of $U$ in which crossing row~$38$ of $L$, $(49,2,50,3)$, becomes row~$4$, $(14,25,15,26)$, using the corner between slots~$0$ and~$3$. Performing the oriented band resolution there (equivalently attaching the untwisted Spherogram band \wrd{989b\_0\_0} on $L$ and omitting $K_{601}$) and applying local Reidemeister~I/II simplifications interleaved with two Reidemeister~III moves at crossings $(1,0)$ and $(3,0)$ reduces the diagram to two crossing-free circles. Capping these circles by disjoint flat disks at radial depth $r = 1/2$ in $B^4$ constructs the smooth two-minimum, one-saddle disk $D \subset B^4$. Placing a small belt circle around the two feet of the band---passing over both strands and returning under both---inserts four crossings around row~$4$ (taking $(14,25,15,26)$ to $(16,27,17,28)$). Before any triangulation, the explicit edge relabeling $z \mapsto (z + 5) \bmod 34$ on $U$ and $z \mapsto 34 + ((36 - z) \bmod 4)$ on the belt carries all $19$ crossing rows up to permutation and slot half-turns onto the diagram $\mathcal{B}$ of Figure~\ref{fig:belt-axis} (left), reversing the orientation of $c$; correspondingly, their exteriors match by a positive $11$-tetrahedron simplicial isomorphism with cusp matrices $(I, -I)$ (Table~\ref{tab:simplicial-maps}).

To read the relative handle decomposition of $E$ from $\partial E = Y$, consider first the upward radial Morse function $r$ on $B^4$. Carving the two minimum disks from $B^4_{\le 1/2}$ produces the four-dimensional genus-two $1$-handlebody $\natural^2(S^1 \times B^3)$ with boundary $\#^2(\sph)$. Crossing the index-$1$ ribbon saddle of $D$ attaches a single $2$-handle $H_{\mathrm{sad}}$ to $\natural^2(S^1 \times B^3)$ whose core attaches along a loop joining normal meridians of the two incoming components along the two sides of the band \cite[Proposition~6.2.1]{GS99}. Locally, $D$ is modeled by the saddle square $[-1,1]_u \times [-1,1]_v$ thickened by its normal $2$-disk fiber in $B^4$, meeting the resolved unlink along $\{-1,1\}_u \times [-1,1]_v$ below the saddle and meeting $U$ along $[-1,1]_u \times \{-1,1\}_v$ above the saddle. Reversing the radial coordinate $r \mapsto 1 - r$ turns this handle decomposition upside down: it interchanges the core and cocore directions of the saddle square, so the cocore boundary (belt sphere) of $H_{\mathrm{sad}}$ in $Y = \Zer(U)$ is the loop joining normal circles of the two outgoing strands $[-1,1]_u \times \{-1,1\}_v$ of $U$ along the transverse cut $\{0\}_u \times [-1,1]_v$---precisely the over-and-under belt loop $c$. Thus $E$ is built on $Y \times [0,1]$ by attaching one relative $2$-handle $H^*_{\mathrm{sad}}$ along $c$ with some integral Seifert framing $k \in \ZZ$, followed by the upside-down $1$-handlebody $\natural^2(S^1 \times B^3)$ (two $3$-handles and one $4$-handle). Because removing the interior of $\natural^2(S^1 \times B^3)$ leaves outgoing boundary $\partial(\natural^2(S^1 \times B^3)) \cong \#^2(\sph)$ with $H_1(\#^2(\sph);\ZZ) \cong \ZZ^2$, whereas Dehn surgery on $(U, c)$ with framings $(0, k)$ has linking presentation matrix $\diag(0, k)$ (since $\lk_{S^3}(U, c) = 0$), nullity~$2$ forces $k = 0$. By Laudenbach and Po\'enaru \cite{LP72} (see Moussard \cite[Theorem~2.5]{Mo24}), any self-diffeomorphism of $\#^2(\sph)$ extends over $\natural^2(S^1 \times B^3)$, so the cap is unique up to diffeomorphism.
\end{proof}

We next construct two boundary symmetries of $Y = \Zer(U)$ that extend smoothly across the trace $X = X_0(U)$ using the auxiliary link $\mathcal{F} = (U, R)$ of Figure~\ref{fig:belt-axis} (right). Let $M_{\mathcal{F}} = S^3 \setminus \mathrm{int}(\overline{\nu}(U \sqcup R))$ be its oriented $20$-tetrahedron exterior. Direct simplicial isomorphism enumeration (verified by both cup pairings and periods in Table~\ref{tab:simplicial-maps}) furnishes two self-diffeomorphisms of $M_{\mathcal{F}}$ interchanging the cusps $U$ and $R$, with peripheral matrices acting from the column cusp to the other cusp:
\begin{equation}\label{eq:f-exchanges}
\begin{array}{c|cc}
\text{Orientation sign} & U \to R & R \to U \\ \hline
-1 & W = \pa{0}{1}{1}{0} & W = \pa{0}{1}{1}{0} \\[4pt]
+1 & A_{U\to R} = \pa{0}{-1}{1}{2} & A_{R\to U} = \pa{2}{1}{-1}{0}
\end{array}
\end{equation}
Define the \emph{height} homomorphism $\mathrm{ht} : H_1(Y;\ZZ) \xrightarrow{\sim} \ZZ$ by $\mathrm{ht}([\mu_U]) = +1$. Under the negative exchange $\widetilde{f} : M_{\mathcal{F}} \to M_{\mathcal{F}}$ of \eqref{eq:f-exchanges}, $W$ swaps the filling slopes $\lambda_U \leftrightarrow \mu_R$, so $\widetilde{f}$ extends across longitudinal filling of $U$ and meridional filling of $R$ to an orientation-reversing diffeomorphism $f : Y \to Y$. Moreover, $W(\mu_U) = +\lambda_R$, which is parallel to $+R$ in its solid torus and satisfies $[\lambda_R] = \lk_{S^3}(U,R)[\mu_U] = +[\mu_U]$ in $H_1(Y;\ZZ)$, so $f$ preserves height ($\mathrm{ht} \circ f_* = \mathrm{ht}$) and carries the directed meridian core of $U$ to the framed curve $R$.

\begin{lemma}\label{lem:trace-extensions}
The orientation-reversing, height-preserving diffeomorphism $f : Y \to Y$ extends to a smooth orientation-reversing self-diffeomorphism of $X = X_0(U)$. In addition, $U$ admits an orientation-preserving knot inversion on $S^3$ inducing an orientation-preserving, height-reversing diffeomorphism $i : Y \to Y$ that extends to a smooth orientation-preserving self-diffeomorphism $I_X : X \to X$ preserving both the $0$-handle $B^4_0$ and the core disk of $H_U$.
\end{lemma}

\begin{proof}
For $f$, we adapt the cocore-carving strategy of Manolescu and Piccirillo \cite[Theorem~3.13]{MP23} with explicit control of orientations and geometric cancellation. In the source copy of $X = B^4_0 \cup H_U$, where $H_U = D^2_1 \times D^2_2$, carve an open tubular neighborhood of the cocore disk $\Delta_{\mathrm{coc}} = \{0\} \times D^2_2 \subset H_U$. This removes $H_U$ up to a collar, leaving the $4$-ball $B_1 \cong B^4$. Under the attaching convention of Definition~\ref{def:conventions}(1) (where $+X$ induces $+\partial D^2_1 \times D^2_2 \to -S^1_{+\lambda_U} \times D^2_{+\mu_U}$), the normal-circle boundary and cocore-parallel on $V_U = D^2_1 \times \partial D^2_2 \subset Y$ are $(\partial D^2_1, \partial D^2_2) = (+\lambda_U, -\mu_U)$.

In the target copy of $X$, push a standard flat spanning disk $\Delta_R \subset S^3$ of the unknot $R$ slightly into the interior of $B^4_0$ so that $\Delta_R$ is disjoint from $H_U$. Parameterize its closed tubular neighborhood $\overline{\nu}_X(\Delta_R) \cong D^2_{\mathrm{norm}} \times D^2_{\mathrm{disk}}$ consistently with $+B^4_0$ so that $\{0\} \times \partial D^2_{\mathrm{disk}} = +R$. In polar coordinates $(r_1,\theta_1; r_2,\theta_2)$ with $+B^4_0$ volume form $dx_1 \wedge dy_1 \wedge r_2\, dr_2 \wedge d\theta_2 = +dr_2 \wedge (r_2\, d\theta_2 \wedge dx_1 \wedge dy_1)$ at $r_2 = 1$, the $+S^3$ right-hand rule identifies $(\partial D^2_{\mathrm{norm}}, \partial D^2_{\mathrm{disk}}) = (+\mu_R, +\lambda_R)$ on $V_R = D^2_{\mathrm{norm}} \times \partial D^2_{\mathrm{disk}} \subset Y$.

We verify that the carved target complement $B_2 = X \setminus \mathrm{int}(\overline{\nu}_X(\Delta_R))$ is also a smooth $4$-ball. Removing $\mathrm{int}(\overline{\nu}_{B^4_0}(\Delta_R))$ from $B^4_0$ leaves $S^1 \times B^3$ with boundary $\Zer(R) \cong \sph$, inside which the exterior of $U$ is $M_{\mathcal{F}}(-, \lambda_R)$. Under the \emph{positive} exchange of \eqref{eq:f-exchanges}, $A_{R\to U}(\lambda_R) = \mu_U$, giving an orientation-preserving diffeomorphism $M_{\mathcal{F}}(-, \lambda_R) \xrightarrow{\sim} M_{\mathcal{F}}(\mu_U, -) = S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(R))$. Because $R$ is unknotted in $S^3$, $S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(R))$ is a solid torus whose meridian (the slope bounding a disk in $S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(R))$) is $+\lambda_R$. Meanwhile $A_{U\to R}(\mu_U) = +\lambda_R$ and $A_{U\to R}(\lambda_U) = -\mu_R + 2\lambda_R$. Restoring $\overline{\nu}_{S^3}(U)$ (meridian $\mu_U$) therefore glues a solid torus meridian-to-meridian onto $S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(R))$, identifying $\Zer(R)$ with $\sph$ in such a way that the attaching circle $U$ of $H_U$ becomes a product core $S^1 \times \{p_0\} \subset \sph$. By Moussard \cite[Theorem~2.5]{Mo24} (for genus~$1$), this boundary identification extends to a diffeomorphism $B^4_0 \setminus \mathrm{int}(\overline{\nu}_{B^4_0}(\Delta_R)) \xrightarrow{\sim} S^1 \times B^3$, under which the attaching circle $S^1 \times \{p_0\}$ of $H_U$ intersects the belt sphere $\{1\} \times S^2$ of the $1$-handle transversely in the single point $(1, p_0)$. By Smale's Morse handle cancellation theorem \cite[Proposition~4.2.9]{GS99} (or directly by absorbing the framing shift via a loop of rotations of $B^3$ fixing $p_0$), $B_2 = (S^1 \times B^3) \cup H_U$ is smoothly diffeomorphic to $B^4$. Note that pairwise linking $\lk_{S^3}(U, R) = +1$ alone would not suffice without this geometric core identification.

Now map $\overline{\nu}_X(\Delta_{\mathrm{coc}}) = D^2_1 \times D^2_2$ to $\overline{\nu}_X(\Delta_R) = D^2_{\mathrm{norm}} \times D^2_{\mathrm{disk}}$ by $(z_1, z_2) \mapsto (z_1, \bar{z}_2)$. This map reverses $4$-manifold orientation and carries $(\partial D^2_1, \partial D^2_2) = (+\lambda_U, -\mu_U)$ to $(+\partial D^2_{\mathrm{norm}}, -\partial D^2_{\mathrm{disk}}) = (+\mu_R, -\lambda_R)$, matching $W(\lambda_U) = \mu_R$ and $W(-\mu_U) = -\lambda_R$ on $\partial V_U \to \partial V_R$. Straightening $f$ on a torus collar of $\partial V_U$ and gluing it to $(z_1, z_2) \mapsto (z_1, \bar{z}_2)$ along $V_U$ yields an orientation-reversing diffeomorphism $\partial B_1 \xrightarrow{\sim} \partial B_2$ between $3$-spheres. Composing with a reflection of $B^4$ and applying Cerf's theorem $\Gamma_4 = 0$ \cite{Ce68} (equivalently the genus-zero case of \cite[Theorem~2.5]{Mo24}, or after fixing a small ball pointwise by isotopy, \cite[Theorem~2.2]{Mo24} on the complementary $3$-ball rel boundary) extends this sphere map across $B_1 \to B_2$, absorbing collar isotopies to produce the smooth extension of $f$ across $X$.

Finally, the $7$-tetrahedron knot exterior $S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(U))$ admits an orientation-preserving simplicial self-map with cusp matrix $-I$ (Table~\ref{tab:simplicial-maps}). Extending across $\overline{\nu}_{S^3}(U) \cong S^1 \times D^2$ via $(e^{i\theta}, z) \mapsto (e^{-i\theta}, \bar{z})$ yields an orientation-preserving diffeomorphism $i_{S^3} : S^3 \to S^3$ reversing $+U$ and preserving its zero framing. By Cerf's theorem \cite{Ce68}, $i_{S^3}$ extends to an orientation-preserving diffeomorphism of $B^4_0$, and $(z_1, z_2) \mapsto (\bar{z}_1, \bar{z}_2)$ extends it across $H_U = D^2_1 \times D^2_2$ while preserving the core disk $D^2_1 \times \{0\}$.
\end{proof}

\section{The surgery group chart and mapping class action}\label{sec:chart-action}

Throughout our group calculations, capital letters in word strings denote inverses ($X = x^{-1}$, $Y = y^{-1}$, $U = u^{-1}$, $V = v^{-1}$, $P = p^{-1}$), and tuples specify endomorphisms on ordered generating sets. Set
\[
A = F(x,y), \quad C = xyXY, \quad \phi = (xyxx,\, X),
\]
\[
S = \langle x, y, u, v \mid CuvUV = 1 \rangle, \quad h = (u,\, v,\, xyxx,\, X).
\]
One checks directly that $h(CuvUV) = uvUV\, C$ after free reduction, which is a cyclic rotation of $CuvUV$, and $h$ is an automorphism of the closed genus-two surface group $S$ with explicit inverse $h^{-1} = (V,\, vuvv,\, x,\, y)$. Form $\Pi = S \rtimes_h \langle p \rangle$ with $p w p^{-1} = h(w)$ ($w \in S$). Eliminating $u = p x p^{-1}$ and $v = p y p^{-1}$ yields the three-generator presentation
\begin{equation}\label{eq:pi-pres}
\Pi = \langle x, y, p \mid p^2 x p^{-2} = xyxx,\ p^2 y p^{-2} = X,\ p C p^{-1} = C^{-1} \rangle.
\end{equation}
Write $\Inn_G(g)(w) = g w g^{-1}$.

\begin{lemma}\label{lem:chart-words}
For each of the three diagrams $\mathcal{F}$, $\mathcal{B}$, and $L = U \cup K_{601}$, there is an isomorphism $\pi_1(Y) \xrightarrow{\sim} \Pi$ carrying the directed meridian $\mu_U$ to the conjugacy class of $xyyp$, under which the auxiliary components map to the conjugacy classes
\[
R \sim yyxYXp, \qquad c \sim vYX = p y p^{-1} Y X, \qquad K_{601} \sim \wrd{AglnhACoKFEJaKFeinhA},
\]
where the last word is written in the Wirtinger generators of $U$ in $\mathcal{B}$ and $L$ specified below. Any two isomorphisms $\pi_1(Y) \xrightarrow{\sim} \Pi$ matching the directed meridian conjugacy class differ by an inner automorphism of $\Pi$.
\end{lemma}

\begin{proof}
We establish the presentations and isomorphisms here, deferring uniqueness up to $\Inn(\Pi)$ to Lemma~\ref{lem:meridian-stab}. Turn $\mathcal{F}$ over in $\RR^3$ (reflecting the projection plane and reversing all over/under-crossings, which preserves all crossing signs) and keep $\mathcal{B}$ and $L$ as drawn. Traversing $U$ in increasing edge order with the other component temporarily erased, label the arc of $U$ preceding the first underpass \wrd{a}, the next \wrd{b}, and so forth. With basepoint above the diagram plane, crossing under a strand of signed label $w$ conjugates the incoming meridian $m$ to $w^{-1} m w$, and the auxiliary component reads the signed product of the over-arcs of $U$ it passes under:
\[
\begin{array}{ccll}
\text{Diagram} & \text{Edges of } U & \text{Signed over-word of } U & \text{Other component} \\ \hline
\mathcal{F}\ (\text{turned}) & 0\text{--}31 & \wrd{JHlaiClfABdcf} & \wrd{iFj} \\
\mathcal{B} & 0\text{--}33 & \wrd{glfkOcaNAecGaIE} & \wrd{iA} \\
L = U \cup K_{601} & 0\text{--}73 & \wrd{glfkOcaNAecGaIE} & \wrd{AglnhACoKFEJaKFeinhA}
\end{array}
\]
In all three rows $U$ has self-writhe $+3$, so the Seifert zero-longitude $\lambda_U$ is obtained by appending \wrd{AAA} to the signed over-word of $U$.

To determine $\pi_1(S^3 \setminus U)$ and $\pi_1(Y)$ from the $13$-crossing turned presentation of $U$ in $\mathcal{F}$, drop the redundant second Wirtinger relation and eliminate ten generators occurring once each in turn:
\[
b = jaJ,\ e = Ada,\ g = cfC,\ c = ldL,\ h = dLflD,\ j = aiA,
\]
\[
l = Dkd,\ m = DkDkdKd,\ d = aifIA,\ k = aiaiAIA.
\]
On the surviving three letters $(a, f, i)$, apply the four elementary Nielsen automorphisms $f \mapsto af$, $f \mapsto if$, $(a,i) \mapsto (aF, fi)$, and $(a,i) \mapsto (aF, iF)$. After cyclic reduction the two remaining knot relators become $\wrd{AAffiFFaIf}$ and $\wrd{AAiaff}$. Substituting $i = aaFFA$ from the second into the first gives the one-relator presentation of $\pi_1(S^3 \setminus U)$ on $(a, f)$ with single relator $\wrd{AAffaaFFAFFaaffAAf}$. Because its exponent sums in $a$ and $f$ are $\pm 1$, $a$ and $f$ share the same primitive height up to sign. Writing $a_k = f^k a f^{-k-1}$ for the Reidemeister--Schreier generators of $\ker(\mathrm{ht})$, the lifted relator reads
\[
a_{-1}^{-1} a_{-2}^{-1} a_0 a_1 a_{-1}^{-1} a_{-3} a_{-2} a_0^{-1} a_{-1}^{-1} = 1.
\]
Both extremal indices $a_{-3}$ and $a_1$ appear with multiplicity~$1$, so the $\ZZ$-translates of this relation express every $a_k$ uniquely as a reduced word in $(a_{-2}, a_{-1}, a_0, a_1)$ in both directions, defining a two-sided inverse homomorphism to $F_4$. Hence $\ker(\mathrm{ht} : \pi_1(S^3 \setminus U) \to \ZZ) \cong F_4$. Since $U$ is nontrivial, its exterior is irreducible, so Stallings' fibration theorem \cite[p.~95, Theorem~2]{St62} shows that $S^3 \setminus \mathrm{int}(\overline{\nu}_{S^3}(U))$ fibers over $S^1$ with once-bordered genus-two surface fiber (connected boundary following from primitive meridian height). Filling $\lambda_U$ caps the fiber boundary by a disk, so $\pi_1(Y)$ is an extension of $\ZZ$ by a closed genus-two surface group.

Returning to the original Wirtinger arc letters, define homomorphisms $\pi_1(Y) \to \Pi$ by propagating from the seed assignments
\[
\mathcal{F}:\ (a, f, i) \mapsto (Yuvvvp,\ YuvvvxyuvUp,\ uvvxyXp),
\]
\[
\mathcal{B},\ L:\ (e, i, o) \mapsto (xyyp,\ xyyyxyxYXVVUp,\ xyyuVUp).
\]
At each step, whenever an over-arc and one adjacent under-arc are assigned, the crossing relation uniquely determines the other under-arc. Collecting $p$-powers to the right via $h^{\pm 1}$ and applying Dehn-shortening replacements on cyclic subwords of length $>4$ of $(CuvUV)^{\pm 1}$ verifies every Wirtinger relation and vanishes on the writhe-corrected longitude. In $\mathcal{F}$, $\Inn(VVU)(i) = xyyp$ and $iFj = uvvvp = \Inn(uvvvPY)(yyxYXp)$. In $\mathcal{B}$ and $L$, $e = xyyp$ and $iA = \Inn(xyy)(yVVU)$, whose conjugate by $p$ is $h(yVVU) = vYX$.

To prove that these homomorphisms $\pi_1(Y) \to \Pi$ are isomorphisms, observe that the height-zero words $fI$ (in $\mathcal{F}$) and $oE$ (in $\mathcal{B}, L$) map into $S$ with abelianization vectors $(1,-1,0,2)^t$ and $(0,0,0,-1)^t$ in $H_1(S;\ZZ) \cong \ZZ^4$, and in each case the $4 \times 4$ matrix formed with its first three $h_*$-iterates has determinant~$-1$. Hence the induced map $\Sigma_2 \to \Sigma_2$ on closed genus-two fibers surjects on $H_1(\Sigma_2;\ZZ)$. By nondegeneracy of the intersection cup pairing on $H^1(\Sigma_2;\ZZ)$, this surface map has nonzero topological degree. Its image subgroup in $\pi_1(\Sigma_2) = S$ therefore has finite index $l \ge 1$ (since an infinite-index subgroup corresponds to a noncompact covering surface with trivial top ordinary homology), and a degree-$l$ cover of $\Sigma_2$ has genus $l + 1$, requiring $2(l + 1)$ generators. Since $S$ is $4$-generated, $l = 1$, so the map on fibers is surjective. Because closed surface groups are finitely generated and residually finite, hence Hopfian, the restriction to height kernels is an isomorphism, and the five-lemma on the height exact sequences completes the proof.
\end{proof}

We now compute $\Mod(Y) \cong \Out(\Pi)$. Realize $\phi = (xyxx, X)$ on a once-bordered torus $P_0$ with boundary curve $C = xyXY$: by Nielsen's rank-two theorem \cite{Ni24}, the outer action of $\phi$ is realized by a homeomorphism of $P_0$, and since $\phi(C) = C$ and the maximal cyclic subgroup $\langle C \rangle < A$ is malnormal, any inner discrepancy fixing $C$ is conjugation by $C^j$, realized by a boundary-collar Dehn twist. Gluing the mapping torus of $(P_0, \phi)$ along its boundary torus $(C, p^2)$ to the orientable twisted interval bundle over the Klein bottle $\langle C, p \mid p C p^{-1} = C^{-1} \rangle$ yields the amalgamated decomposition
\begin{equation}\label{eq:jsj-amalg}
\Pi = \bigl(A \rtimes_\phi \langle p^2 \rangle\bigr) *_{\langle C, p^2 \rangle} \langle C, p \mid p C p^{-1} = C^{-1} \rangle.
\end{equation}
On $H_1(P_0;\ZZ) \cong \ZZ^2$, $\Phi = \phi_* = \pa{3}{-1}{1}{0}$ has determinant~$1$ and trace~$3 > 2$, so the mapping torus of $(P_0, \phi)$ has finite-volume hyperbolic interior, whereas the second piece is Seifert fibered with incompressible torus boundary. Thus the gluing torus is the unique JSJ torus of $Y$ up to isotopy \cite[\S1.4, Theorem~1.7 of the cited preprint]{AFW15}. Both $Y$ and the glued model are closed, irreducible, Haken, and aspherical, so Waldhausen's rigidity and isotopy theorems \cite[pp.~56--88]{Wa68} (see \cite[Theorems~3.11--3.12]{Bo02}) identify the model smoothly with $Y$ and identify $\Mod(Y)$ with $\Out(\Pi)$.

Isotoping any self-diffeomorphism of $Y$ to preserve the unique JSJ torus (which cannot swap the hyperbolic and Seifert pieces) and basing at that torus, the height kernels of the two pieces are $A$ and $\langle C \rangle$. Up to $\Inn(\Pi)$, every class in $\Out(\Pi)$ is therefore represented by a based automorphism triple $(\alpha, k, r)$ ($k \in \ZZ$, $r \in \{\pm 1\}$) acting by
\[
(\alpha, k, r) : w \longmapsto \alpha(w) \quad (w \in A), \qquad p \longmapsto C^k p^r.
\]
Preserving the edge height kernel $\langle C \rangle$ forces $\alpha(C) = C^e$ with $e = \det(\alpha_*) \in \{\pm 1\}$. Because $p^{\pm 1} C p^{\mp 1} = C^{-1}$ and $r = \pm 1$ is odd, we have $(C^k p^r)^2 = C^k (p^r C^k p^{-r}) p^{2r} = p^{2r}$ and $(C^k p^r)^{-1} = p^{-r} C^{-k} = C^k p^{-r}$. Consequently, compatibility with \eqref{eq:pi-pres} holds if and only if $\alpha \circ \phi = \phi^r \circ \alpha$, the three-manifold orientation sign on $Y$ (preserving the two sides of the separating JSJ torus) is $e r$, and composition with the right factor applied first obeys
\[
(\alpha, k, r)(\alpha', k', r') = (\alpha \circ \alpha',\, k + e k',\, r r')
\]
for \emph{both} signs of $r'$. Define
\[
J = (xyXYX,\, xYX), \quad \theta = (XYX,\, xy), \quad \beta = (\id_A, 1, 1), \quad \delta = (J, 0, 1).
\]
Direct evaluation gives $J_* = -I_2$, $J(C) = C$, $J^2 = \Inn_A(C)$, $J \phi = \phi J$, $\theta(C) = C^{-1}$, and $\theta^2 = \phi$. Whenever $r = e = +1$ (orientation-preserving and height-preserving), $\alpha_* \in \mathrm{SL}_2(\ZZ)$ commutes with $\Phi$; diagonalizing on the irrational real eigenlines of $\Phi$ and normalizing the expanding eigenvalue by $\pm \Phi^l$ into $[1, (3+\sqrt{5})/2)$ forces integer trace in $[2, 3)$, hence trace~$2$ and $\alpha_* = \pm \Phi^l$. Removing $\Phi^l$ via $\Inn_\Pi(p^{2l})$ and $-I_2$ via $J$ leaves $\alpha_* = I_2$, hence $\alpha = \Inn_A(C^j)$ by Nielsen's theorem \cite{Ni24} and $\alpha(C) = C$; since $\Inn_\Pi(C) = (\Inn_A(C), 2, 1)$, absorbing $\Inn_A(C^j)$ shifts $k$ by $-2j$. Thus every element of $\Out^+_+(\Pi)$ ($r = e = 1$) has the normal form
\begin{equation}\label{eq:out-forms}
\beta^k \quad \text{or} \quad \beta^k \delta \qquad (k \in \ZZ),
\end{equation}
while classes with $r = +1, e = -1$ have the form $\beta^k (\theta, 0, 1)$ or $\beta^k \delta (\theta, 0, 1)$.

\begin{lemma}\label{lem:meridian-stab}
The stabilizer of the directed meridian conjugacy class $[xyyp]$ in $\Out(\Pi)$ is trivial. In particular, every homeomorphism of $(S^3, U)$ is orientation-preserving on $S^3$ ($U$ is topologically chiral). Under the common marking of Lemma~\ref{lem:chart-words}, the boundary maps of Lemma~\ref{lem:trace-extensions} are uniquely represented by
\[
i = \bigl((xYX,\, xyXYX),\, 0,\, -1\bigr), \qquad f = (\theta,\, -1,\, 1),
\]
and their based squares satisfy
\begin{equation}\label{eq:commutator-delta}
(i \circ f)^2 = (J, 2, 1) = \Inn_\Pi(C)\delta^{-1}, \qquad (f \circ i)^2 = (\Inn_A(C^{-1})J, -2, 1) = \Inn_\Pi(C^{-1})\delta.
\end{equation}
In $\Out(\Pi)$, $\beta$ and $\delta$ commute, $\delta^2 = \beta^{-2}$, and $\delta$ extends smoothly over $X$.
\end{lemma}

\begin{proof}
Any automorphism fixing the conjugacy class of $xyyp$ must have $r = +1$. For $a, b \in A \setminus \langle C \rangle$, the conjugacy theorem for cyclically reduced words of length two in the amalgamated free product \eqref{eq:jsj-amalg} \cite[Chapter~IV, \S2, conjugacy theorem]{LS77} implies that $a p$ and $b p$ are conjugate in $\Pi$ if and only if they differ by conjugation by an edge element $C^j p^{2l}$, which (since $p^{-1} C^{-j} p = C^j$) reads $b = C^j \phi^l(a) C^j$. In $H_1(A;\ZZ) \cong \ZZ^2$, $[xyy] = (1, 2)^t$. The orbit $v_l = \Phi^l (1, 2)^t$ has neighbors $v_{1} = (1, 1)^t$ and $v_{-1} = (2, 5)^t$, and induction on the trace-three recurrence $v_{l+2} = 3 v_{l+1} - v_l$ shows that both coordinates of $v_l$ are strictly positive for every $l \in \ZZ$, returning to $(1,2)^t$ only at $l = 0$. Applying $J$ negates $(1,2)^t$ to $(-1,-2)^t$, while applying $\theta$ or $J\theta$ maps $(1,2)^t$ to $(0, 1)^t$ or $(0, -1)^t$; none of these lies in $\{\Phi^l(1,2)^t : l \in \ZZ\}$. Thus any class stabilizing $[xyyp]$ belongs to $\{\beta^k\}$ and satisfies $xyy C^k = C^j xyy C^j$ in $A$. Writing $(xyy)^{-1} C^j (xyy) = C^{k-j}$, malnormality of $\langle C \rangle < A$ forces $j = 0$ and $k = 0$. This proves triviality of the stabilizer and the uniqueness claim in Lemma~\ref{lem:chart-words}.

If $h : (S^3, U) \to (S^3, U)$ is any pair homeomorphism, $h_*$ sends $\mu_U$ to a conjugate of $\mu_U^\epsilon$ ($\epsilon \in \{\pm 1\}$) and $\lambda_U$ to a conjugate of $\lambda_U^\eta$ ($\eta \in \{\pm 1\}$) with $\deg(h) = \epsilon\eta$, descending to $[h_*] \in \Out(\Pi)$. Look first at the explicit triples $i = (I_A, 0, -1)$ with $I_A = (xYX, xyXYX)$ ($\det(I_{A*}) = -1$, $r = -1$, orientation sign $e r = +1$) and $f = (\theta, -1, 1)$ ($e = -1, r = +1$, orientation sign $-1$). Direct substitution verifies that $i^2 = \id_\Pi$, $i(xyyp) = XYXP = p^5 (xyyp)^{-1} p^{-5}$ (matching the reversed meridian), and $f(xyyp) = \theta(xyy) C^{-1} p = yyxYXp$ (matching $R$ in Lemma~\ref{lem:chart-words}). By triviality of the meridian stabilizer, these uniquely represent $i$ and $f$ in $\Out(\Pi)$, and $[h_*]$ equals $1$ if $\epsilon = +1$ and $[i]$ if $\epsilon = -1$. Both $1$ and $[i]$ have orientation sign $+1$ on $Y$, so $\deg(h) = +1$.

Finally, $i \circ f = (I_A \theta, 1, -1)$ has $I_A\theta(x) = xy^2$, $I_A\theta(y) = YX$, and $e(I_A\theta) = +1$, whence $(I_A\theta)^2 = J$ and $(i \circ f)^2 = (J, 2, 1) = (\Inn_A(C), 2, 1)(J, 0, 1)^{-1} = \Inn_\Pi(C)\delta^{-1}$, while $(f \circ i)^2 = \Inn_\Pi(C^{-1})\delta$. Since $i$ and $f$ extend smoothly over $X$ by Lemma~\ref{lem:trace-extensions}, so does $(f \circ i)^2$, and therefore $\delta$ extends smoothly over $X$. Moreover, $\delta^2 = (J^2, 0, 1) = (\Inn_A(C), 0, 1) = \Inn_\Pi(C) \beta^{-2}$.
\end{proof}

\section{Exterior extensions, puncturing, and the mirror classification}\label{sec:mirror-proofs}

For each $j \in \ZZ$, set $T_j = \Inn_A(C^j) \circ \theta : A \to A$. Because $\theta(C) = C^{-1}$, we have $T_j(C) = C^{-1}$ and $T_j^2 = \theta^2 = \phi$, so \eqref{eq:pi-pres} admits an epimorphism $q_j : \Pi \twoheadrightarrow A \rtimes_{T_j} \langle p \rangle$ acting as the identity on $x, y, p$ and substituting $u \mapsto T_j(x)$, $v \mapsto T_j(y)$. Set $K_j = \ker(q_j) \trianglelefteq \Pi$. Since $A$ embeds freely into $A \rtimes_{T_j} \langle p \rangle$ and has trivial center, $K_j = K_l$ implies $T_j = T_l$ and hence $j = l$. Similarly, setting $\theta_+ = (yxx, XY)$ (which satisfies $\theta_+(C) = C^{-1}$, $\theta_+^2 = \phi$, and $\tr(\theta_{+*}) = +1$, whereas $\tr(\theta_*) = -1$) and $T^+_j = \Inn_A(C^j) \circ \theta_+$, we obtain pairwise distinct normal subgroups $K^+_j = \ker(\Pi \twoheadrightarrow A \rtimes_{T^+_j} \langle p \rangle)$.

\begin{lemma}\label{lem:exterior-stab}
Under $\eta_E : \partial E \xrightarrow{\sim} Y$, the inclusion kernel $\ker(\pi_1(Y) \to \pi_1(E))$ is $K_0$. The forward action of $\beta$ and $\delta$ on the family $\{K_j\}_{j \in \ZZ}$ satisfies
\[
\beta(K_j) = K_{j-1}, \qquad \delta(K_j) = K_{j+1},
\]
so the stabilizer of $K_0$ in $\Out^+_+(\Pi)$ is $\{1, \beta\delta\}$ (of order~$2$). Both $1$ and $\beta\delta$ extend smoothly over $E$, and $E$ also admits an orientation-reversing smooth self-diffeomorphism.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:saddle-handle}, $E$ is obtained from $Y \times [0,1]$ by attaching one relative $2$-handle along $c \sim vYX$ and then two $3$-handles and a $4$-handle (which leave $\pi_1$ unchanged), so $\ker(\pi_1(Y) \to \pi_1(E))$ is the normal closure of $vYX$. Setting $v = xy$ and conjugating $v = p y p^{-1}$ by $p$ yields $p^2 y p^{-2} = X = u v$, whence $u = X V = X Y X = \theta(x)$ and $v = \theta(y)$; conversely $v Y X = 1$ in $\Pi / K_0$, so $\langle\!\langle vYX \rangle\!\rangle_\Pi = K_0$.

Applying $\beta = (\id_A, 1, 1)$ to the relation $p w p^{-1} = T_j(w)$ replaces $p$ by $C p$, giving $C p w p^{-1} C^{-1} = C^j \theta(w) C^{-j}$, or $p w p^{-1} = T_{j-1}(w)$, so $\beta(K_j) = K_{j-1}$. Direct evaluation on $x, y$ gives $J \circ \theta = \Inn_A(C) \circ \theta \circ J$; applying $\delta = (J, 0, 1)$ to $p w p^{-1} = C^j \theta(w) C^{-j}$ gives $p J(w) p^{-1} = C^j J(\theta(w)) C^{-j} = T_{j+1}(J(w))$, so $\delta(K_j) = K_{j+1}$. Since $(\beta\delta)^2 = \beta^2 \delta^2 = 1$ in $\Out(\Pi)$, \eqref{eq:out-forms} shows that the stabilizer of $K_0$ in $\Out^+_+(\Pi)$ is $\{1, \beta\delta\}$.

On the $24$-tetrahedron belt exterior $\mathcal{B}(0,-) = Y \setminus \mathrm{int}(\overline{\nu}_Y(c))$, Table~\ref{tab:simplicial-maps} provides an orientation-preserving simplicial self-map with cusp matrix $-I$ and an orientation-reversing simplicial self-map with cusp matrix $P_0 = \diag(1, -1)$. Both preserve the meridian and zero-parallel of $c$ up to sign, hence extend across meridian filling of $c$ to self-diffeomorphisms of the framed pair $(Y, c_0)$, across the $0$-framed relative $2$-handle $H^*_{\mathrm{sad}}$, and across the genus-two cap $\natural^2(S^1 \times B^3)$ by Moussard \cite[Theorem~2.5]{Mo24}. The second map gives the orientation-reversing self-diffeomorphism of $E$. For the first map $\psi_+ : Y \to Y$, $\det(\theta_* - I_2) = \det\pa{-3}{1}{-1}{0} = +1$ implies $H_1(\Pi / K_0; \ZZ) \cong \ZZ$ with height kernel $A$; if $\psi_+$ reversed height, the induced automorphism of $\Pi / K_0$ would conjugate $\theta_*$ (trace~$-1$) to $\theta_*^{-1}$ (trace~$+1$) on $H_1(A;\ZZ)$, which is impossible. Thus $[\psi_+] \in \Out^+_+(\Pi)$ stabilizes $K_0$, so $[\psi_+] \in \{1, \beta\delta\}$. Because $\psi_+$ reverses the oriented core $c$, whose homology vector in $H_1(S;\ZZ)$ is $[vYX] = (-1,-1,0,1)^t$, if $[\psi_+] = 1$ then conjugation in $\Pi$ would send $[c]$ to $-[c]$ via $h_*^m[c] = -[c]$ for some $m \in \ZZ$, forcing $(h_*^2)^m [c] = [c]$ with $m \neq 0$; however, $h_*^2$ is block-conjugate to $\Phi \oplus \Phi$, which has no root-of-unity eigenvalues. Hence $[\psi_+] = \beta\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-gluings}]
Given any $g \in \Diff(Y)$, left-multiply $[g] \in \Mod(Y)$ by one of $\{1, [i], [f], [i \circ f]\}$ (all extending smoothly over $X$ by Lemma~\ref{lem:trace-extensions}) to obtain a class in $\Out^+_+(\Pi)$. By \eqref{eq:out-forms} and $\beta\delta = \delta\beta$, this class has the form
\[
\beta^k \delta^\epsilon = \delta^{\epsilon - k} (\beta\delta)^k \qquad (k \in \ZZ,\ \epsilon \in \{0, 1\}).
\]
By Lemma~\ref{lem:meridian-stab}, $\delta^{\epsilon - k}$ extends smoothly over $X$, and by Lemma~\ref{lem:exterior-stab}, $(\beta\delta)^k$ extends smoothly over $E$. Undoing the initial left multiplication writes $[g] = [a][b]$ with $a$ extending to $\widetilde{a} : X \to X$ and $b$ extending to $\widetilde{b} : E \to E$ (after absorbing collar isotopies). In \eqref{eq:glued-manifold}, $\widetilde{a}^{-1} \sqcup \widetilde{b}$ maps $y \in \partial E$ to $y' = \eta_E^{-1}(b(\eta_E(y)))$ and $x = a(b(\eta_E(y))) \in \partial X$ to $\widetilde{a}^{-1}(x) = b(\eta_E(y)) = \eta_E(y')$, giving a smooth diffeomorphism $M(g) \xrightarrow{\sim} M(\id_Y) \cong S^4$.
\end{proof}

\begin{remark}\label{rem:index-two}
Since $(\beta\delta)^2 = 1$ in $\Out(\Pi)$, the subgroup of $\Mod(Y)$ extending over $X$ has index at most~$2$. Combining the mirror reflection $X_0(\mathrm{K13n469}) \cong -X_0(U)$ with the odd boundary map of Abe, Kegel, and Weiss \cite[Example~9.6]{AKW26} that fails to extend across the zero-trace shows that $\beta\delta$ does not extend over $X$, so the index is exactly~$2$. Theorem~\ref{thm:all-gluings} does not require this non-extension fact.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:mirror-classification}]
For any $g \in \Diff(Y)$, let $\Theta : M(g) \xrightarrow{\sim} S^4$ be the smooth diffeomorphism from Theorem~\ref{thm:all-gluings}, where $S^4 \subset \RR^5$ is decomposed across the equator $S^3_{\mathrm{eq}} = \{x_5 = 0\}$ into southern and northern hemispheres $B^4_- = \{x_5 \le 0\}$ and $B^4_+ = \{x_5 \ge 0\}$. Inside $X = B^4_0 \cup H_U \subset M(g)$, choose the concentric interior closed ball $B^4_{1/2} = \{x \in B^4_0 : |x| \le 1/2\}$, preserving the smooth radial collar $S^3 \times [1/2, 1] = B^4_0 \setminus \mathrm{int}(B^4_{1/2})$ for the attaching neighborhood of $H_U$. Composing $\Theta$ with an orientation-reversing reflection of $S^4$ if needed, $\Theta|_{B^4_{1/2}} : B^4_{1/2} \hookrightarrow S^4$ and the standard hemispherical parametrization $\iota_- : B^4_{1/2} \xrightarrow{\sim} B^4_- \subset S^4$ are smooth embeddings of the \emph{parametrized} $4$-ball $B^4_{1/2}$ into $S^4$ with the same orientation sign. By Palais's smooth disk and ambient isotopy extension theorems \cite[Theorem~B and Corollary~1]{Pa60} (see Hirsch \cite[Chapter~8, Theorems~1.3 and~3.1]{Hi76}: shrink radially inside $B^4_{1/2}$, linearize to the derivative in a coordinate chart, connect in $\mathrm{GL}_4^+(\RR)$, and extend the ambient isotopy), there is $H_1 \in \Diff^+(S^4)$ such that $\widehat{\Theta} = H_1 \circ \Theta$ satisfies $\widehat{\Theta}|_{B^4_{1/2}} = \iota_-$ pointwise on $B^4_{1/2}$. Note that no four-dimensional smooth Schoenflies hypothesis on an unparametrized $S^3 \subset S^4$ enters.

Deleting $\mathrm{int}(B^4_{1/2})$ restricts $\widehat{\Theta}$ to a smooth diffeomorphism $W_g = M(g) \setminus \mathrm{int}(B^4_{1/2}) \xrightarrow{\sim} B^4_+$. Applying the equatorial reflection $\sigma_5(x_1,\dots,x_4,x_5) = (x_1,\dots,x_4,-x_5) : B^4_+ \xrightarrow{\sim} +B^4_-$ fixes $S^3_{\mathrm{eq}}$ pointwise and matches the outward boundary orientation $+S^3$ of $W_g$ (oriented by $d(1 - r) \wedge \omega_{S^3}$ on the collar $S^3 \times [1/2, 1]$), yielding a smooth diffeomorphism $\Phi_g = \sigma_5 \circ \widehat{\Theta}|_{W_g} : W_g \xrightarrow{\sim} B^4$ whose boundary restriction carries $U \times \{1/2\} \subset \partial W_g$ identically onto $U \subset S^3$. Extending the core disk $D^2_1 \times \{0\}$ of $H_U$ across $U \times [1/2, 1]$ produces a smooth slice disk $D(g) \subset B^4$ for $U$ whose compact exterior is $E$ (up to collar), hence is handle-ribbon and homotopy-ribbon by Proposition~\ref{prop:saddle-handle}. Because a point $x \in \partial X$ corresponds across the gluing seam \eqref{eq:glued-manifold} to $\eta_E^{-1}(g^{-1}(x)) \in \partial E$, a class in $\pi_1(Y) \cong \Pi$ dies in $\pi_1(B^4 \setminus D(g))$ if and only if $g_*^{-1}(x) \in K_0$, so the inclusion kernel on $\Pi$ is the forward image $g_*(K_0)$ (and its preimage under $\pi_1(S^3 \setminus U) \twoheadrightarrow \Pi$ on the knot group).

Conversely, let $(W, D')$ be any smooth homotopy-ball disk pair as in the theorem, with unmarked exterior $E' \cong E$. Capping $\partial W \xrightarrow{\sim} S^3$ by $-B^4_0$ assembles a closed smooth four-manifold $M' = (B^4_0 \cup \overline{\nu}(D')) \cup E'$. Because $W$ has trivial second homology, a disjoint pushoff of $D'$ has zero algebraic intersection with $D'$, so the disk framing on $U$ is the Seifert zero-framing and $B^4_0 \cup \overline{\nu}(D') = X$ with our standard knot marking. Choosing an identification $E' \xrightarrow{\sim} E$ (composing with the orientation-reversing self-diffeomorphism of $E$ from Lemma~\ref{lem:exterior-stab} if needed), $M'$ has the form $M(g)$ for some $g \in \Diff^+(Y)$, and puncturing $B^4_0$ inside $X \subset M(g)$ recovers $(W, D')$ with its exact boundary parametrization, proving~(1).

If $g$ has positive height ($r = +1$, hence $e = +1$ since $e r = +1$), \eqref{eq:out-forms} gives $[g] = \beta^n (\beta\delta)^\epsilon$ or $\delta^{-n}(\beta\delta)^{n+\epsilon}$ ($\epsilon \in \{0,1\}$). Any right factor $b$ extending to $\widetilde{b} : E \to E$ is absorbed by $\id_X \sqcup \widetilde{b} : M(g_1 \circ b) \xrightarrow{\sim} M(g_1)$, which is the identity on $X$ and therefore fixes $B^4_{1/2}$, $\partial W = S^3$, and the core disk pointwise. Thus $(W, D')$ is smoothly diffeomorphic relative to $S^3$ to $D_n = D(\delta^{-n}) \simeq D(\beta^n)$, whose inclusion kernel on $\Pi$ is $\delta^{-n}(K_0) = \beta^n(K_0) = K_{-n}$. (A general left factor extending over $X$, such as $f$, does not preserve $B^4_{1/2}$ or the core disk and cannot be removed.) If $g$ has negative height ($r = -1$), then $i \circ g$ has positive orientation and positive height, so $(i \circ g)$ reduces relative to $S^3$ to $\delta^{-n}$. Choose the ball extension of the inversion by an isotopy to the identity inside $B^4_{1/2}$, keeping the map radially constant throughout $1/2\leq r\leq1$. Because the extension $I_X : X \to X$ of Lemma~\ref{lem:trace-extensions} preserves $B^4_0$ and the core disk while acting on $(S^3, U)$ by the chosen inversion $i_{S^3}$, applying $I_X^{-1}$ on $X$ identifies $(W, D')$ relative to $S^3$ with $i D_n$, whose inclusion kernel on $\Pi$ is $i_*(K_{-n})$. Direct substitution with $I_A = (xYX, xyXYX)$ gives $I_A \circ \theta = \Inn_A(C) \circ \theta_+^{-1} \circ I_A$, and since $i(p) = p^{-1}$ we obtain $i_*(K_j) = K^+_{1-j}$, so $i D_n$ has kernel $K^+_{1+n}$.

To verify uniqueness in~(2) and~(3), observe that $K_{-n}$ ($n \in \ZZ$) are pairwise distinct, $K^+_{1+n}$ ($n \in \ZZ$) are pairwise distinct, and $K_{-m} \neq K^+_{1+n}$ for all $m, n \in \ZZ$ because $\Pi / K_{-m}$ and $\Pi / K^+_{1+n}$ have single-step fiber monodromy traces $-1$ and $+1$ on $H_1(A;\ZZ)$ at height~$+1$ (equality of kernels would identify the same element $p$ of height $+1$). Any topological pair homeomorphism $F : (B^4, D') \to (B^4, D'')$ restricts to a knot-pair homeomorphism $F|_{S^3} : (S^3, U) \to (S^3, U)$, descending to $[F_*] \in \Out(\Pi)$ and carrying the inclusion kernel of $D'$ to that of $D''$ by naturality on open complements. If $F$ fixes $S^3$ pointwise---or more generally preserves the orientation of $U$---then Lemma~\ref{lem:meridian-stab} gives $[F_*] = 1 \in \Out(\Pi)$, so the kernels coincide and all entries of $\{D_n, i D_n\}_{n \in \ZZ}$ are pairwise distinct (in $B^4$, smooth pair diffeomorphism rel $S^3$ coincides with smooth ambient isotopy rel $S^3$ by \cite[Proposition~2.1]{MZ25}, followed by isotopy extension). If $F$ reverses the orientation of $U$, then $[F_*] = [i_*]$ exchanges $K_{-n} \leftrightarrow K^+_{1+n}$, which is smoothly realized by extending $i_{S^3}$ over $B^4$.

Finally, forming the interior connected sum $D_m \# S_1$ with any locally flat two-knot $S_1 \subset S^4$ replaces $\pi_1(B^4 \setminus D_m)$ by the amalgamated free product $\pi_1(B^4 \setminus D_m) *_{\langle \mu_U \rangle} \pi_1(S^4 \setminus S_1)$ by van Kampen's theorem (compare \cite[Proposition~1.3]{MM25}). Because $\mu_U$ has infinite order in $H_1$ of both factors, $\langle \mu_U \rangle \cong \ZZ$ injects into both factors, so $\pi_1(B^4 \setminus D_m)$ injects into $\pi_1(B^4 \setminus (D_m \# S_1))$ and the boundary inclusion kernel from $\pi_1(S^3 \setminus U)$ remains unchanged, preserving $m = n$.
\end{proof}

\begin{proposition}\label{prop:algebraic-bridge}
Identify $\GFib = F(a,b) \rtimes_\sigma \langle t \rangle$, where $\sigma(a) = b$, $\sigma(b) = ab$, and $C' = abAB$. For every $j \in \ZZ$, the assignment $(x, y, p) \mapsto (aB, b, (C')^j t^{-1})$ induces an isomorphism $\Pi / K_j \xrightarrow{\sim} \GFib$ sending the directed meridian $xyyp$ to $m_j = ab (C')^j t^{-1}$. Setting $Z = BAB \in F(a,b)$, conjugation of the \emph{inverse} meridian $m_{-n}^{-1}$ on the $D_n$ row ($j = -n$) gives
\begin{equation}\label{eq:slicemark-conj}
(Z t^{-1})\, m_{-n}^{-1}\, (Z t^{-1})^{-1} = (BABabb)^n t = \nu_n \in \GFib \qquad (n \in \ZZ).
\end{equation}
The elements $\{\nu_n\}_{n \in \ZZ}$ normally generate $\GFib$, are pairwise inequivalent under the full group $\Aut(\GFib)$ via the closed-lattice class-four invariant $\iota_4(\nu_n) = -n$, and have Eisenstein holonomy trace $\tau(\nu_n) = 12n^2 + 6n + 2$.
\end{proposition}

\begin{proof}
Under the basis isomorphism $F(x,y) \xrightarrow{\sim} F(a,b)$ sending $(x, y) \mapsto (aB, b)$, we have $X \mapsto (aB)^{-1} = bA$ and $Y \mapsto B$, so $C = xyXY \mapsto (aB)b(bA)B = abAB = C'$. Since $\sigma^{-1} = (bA, a)$, substituting $(x, y) \mapsto (aB, b)$ into $\theta = (XYX, xy)$ gives $(bA) B (bA) = b A^2 = \sigma^{-1}(aB)$ and $(aB)b = a = \sigma^{-1}(b)$. Since $\sigma^{-1}(C')=(bA)a(aB)A=baBA=(C')^{-1}$, conjugation by $(C')^j t^{-1}$ on $F(a,b)$ coincides with $T_j$ under $(x,y) \mapsto (aB, b)$, establishing $\Pi / K_j \cong \GFib$ and $xyyp \mapsto (aB)b^2 (C')^j t^{-1} = ab (C')^j t^{-1} = m_j$. Now $m_{-n}^{-1} = t (C')^n BA$; conjugating first by $t^{-1}$ yields $(C')^n BA t$, and conjugating by $Z = BAB$ gives $Z (C')^n BA \sigma(Z^{-1}) t = (Z C' Z^{-1})^n (Z BA \sigma(Z^{-1})) t$. Since $Z C' Z^{-1} = BAB(abAB)bab = BABabb$ and $Z BA \sigma(Z^{-1})=(BAB)(BA)(abbab)=1$, \eqref{eq:slicemark-conj} follows. Gluing back a disk neighborhood kills the meridian and recovers the simply connected ball, so every $\nu_n$ normally generates.

Here is a direct lattice proof of the orbit assertion. Write $F=F(a,b)$ and $S_0=\pa{0}{1}{1}{1}$ for the action on column vectors. The fiber $F$ is the commutator subgroup since $I-S_0$ is unimodular. An automorphism cannot reverse height, since $S_0$ and $S_0^{-1}$ have distinct traces. Its fiber matrix must commute with $S_0$ and is $\pm S_0^k$. Indeed normalize its expanding-line eigenvalue by sign and powers into $[1,(1+\sqrt5)/2)$. For determinant $1$ the trace must be $2$, giving the identity by simultaneous diagonalization. For determinant $-1$ it must be zero, giving rational eigenspaces, impossible on the irrational eigenlines. The automorphism
\[
 \eta:(a,b,t)\longmapsto (A,B,bt)
\]
is an involution by substitution. Removing $\eta$ and conjugation by a power of $t$ as needed leaves the identity matrix. Nielsen's theorem then allows removal of an inner automorphism of $F$; any remaining correction to $t$ centralizes $F$ inside $F$, hence vanishes.

Write $wt$ for a height-one element. Conjugate by $c\in F$ so the new word $w_0=cw\sigma(c)^{-1}$ has displacement zero in the square lattice, taking $a,b$ as unit east and north steps. This specifies $[c]$ uniquely by $(I-S_0)[c]=-[w]$. For a closed word $v$, let $I(v)$ be the signed winding sum of its unit squares, weighting the square with lower left corner $(i,j)$ by $Q(i,j)=i^2+ij-j^2$. Equivalently, sum $+Q$ for counterclockwise squares and $-Q$ for clockwise ones in the unique finite cellular filling. The value adds under concatenation. Closed words are products of conjugates of $(C')^{\pm1}$. Since $\sigma(C')=(C')^{-1}$ and $Q(j,i+j)=-Q(i,j)$, we have $I(\sigma(v))=I(v)$. Thus changing $c$ by left multiplication by a closed word leaves $I(w_0)$ unchanged.

Set $\iota_4(wt)=I(w_0)$. It is invariant under fiber conjugations by the choice-independence just proved, hence also under conjugation by $t$ since $t(wt)t^{-1}=w^{-1}(wt)w$. For $\eta(w_0t)$ use the closing conjugator $ab$. The transformed walk is centrally reflected, translated by $(1,1)$ and followed by the loop $(ab)b\sigma(ab)^{-1}=C'$. Square indices become $(-i,-j)$ and the added weight is zero. This proves full automorphism invariance. The functional factors through the class-four nilpotent quotient of $F$ on fiber words: commutating a closed chain with a letter takes a translated difference, and three differences annihilate the quadratic weight on the commutator subgroup. In the present family $[Z]=(-1,-2)^t$ and $Q(-1,-2)=-1$, giving $-n$ for every integer $n$.

For the stated trace, take $\omega^2+\omega+1=0$ with $\omega\ne1$. Represent $a,b$ linearly by
\[
 A_0=\pa{2+\omega}{1}{-1}{0},\quad B_0=\pa{1}{\omega}{\omega}{-\omega},
 \qquad T_0=\pa{0}{-\omega}{1}{1}.
\]
Let $t$ act by $T_0$ acting on conjugated inputs, i.e.\ $z\mapsto T_0\overline z$. Multiplying verifies $T_0\overline{A_0}=B_0T_0$ and $T_0\overline{B_0}=A_0B_0T_0$. Denote the trace of the square of an odd-height action by $\tau$. For $R$ the matrix of $ZC'Z^{-1}$, $N=R+I$ has $N^2=0$, so $R^n=(-1)^n(I-nN)$ even for $n<0$. The constant, linear and quadratic coefficients of
$\tr((I-nN)T_0(I-n\overline N)\overline{T_0})$ are $2,6,12$, respectively, by multiplication. This gives the formula without extrapolating from a finite sample.
\end{proof}

\begin{remark}\label{rem:presentation-vs-ribbon}
We record the scope of separate algebraic results in \texttt{Frontier.FibSliceTower}, without using them in the geometric proofs. The tested two-generator one-relator property asks for an epimorphism $F_2\to\GFib$ taking its first generator to $\nu_n$ and having kernel normally generated by one word. The formal result gives exactly $n=0,-1$. The stronger predicate $\mathrm{Two}$ asks for an isomorphism from a two-vertex word-labelled tree group sending its root to the mark. It holds exactly at $n=0$. Inverting both generators preserves this form of presentation, with labels translated accordingly. A one-band ribbon disk gives such a presentation by its two minima and joining saddle. For $n\ne0$ the test therefore excludes such a presentation of $D_n$ but leaves multi-band ribbonness undecided.

The same sources identify $\eta(\nu_1)$ up to conjugacy with the project mark called \wrd{fibMark}, and prove unstabilized Andrews--Curtis triviality of the particular pair $(a^2bAb^{-2},a^2BAb)$ at $n=-1$. Their three-vertex stars realize the separate marks $b^m t$ for all $m\in\ZZ$. An abstract tree presentation specifies no boundary knot.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:fibered-exhaustion}]
For the forward direction, $U$ is fibered of genus~$2$ by the proof of Lemma~\ref{lem:chart-words} and the seed disk $D \subset B^4$ has two local minima, so Miller's theorem \cite[Corollary~1.13]{Mi21} extends the knot-exterior fibration across $E$ to a smooth handlebody fibration $E \to S^1$ restricting to the closed surface fibration on $\partial E = Y$; Proposition~\ref{prop:saddle-handle} ensures $\pi_1(\partial E) \twoheadrightarrow \pi_1(E)$.

Conversely, let $D' \subset W$ be any smooth fibered homotopy-ribbon disk for $U$ with compact exterior $E'$. Passing to a component return map if needed, choose a connected compact orientable three-manifold fiber $H$ of $E' \to S^1$. Because $\mu_U$ generates both $H_1(Y;\ZZ)$ and $H_1(E';\ZZ)$, $\partial H \subset Y$ is also a connected fiber, hence a closed genus-two surface with $\pi_1(\partial H) = S$, and comparing height exact sequences shows that $q : \pi_1(\partial H) \to \pi_1(H)$ is surjective. By rational homology surjectivity $H_1(\partial H;\QQ) \twoheadrightarrow H_1(H;\QQ)$ and Poincar\'e--Lefschetz duality on $(H, \partial H)$, $H_2(H;\QQ) = 0$. Cut $H$ iteratively along compressing disks until every component has either sphere boundary or incompressible positive-genus boundary (terminating by boundary complexity). Since reconstructing $H$ attaches three-dimensional $1$-handles, each piece $H_0$ retains $b_2(H_0) = 0$ and connected boundary $\partial H_0$, and $\pi_1(\partial H_0) \to \pi_1(H_0)$ remains surjective (collapse the attaching disks inside $\partial H_0$ and retract complementary pieces onto points of $\partial H_0$ joined along the $1$-handles). An incompressible $\partial H_0$ of genus $g_0 \ge 1$ would yield an isomorphism $\pi_1(\partial H_0) \xrightarrow{\sim} \pi_1(H_0)$ by the loop theorem, contradicting $\dim_{\QQ}\ker(H_1(\partial H_0;\QQ) \to H_1(H_0;\QQ)) = g_0 > 0$. Thus every piece is simply connected with $S^2$ boundary, hence a $3$-ball by three-dimensional Poincar\'e and smooth Schoenflies, proving that $H$ is a genus-two handlebody with $\pi_1(H) \cong F_2$.

Let $T \in \Aut(\pi_1(H))$ be conjugation by a lift of $p \in \Pi$, and set $B = (q|_A)_*$ and $M_T = T_*$ on $H_1(\pi_1(H);\QQ) \cong \QQ^2$. From \eqref{eq:pi-pres} and surjectivity of $q$, $B \Phi = M_T^2 B$ and $\im B + \im(M_T B) = \QQ^2$. Since the characteristic polynomial $t^2 - 3t + 1$ of $\Phi$ is irreducible over $\QQ$, $\ker B$ is either zero or the whole space. The latter contradicts the image sum, so $\ker B = 0$, so $B$ is invertible over $\QQ$, $\det M_T^2 = \det \Phi = 1$, $\tr M_T^2 = 3$, and $q(x), q(y)$ do not commute in $\pi_1(H) \cong F_2$, forcing $q(C) \neq 1$. Realize the outer class of $T^2$ on a once-bordered torus $P_1$; since $\tr M_T^2 = 3$, the interior of its mapping torus $N_1$ is finite-volume hyperbolic, and because $T^2(q(C)) = q(p^2 C p^{-2}) = q(C)$, $q(C)$ and the stable letter generate a $\ZZ^2$ subgroup of $\pi_1(N_1)$. By \cite[Theorem~1.11 of the cited preprint]{AFW15}, this $\ZZ^2$ is conjugate into the peripheral cusp subgroup of $N_1$; being at height zero, $q(C)$ is conjugate in $\pi_1(P_1)$ to a nonzero power of $\partial P_1$. Realizing $q|_A : P_0 \to P_1$ continuously and adjusting on the boundary collar gives nonzero boundary degree, hence nonzero relative degree on $(P_0, \partial P_0) \to (P_1, \partial P_1)$. Therefore $(q|_A)(\pi_1(P_0))$ has finite index $l \ge 1$ in $\pi_1(P_1) \cong F_2$ (noncompact covers have vanishing top relative homology), and Schreier rank $1 + l \le 2$ forces $l = 1$. By Hopficity of $F_2$, $q|_A : A \xrightarrow{\sim} \pi_1(H)$ is an isomorphism. Identifying $\pi_1(H)$ with $A$ via $q|_A$ yields $T^2 = \phi$ and $T(C) = C^{-1}$ on the nose; hence $\det M_T = -1$, $\tr M_T = \pm 1$, and Cayley--Hamilton $M_T^2 = (\tr M_T) M_T + I_2$ gives $M_T = (\Phi - I_2)/\tr M_T \in \{\theta_*, \theta_{+*}\}$. By Nielsen's theorem \cite{Ni24} and malnormality of $\langle C \rangle$, $T = \Inn_A(C^j)\theta$ or $\Inn_A(C^j)\theta_+$, so $\ker(\Pi \to \pi_1(E'))$ is $K_j$ or $K^+_j$.

We claim that any boundary diffeomorphism $\psi : \partial E_1 \xrightarrow{\sim} \partial E_2$ between two such handlebody bundles carrying $\ker(\pi_1(\partial E_1) \to \pi_1(E_1))$ to $\ker(\pi_1(\partial E_2) \to \pi_1(E_2))$ extends to a smooth diffeomorphism $E_1 \xrightarrow{\sim} E_2$. Reversing the base $S^1$ of $E_2$ if needed so heights match, the page subgroup $S$ is fixed. By the Dehn--Nielsen--Baer theorem \cite[Theorem~8.1]{FM12}, the induced page automorphism is realized up to $\Inn(S)$ by a surface diffeomorphism $f_0 : \partial H_1 \xrightarrow{\sim} \partial H_2$ conjugating the surface monodromies up to smooth isotopy. Interpolating that isotopy (stationary near the endpoints) constructs a bundle diffeomorphism $\widehat{f} : \partial E_1 \xrightarrow{\sim} \partial E_2$ agreeing with $\psi_*$ on $S$ after inner adjustment; their images of $p$ then differ by an element of $Z(S) = \{1\}$, so $\widehat{f}$ is smoothly isotopic to $\psi$ on $\partial E_1$ by Waldhausen's theorem \cite{Wa68}. Under $f_0$, the boundary curves of a meridian disk cut system of $H_1$ map to disjoint curves in $\partial H_2$ that are null-homotopic in $H_2$ by equality of kernels, hence bound disjoint compressing disks in $H_2$ by Dehn's lemma and innermost-circle surgery. Cutting $H_1$ and $H_2$ along these disk systems leaves $3$-balls, so $f_0$ extends to a handlebody diffeomorphism $F_0 : H_1 \xrightarrow{\sim} H_2$. Lifting the boundary monodromy interpolation along a collar of $\partial H_2$ produces at the return end a handlebody self-diffeomorphism restricting to $\id_{\partial H_2}$, which is smoothly isotopic to $\id_{H_2}$ relative to $\partial H_2$ by Sun and Zhao \cite[Theorem~1.3]{SZ19}. Absorbing this relative isotopy and the collar isotopy between $\widehat{f}$ and $\psi$ gives the smooth extension $E_1 \xrightarrow{\sim} E_2$. Since every kernel $K_j, K^+_j$ is realized by an exterior diffeomorphic to $E$ in Theorem~\ref{thm:mirror-classification}, applying this extension to $\id_Y$ shows $E' \cong E$.

Finally, let $\tau_0 : P_0 \to P_0$ be a based diffeomorphism realizing $\theta$ and reflecting $\partial P_0$. Form the mapping torus of $(z, s) \mapsto (\tau_0(z), -s)$ on $P_0 \times [-1, 1]$. Basing $\partial(P_0 \times [-1,1])$ at the midpoint of the vertical interval over the basepoint, with $x,y$ on the top copy, take as $u,v$ on the bottom their images under the return map. The two boundary words are inverse, the second return is $\theta^2=\phi$, and inclusion sends $u,v$ to $\theta(x),\theta(y)$. Thus the boundary has group $\Pi$ with inclusion kernel $K_0$, and Waldhausen rigidity realizes this identification with $Y$, so the extension lemma identifies this bundle smoothly with $E$. Projecting out $[-1, 1]$ exhibits $E$ as the orientable interval bundle over the nonorientable mapping torus of $\tau_0$, whose inverse monodromy in the basis $(b, a)$ of Proposition~\ref{prop:algebraic-bridge} has homology matrix $\pa{1}{1}{1}{0}$ and is therefore the compact core of the Gieseking manifold \cite[\S3.4]{BR20}.
\end{proof}

\section{The link construction and genus-five bundle at \texorpdfstring{$\Ksix$}{18nh\_00000601}}\label{sec:link-601}

We now turn to the $77$-crossing zero-framed link $L = U \cup K_{601}$ in Figure~\ref{fig:link-77}, keeping its conclusion strictly distinct from the infinite family of Theorem~\ref{thm:mirror-classification}. Table~\ref{tab:simplicial-maps} summarizes the certified simplicial exterior maps used here and in Section~\ref{sec:seed-trace}.

\begin{figure}[ht]
\centering
\resizebox{0.90\linewidth}{!}{\begin{tikzpicture}[x=13.4000pt,y=13.4000pt,line cap=round,line join=round,line width=1.15pt]
\draw[dk,rounded corners=2.1pt] (7,3.755) -- (7,2) -- (7,1) -- (8.755,1);
\draw[dk,rounded corners=2.1pt] (9.245,1) -- (22,1) -- (22,1.755);
\draw[dk,rounded corners=2.1pt] (22,2.245) -- (22,13) -- (22,16) -- (21,16) -- (20,16) -- (19,16) -- (19,16.755);
\draw[dk,rounded corners=2.1pt] (19,17.245) -- (19,18) -- (20.755,18);
\draw[dk,rounded corners=2.1pt] (21.245,18) -- (22,18) -- (22,19) -- (21,19) -- (13,19) -- (13,20) -- (13,20.755);
\draw[dk,rounded corners=2.1pt] (13,21.245) -- (13,22.755);
\draw[dk,rounded corners=2.1pt] (13,23.245) -- (13,24) -- (11,24) -- (11,23) -- (11,21) -- (11,17) -- (11,15) -- (10.245,15);
\draw[dk,rounded corners=2.1pt] (9.755,15) -- (9.245,15);
\draw[dk,rounded corners=2.1pt] (8.755,15) -- (3,15) -- (3,10.245);
\draw[dk,rounded corners=2.1pt] (3,9.755) -- (3,9.245);
\draw[dk,rounded corners=2.1pt] (3,8.755) -- (3,7.245);
\draw[dk,rounded corners=2.1pt] (3,6.755) -- (3,6) -- (5,6) -- (6,6) -- (7,6) -- (8,6) -- (9,6) -- (9,6.755);
\draw[dk,rounded corners=2.1pt] (9,7.245) -- (9,7.755);
\draw[dk,rounded corners=2.1pt] (9,8.245) -- (9,8.755);
\draw[dk,rounded corners=2.1pt] (9,9.245) -- (9,10) -- (9,14) -- (9,15) -- (9,21) -- (10.755,21);
\draw[dk,rounded corners=2.1pt] (11.245,21) -- (13,21) -- (21,21) -- (23,21) -- (23,20) -- (23,13) -- (22.245,13);
\draw[dk,rounded corners=2.1pt] (21.755,13) -- (21.245,13);
\draw[dk,rounded corners=2.1pt] (20.755,13) -- (20.245,13);
\draw[dk,rounded corners=2.1pt] (19.755,13) -- (19,13) -- (18.245,13);
\draw[dk,rounded corners=2.1pt] (17.755,13) -- (15.245,13);
\draw[dk,rounded corners=2.1pt] (14.755,13) -- (14,13) -- (14,12) -- (14,11.245);
\draw[dk,rounded corners=2.1pt] (14,10.755) -- (14,10.245);
\draw[dk,rounded corners=2.1pt] (14,9.755) -- (14,8) -- (14,7) -- (14,3.245);
\draw[dk,rounded corners=2.1pt] (14,2.755) -- (14,2) -- (9.245,2);
\draw[dk,rounded corners=2.1pt] (8.755,2) -- (7.245,2);
\draw[dk,rounded corners=2.1pt] (6.755,2) -- (6,2) -- (6,3.755);
\draw[dk,rounded corners=2.1pt] (6,4.245) -- (6,5) -- (6,5.755);
\draw[dk,rounded corners=2.1pt] (6,6.245) -- (6,7) -- (5.245,7);
\draw[dk,rounded corners=2.1pt] (4.755,7) -- (3,7) -- (2,7) -- (2,9) -- (2,10) -- (2,23) -- (10.755,23);
\draw[dk,rounded corners=2.1pt] (11.245,23) -- (13,23) -- (25,23) -- (25,20) -- (24,20) -- (23.245,20);
\draw[dk,rounded corners=2.1pt] (22.755,20) -- (21.245,20);
\draw[dk,rounded corners=2.1pt] (20.755,20) -- (13.245,20);
\draw[dk,rounded corners=2.1pt] (12.755,20) -- (12,20) -- (12,17.245);
\draw[dk,rounded corners=2.1pt] (12,16.755) -- (12,14.245);
\draw[dk,rounded corners=2.1pt] (12,13.755) -- (12,10) -- (14,10) -- (15,10) -- (16,10) -- (17,10) -- (17,8) -- (16.245,8);
\draw[dk,rounded corners=2.1pt] (15.755,8) -- (15.245,8);
\draw[dk,rounded corners=2.1pt] (14.755,8) -- (14.245,8);
\draw[dk,rounded corners=2.1pt] (13.755,8) -- (10,8) -- (9,8) -- (7,8) -- (7,6.245);
\draw[dk,rounded corners=2.1pt] (7,5.755) -- (7,5) -- (7,4.245);
\fill[dk] (15.75,1) -- (15.33,0.86) -- (15.33,1.14) -- cycle;
\draw[rust,rounded corners=2.1pt] (21,19.245) -- (21,20) -- (21,20.755);
\draw[rust,rounded corners=2.1pt] (21,21.245) -- (21,22) -- (24,22) -- (24,20.245);
\draw[rust,rounded corners=2.1pt] (24,19.755) -- (24,2) -- (22,2) -- (15,2) -- (15,3) -- (15,7) -- (15,8) -- (15,9.755);
\draw[rust,rounded corners=2.1pt] (15,10.245) -- (15,10.755);
\draw[rust,rounded corners=2.1pt] (15,11.245) -- (15,12) -- (15,13) -- (15,13.755);
\draw[rust,rounded corners=2.1pt] (15,14.245) -- (15,15) -- (19,15) -- (19,13.245);
\draw[rust,rounded corners=2.1pt] (19,12.755) -- (19,12.245);
\draw[rust,rounded corners=2.1pt] (19,11.755) -- (19,11) -- (20,11) -- (20,12) -- (20,13) -- (20,15.755);
\draw[rust,rounded corners=2.1pt] (20,16.245) -- (20,17) -- (19,17) -- (12,17) -- (11.245,17);
\draw[rust,rounded corners=2.1pt] (10.755,17) -- (10,17) -- (10,15) -- (10,14) -- (10,10) -- (10,9.245);
\draw[rust,rounded corners=2.1pt] (10,8.755) -- (10,8.245);
\draw[rust,rounded corners=2.1pt] (10,7.755) -- (10,7.245);
\draw[rust,rounded corners=2.1pt] (10,6.755) -- (10,4) -- (9,4) -- (8,4) -- (7,4) -- (6,4) -- (1.245,4);
\draw[rust,rounded corners=2.1pt] (0.755,4) -- (0,4) -- (0,10) -- (1.755,10);
\draw[rust,rounded corners=2.1pt] (2.245,10) -- (3,10) -- (4,10) -- (8.755,10);
\draw[rust,rounded corners=2.1pt] (9.245,10) -- (9.755,10);
\draw[rust,rounded corners=2.1pt] (10.245,10) -- (11,10) -- (11,9) -- (10,9) -- (9,9) -- (5,9) -- (5,7) -- (5,6.245);
\draw[rust,rounded corners=2.1pt] (5,5.755) -- (5,5) -- (5.755,5);
\draw[rust,rounded corners=2.1pt] (6.245,5) -- (6.755,5);
\draw[rust,rounded corners=2.1pt] (7.245,5) -- (7.755,5);
\draw[rust,rounded corners=2.1pt] (8.245,5) -- (9,5) -- (9,4.245);
\draw[rust,rounded corners=2.1pt] (9,3.755) -- (9,3) -- (9,2) -- (9,1) -- (9,0) -- (1,0) -- (1,4) -- (1,9) -- (1.755,9);
\draw[rust,rounded corners=2.1pt] (2.245,9) -- (3,9) -- (4,9) -- (4,9.755);
\draw[rust,rounded corners=2.1pt] (4,10.245) -- (4,14) -- (8.755,14);
\draw[rust,rounded corners=2.1pt] (9.245,14) -- (9.755,14);
\draw[rust,rounded corners=2.1pt] (10.245,14) -- (12,14) -- (15,14) -- (18,14) -- (18,13) -- (18,12) -- (18,3) -- (15.245,3);
\draw[rust,rounded corners=2.1pt] (14.755,3) -- (14,3) -- (9.245,3);
\draw[rust,rounded corners=2.1pt] (8.755,3) -- (8,3) -- (8,3.755);
\draw[rust,rounded corners=2.1pt] (8,4.245) -- (8,5) -- (8,5.755);
\draw[rust,rounded corners=2.1pt] (8,6.245) -- (8,7) -- (9,7) -- (10,7) -- (13.755,7);
\draw[rust,rounded corners=2.1pt] (14.245,7) -- (14.755,7);
\draw[rust,rounded corners=2.1pt] (15.245,7) -- (16,7) -- (16,8) -- (16,9.755);
\draw[rust,rounded corners=2.1pt] (16,10.245) -- (16,11) -- (15,11) -- (14,11) -- (13,11) -- (13,12) -- (13.755,12);
\draw[rust,rounded corners=2.1pt] (14.245,12) -- (14.755,12);
\draw[rust,rounded corners=2.1pt] (15.245,12) -- (17.755,12);
\draw[rust,rounded corners=2.1pt] (18.245,12) -- (19,12) -- (19.755,12);
\draw[rust,rounded corners=2.1pt] (20.245,12) -- (21,12) -- (21,13) -- (21,15.755);
\draw[rust,rounded corners=2.1pt] (21,16.245) -- (21,18) -- (21,18.755);
\fill[rust] (24,10.75) -- (23.86,11.17) -- (24.14,11.17) -- cycle;
\end{tikzpicture}}
\caption{The $77$-crossing link $L = U \cup K_{601}$, with $15$ self-crossings on $U$ (dark), $18$ self-crossings on $K_{601}$ (red), $44$ mixed crossings, and $\lk_{S^3}(U, K_{601}) = 0$. Attaching zero-framed $2$-handles to both components and capping by two $3$-handles and one $4$-handle gives standard $S^4$.}\label{fig:link-77}
\end{figure}

\begin{table}[ht]
\centering
\small
\caption{Certified simplicial isomorphisms of triangulated exteriors in source cusp order, verified identically by cup pairings and loop periods. Here $P_0 = \diag(1,-1)$, $W = \pa{0}{1}{1}{0}$, and $H = \pa{0}{-1}{-1}{1}$.}\label{tab:simplicial-maps}
\begin{tabular}{@{}lcrl@{}}
\toprule
Source and target exteriors & Tets & Sign & Cusp matrices \\
\midrule
local row-$4$ belt on $U \to \mathcal{B}$ & 11 & $+1$ & $I,\, -I$ \\
$U \subset \mathcal{B}$ or $L \to U \subset \mathcal{F}$ & 7 & $+1$ & $I$ \\
$U \to \mathrm{K13n469}$ (SnapPy census) & 7 & $-1$ & $P_0$ \\
$K_{601} \subset L \to \Ksix$ (DG census) & 14 & $+1$ & $-I$ \\
$U \to U$ (knot inversion) & 7 & $+1$ & $-I$ \\
$\mathcal{F} \to \mathcal{F}$ (cusp exchanges) & 20 & $\mp 1$ & \eqref{eq:f-exchanges} \\
$\mathcal{B}(0,-) \to L(0,-)$ & 24 & $+1$ & $I$ and $-I$ \\
$\mathcal{B}(0,-) \to \mathcal{B}(0,-)$ (exterior symmetries) & 24 & $+1,-1$ & $-I$ and $P_0$ \\
\wrd{before\_slide} (dots filled along $\lambda$) $\to L$ & 28 & $-1$ & $-W,\, H$ \\
\wrd{dual\_link} of \cite{Ya26} $\to L$ & 28 & $-1$ & $P_0,\, -P_0$ \\
\wrd{13n469\_and\_U} of \cite{Ya26} $\to \mathcal{B}$ & 11 & $-1$ & $-P_0,\, -P_0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:link-601}]
By row~$7$ of Table~\ref{tab:simplicial-maps}, filling only the zero-longitude of $U$ produces two orientation-preserving simplicial diffeomorphisms $\mathcal{B}(0,-) \xrightarrow{\sim} L(0,-)$ with cusp matrices $+I$ and $-I$ on the open second cusp. Extending across meridian filling yields orientation-preserving self-diffeomorphisms of $Y = \Zer(U)$ sending the framed belt $(c, 0)$ to $(K_{601}, 0)$. Hence double zero-surgery $S^3_{0,0}(L)$ is diffeomorphic to $S^3_{0,0}(\mathcal{B}) \cong \#^2(\sph)$, and extending across the $0$-framed $2$-handle on $K_{601}$ and the genus-two $3$-/$4$-handle cap via Laudenbach--Po\'enaru \cite{LP72,Mo24} identifies the relative handlebody on $K_{601}$ with an unmarked copy of $E$. Theorem~\ref{thm:all-gluings} therefore identifies the capped four-manifold with standard $S^4$. Puncturing $B^4_{1/2}$ inside the original $0$-handle as in the proof of Theorem~\ref{thm:mirror-classification} leaves a standard $4$-ball containing the two disjoint extended $2$-handle cores $D_{U,L} \sqcup D_{601}$ bounded by $U \cup K_{601}$. Turning the handlebody upside down from the $4$-handle makes the two $3$-handles into two $1$-handles and the two $2$-handles into dual $2$-handles whose cocores are $D_{U,L}$ and $D_{601}$; drilling either disk deletes its dual $2$-handle and leaves handles of indices $0, 1, 2$ only, proving~(1) and handle-ribbonness in~(2).

To identify $D_{U,L}$ in Theorem~\ref{thm:mirror-classification}, substitute $u = T_{-1}(x), v = T_{-1}(y)$ into the image in $S$ of the word for $K_{601}$ from Lemma~\ref{lem:chart-words}; free cancellation reduces the image to~$1$, so $\langle\!\langle K_{601} \rangle\!\rangle_\Pi \subseteq K_{-1}$. By the framed diffeomorphism $(Y, c_0) \xrightarrow{\sim} (Y, K_{601,0})$, $\Pi / \langle\!\langle K_{601} \rangle\!\rangle_\Pi$ is isomorphic to $\Pi / K_0 \cong \GFib$. Because $\GFib = F_2 \rtimes \ZZ$ is finitely generated and residually finite (separate nonzero heights in $\ZZ$, and separate nontrivial fiber elements in characteristic finite quotients of $F_2$ extended by the cyclic action modulo its finite order), $\GFib$ is Hopfian, forcing $\langle\!\langle K_{601} \rangle\!\rangle_\Pi = K_{-1}$, which is the kernel of $D_1$. Both positive comparisons must preserve height, since otherwise the induced isomorphism between the marked-time quotients would have to conjugate a trace $-1$ matrix to its trace $+1$ inverse. Hence they have the two forms in \eqref{eq:out-forms} shifting $K_0$ to $K_{-1}$. In fact, $[K_{601}] = (1, 3, -2, -5)^t \in H_1(S;\ZZ)$ satisfies $h_*^3[K_{601}] = (-1,-1,0,1)^t = [c]$; since $\beta$ acts by $+I_4$ and $\delta$ by $-I_4$ on $H_1(S;\ZZ)$, the two maps $+I$ and $-I$ from $\mathcal{B}(0,-)$ to $L(0,-)$ represent $\beta$ and $\beta^2\delta = \delta^{-1}$, respectively.

To prove~(3), let $V$ be the two-cusped manifold (ordered cusps blue, green) obtained from the red $+1$ Dehn filling of the RBG diagram \wrd{18nh\_00000601\_0} of \cite[Table~11]{DG25,DGdata}. Filling the green zero-longitude of $V$ gives the exterior of the $31$-crossing zero-surgery friend $K_B$ by $+I$, while filling the blue zero-longitude gives the census exterior of $\Ksix$ by $-I$. Smoothing crossing~$29$ of the $31$-row PD of $K_B$ and applying local Reidemeister simplifications and $41$ Reidemeister~III moves reduces $K_B$ to a two-component unlink, specifying a two-minimum ribbon disk $D_B \subset B^4$ for $K_B$ with local belt $c_{29}$. Using the \emph{single} three-cusped triangulation $Q$ (\wrd{triple.tri}, ordered cusps $(b, B_{\mathrm{bl}}, g)$) and $A_0 = \pa{0}{-1}{1}{0}$, simultaneous simplicial comparisons give:
\begin{table}[ht]
\centering
\small
\caption{Simultaneous Dehn fillings of $Q$ (\wrd{triple.tri}), in surviving source cusp order.}\label{tab:rbg-triple}
\begin{tabular}{@{}lcll@{}}
\toprule
Filled cusp of $Q$ & Tets & Target exterior (cusp order) & Cusp matrices \\
\midrule
$b : \mu$ & 24 & $V$ (blue, green) & $I,\, A_0$ \\
$B_{\mathrm{bl}} : \lambda$ & 28 & $L$ ($U, K_{601}$) & $I,\, A_0$ \\
$g : \mu$ & 21 & row-$29$ belt pair ($c_{29}, K_B$) & $-I,\, I$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent Filling both $B_{\mathrm{bl}} : \lambda$ and $g : \mu$ in $Q$ while keeping $b$ \emph{open} (since $A_0(\mu) = \lambda$, filling $g : \mu$ fills the zero-longitude of $K_{601}$ in row~$2$, and filling $B_{\mathrm{bl}} : \lambda$ fills the zero-longitude of $K_B$ in row~$3$) identifies the framed pair $(\Zer(K_{601}), U_0)$ with $(\Zer(K_B), c_{29,0})$ up to belt reversal $-I$. Extending across the relative $2$-handle and the Laudenbach--Po\'enaru cap \cite{LP72,Mo24} identifies the compact exterior $E_{601}$ smoothly with the compact exterior $E_B$ of the two-minimum ribbon disk $D_B$ of $K_B$.

It therefore suffices to prove that $K_B$ (and likewise $K_{601}$) is fibered of genus~$5$ and invoke Miller \cite[Corollary~1.13]{Mi21}. On the single-knot PDs with $n = 31$ and $n = 18$ crossings, number the Wirtinger meridians $m_1, \dots, m_n$ before undercrossings in traversal order, set $s = m_n$, and take Schreier height-kernel generators $X_{k,j} = s^k m_j s^{-k-1}$ ($X_{k,n} = 1$). Taking the first $n - 1$ crossing relators across consecutive level pairs from $0$ to $2h$ ($h = 4$ with $240$ single-occurrence eliminations for $n = 31$; $h = 3$ with $102$ eliminations for $n = 18$), every generator on levels $h - 1, h, h + 1$ reduces to a word in the ten central level-$h$ survivors
\begin{gather*}
j \in \{1,6,13,18,19,20,21,24,29,30\} \quad (n = 31), \\
j \in \{1,2,3,4,7,8,11,12,13,15\} \quad (n = 18).
\end{gather*}
Letting $W_j \in F_{10}$ be the central level-$h$ words and $F_{\mathrm{sh}}, B_{\mathrm{sh}} : F_{10} \to F_{10}$ the substitutions read from levels $h + 1$ and $h - 1$, exact free reduction (\wrd{fibers.py}) verifies $F_{\mathrm{sh}} \circ B_{\mathrm{sh}} = B_{\mathrm{sh}} \circ F_{\mathrm{sh}} = \id_{F_{10}}$, compatibility on all $n - 1$ level neighbors, and vanishing of all $n$ Wirtinger relators (including the omitted $n$-th crossing) under $X_{k,j} \mapsto F_{\mathrm{sh}}^{k-h}(W_j)$. Hence $\ker(\mathrm{ht}) \cong F_{10}$. Irreducibility of the nontrivial knot exteriors and Stallings' theorem \cite[p.~95, Theorem~2]{St62} give fibrations with once-punctured genus-five fibers, and \cite[Corollary~1.13]{Mi21} applied to the two-minimum disk $D_B$ endows $E_B \cong E_{601}$ with a smooth genus-five handlebody bundle over $S^1$.
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{0.70\linewidth}{!}{\begin{tikzpicture}[x=15.2273pt,y=15.2273pt,line cap=round,line join=round,line width=1.15pt]
\draw[dk,rounded corners=2.1pt] (11.755,8) -- (11,8) -- (11,7) -- (11,6.245);
\draw[dk,rounded corners=2.1pt] (11,5.755) -- (11,5.245);
\draw[dk,rounded corners=2.1pt] (11,4.755) -- (11,4.245);
\draw[dk,rounded corners=2.1pt] (11,3.755) -- (11,3) -- (10.245,3);
\draw[dk,rounded corners=2.1pt] (9.755,3) -- (9.245,3);
\draw[dk,rounded corners=2.1pt] (8.755,3) -- (7.245,3);
\draw[dk,rounded corners=2.1pt] (6.755,3) -- (3,3) -- (2,3) -- (2,19) -- (2,20) -- (2,22) -- (10,22) -- (10,20.245);
\draw[dk,rounded corners=2.1pt] (10,19.755) -- (10,19.245);
\draw[dk,rounded corners=2.1pt] (10,18.755) -- (10,18.245);
\draw[dk,rounded corners=2.1pt] (10,17.755) -- (10,17.245);
\draw[dk,rounded corners=2.1pt] (10,16.755) -- (10,16) -- (14,16) -- (17,16) -- (18,16) -- (20,16) -- (20,13) -- (19,13) -- (18.245,13);
\draw[dk,rounded corners=2.1pt] (17.755,13) -- (17.245,13);
\draw[dk,rounded corners=2.1pt] (16.755,13) -- (15.245,13);
\draw[dk,rounded corners=2.1pt] (14.755,13) -- (14,13) -- (14,14) -- (14,15) -- (14,15.755);
\draw[dk,rounded corners=2.1pt] (14,16.245) -- (14,16.755);
\draw[dk,rounded corners=2.1pt] (14,17.245) -- (14,18) -- (10,18) -- (9,18) -- (8.245,18);
\draw[dk,rounded corners=2.1pt] (7.755,18) -- (3,18) -- (3,3.245);
\draw[dk,rounded corners=2.1pt] (3,2.755) -- (3,2.245);
\draw[dk,rounded corners=2.1pt] (3,1.755) -- (3,1.245);
\draw[dk,rounded corners=2.1pt] (3,0.755) -- (3,0) -- (7,0) -- (7,1) -- (7,2) -- (7,3) -- (7,3.755);
\draw[dk,rounded corners=2.1pt] (7,4.245) -- (7,4.755);
\draw[dk,rounded corners=2.1pt] (7,5.245) -- (7,5.755);
\draw[dk,rounded corners=2.1pt] (7,6.245) -- (7,9) -- (7,12) -- (7,13) -- (7,15) -- (8,15) -- (13.755,15);
\draw[dk,rounded corners=2.1pt] (14.245,15) -- (16.755,15);
\draw[dk,rounded corners=2.1pt] (17.245,15) -- (17.755,15);
\draw[dk,rounded corners=2.1pt] (18.245,15) -- (19,15) -- (19,13.245);
\draw[dk,rounded corners=2.1pt] (19,12.755) -- (19,10.245);
\draw[dk,rounded corners=2.1pt] (19,9.755) -- (19,8) -- (18,8) -- (17,8) -- (16,8) -- (12.245,8);
\fill[dk] (2,11) circle[radius=3.3pt];
\draw[blue,rounded corners=2.1pt] (7.245,12) -- (8,12) -- (8.755,12);
\draw[blue,rounded corners=2.1pt] (9.245,12) -- (9.755,12);
\draw[blue,rounded corners=2.1pt] (10.245,12) -- (12,12) -- (12.755,12);
\draw[blue,rounded corners=2.1pt] (13.245,12) -- (15,12) -- (16,12) -- (16,10) -- (16,8.245);
\draw[blue,rounded corners=2.1pt] (16,7.755) -- (16,6) -- (11,6) -- (10,6) -- (9,6) -- (7,6) -- (6,6) -- (6,9) -- (6.755,9);
\draw[blue,rounded corners=2.1pt] (7.245,9) -- (8,9) -- (8.755,9);
\draw[blue,rounded corners=2.1pt] (9.245,9) -- (9.755,9);
\draw[blue,rounded corners=2.1pt] (10.245,9) -- (12,9) -- (12,8) -- (12,7) -- (11.245,7);
\draw[blue,rounded corners=2.1pt] (10.755,7) -- (10.245,7);
\draw[blue,rounded corners=2.1pt] (9.755,7) -- (9.245,7);
\draw[blue,rounded corners=2.1pt] (8.755,7) -- (8,7) -- (8,8.755);
\draw[blue,rounded corners=2.1pt] (8,9.245) -- (8,11.755);
\draw[blue,rounded corners=2.1pt] (8,12.245) -- (8,12.755);
\draw[blue,rounded corners=2.1pt] (8,13.245) -- (8,14.755);
\draw[blue,rounded corners=2.1pt] (8,15.245) -- (8,18) -- (8,19) -- (8,20) -- (8,21) -- (9,21) -- (9,20.245);
\draw[blue,rounded corners=2.1pt] (9,19.755) -- (9,19.245);
\draw[blue,rounded corners=2.1pt] (9,18.755) -- (9,18.245);
\draw[blue,rounded corners=2.1pt] (9,17.755) -- (9,17) -- (10,17) -- (14,17) -- (17,17) -- (18,17) -- (21,17) -- (21,10) -- (19,10) -- (18.245,10);
\draw[blue,rounded corners=2.1pt] (17.755,10) -- (17.245,10);
\draw[blue,rounded corners=2.1pt] (16.755,10) -- (16.245,10);
\draw[blue,rounded corners=2.1pt] (15.755,10) -- (12,10) -- (12,11.755);
\draw[blue,rounded corners=2.1pt] (12,12.245) -- (12,14) -- (9,14) -- (9,13) -- (9,12) -- (9,9) -- (9,7) -- (9,6.245);
\draw[blue,rounded corners=2.1pt] (9,5.755) -- (9,5.245);
\draw[blue,rounded corners=2.1pt] (9,4.755) -- (9,4.245);
\draw[blue,rounded corners=2.1pt] (9,3.755) -- (9,3) -- (9,2) -- (7.245,2);
\draw[blue,rounded corners=2.1pt] (6.755,2) -- (3,2) -- (1,2) -- (0,2) -- (0,19) -- (0.755,19);
\draw[blue,rounded corners=2.1pt] (1.245,19) -- (1.755,19);
\draw[blue,rounded corners=2.1pt] (2.245,19) -- (7.755,19);
\draw[blue,rounded corners=2.1pt] (8.245,19) -- (9,19) -- (10,19) -- (17,19) -- (17,17.245);
\draw[blue,rounded corners=2.1pt] (17,16.755) -- (17,16.245);
\draw[blue,rounded corners=2.1pt] (17,15.755) -- (17,15) -- (17,13) -- (17,10) -- (17,8.245);
\draw[blue,rounded corners=2.1pt] (17,7.755) -- (17,5) -- (11,5) -- (10,5) -- (9,5) -- (7,5) -- (5,5) -- (5,12) -- (6.755,12);
\fill[blue] (0,10.5) circle[radius=3.3pt];
\draw[violet,rounded corners=2.1pt] (15,11.755) -- (15,11) -- (13,11) -- (13,12) -- (13,14) -- (13.755,14);
\draw[violet,rounded corners=2.1pt] (14.245,14) -- (15,14) -- (15,13) -- (15,12.245);
\draw[rust,rounded corners=2.1pt] (7.245,13) -- (8,13) -- (8.755,13);
\draw[rust,rounded corners=2.1pt] (9.245,13) -- (10,13) -- (10,12) -- (10,9) -- (10,7) -- (10,6.245);
\draw[rust,rounded corners=2.1pt] (10,5.755) -- (10,5.245);
\draw[rust,rounded corners=2.1pt] (10,4.755) -- (10,4.245);
\draw[rust,rounded corners=2.1pt] (10,3.755) -- (10,3) -- (10,1) -- (7.245,1);
\draw[rust,rounded corners=2.1pt] (6.755,1) -- (3,1) -- (1,1) -- (1,1.755);
\draw[rust,rounded corners=2.1pt] (1,2.245) -- (1,19) -- (1,20) -- (1.755,20);
\draw[rust,rounded corners=2.1pt] (2.245,20) -- (7.755,20);
\draw[rust,rounded corners=2.1pt] (8.245,20) -- (9,20) -- (10,20) -- (18,20) -- (18,17.245);
\draw[rust,rounded corners=2.1pt] (18,16.755) -- (18,16.245);
\draw[rust,rounded corners=2.1pt] (18,15.755) -- (18,15) -- (18,13) -- (18,10) -- (18,8.245);
\draw[rust,rounded corners=2.1pt] (18,7.755) -- (18,4) -- (11,4) -- (10,4) -- (9,4) -- (7,4) -- (4,4) -- (4,13) -- (6.755,13);
\end{tikzpicture}}
\caption{The $74$-crossing dotted Kirby diagram of $X_{\mathrm{DG}}$, redrawn on an orthogonal grid from \wrd{before\_slide} in Yaromych's ancillary data \cite{Ya26} (CC~BY~4.0). Dark and blue form a two-component dotted unlink; violet is $J(0)$, red is $R(+1)$, and a $4$-handle caps the boundary.}\label{fig:dotted-kirby}
\end{figure}

\begin{proposition}\label{prop:dotted-and-yaromych}
In the $74$-crossing dotted presentation of Figure~\ref{fig:dotted-kirby} (\wrd{before\_slide} of \cite{Ya26}):
\begin{enumerate}
\item The dark and blue dotted components form a two-component unlink. Filling only their zero-longitudes while leaving both $J$ and $R$ open gives a $28$-tetrahedron manifold mapping by an orientation-reversing simplicial diffeomorphism with cusp matrices $(-W, H)$ onto the exterior of $L = U \cup K_{601}$, identifying the capped dotted four-manifold directly with $S^4$ and the red cocore disk with $D_{601}$.
\item After the slide of \cite[Figure~6]{OS26} (\wrd{after\_slide} of \cite{Ya26}), omitting $J$ leaves a subhandlebody $X_R$ whose link exterior maps by $(I, -I, -I)$ on $17$ tetrahedra to the $12$-crossing three-component link of \cite[Figure~1]{Ya26}. In the two dotted meridians $x, y$, the red attaching curve reads $\wrd{YXyXyxY}$, which admits $24$ noncommuting solution pairs in $S_4$ (including $x = (0\,1)(2\,3)$, $y = (1\,2\,3)$), so $\pi_1(X_R)$ is nonabelian and $R$ cannot cancel either $1$-handle without slides over $J$.
\end{enumerate}
\end{proposition}

\begin{proof}
Erasing $J$ and $R$ and applying local simplifications and Reidemeister~III moves reduces the two dotted circles to two crossing-free loops. In row~$9$ of Table~\ref{tab:simplicial-maps}, $(-W, H)$ maps $(\lambda_J, \mu_J) \mapsto (-\mu_U, -\lambda_U)$ and $(\mu_R + \lambda_R, \mu_R) \mapsto (-\mu_{K_{601}}, -\lambda_{K_{601}})$. Filling the attaching slopes $\lambda_J$ and $\mu_R + \lambda_R$ therefore fills both meridians of $L$ to produce $S^3$; turning the dotted diagram upside down makes the belt circles of $J(0)$ and $R(+1)$ with their reverse surgery slopes $\mu_J$ and $\mu_R$ into the zero-framed link $L$, maps the cocore of $R(+1)$ to $D_{601}$, and caps by two $3$-handles and a $4$-handle via \cite{LP72}, yielding $S^4$ by Theorem~\ref{thm:link-601}(1) with no free framing twist. (Independently, row~$11$ of Table~\ref{tab:simplicial-maps} matches the unfilled auxiliary link \wrd{13n469\_and\_U} of \cite[Theorem~8]{Ya26} to $\mathcal{B}$ by $(-P_0, -P_0)$, so every gluing in \cite[Theorem~8]{Ya26} is covered by Theorem~\ref{thm:all-gluings}.) Statement~(2) follows by direct Wirtinger traversal of the $12$-crossing diagram with red meridian set to~$1$: dark edges read $x$, blue edges read $y$ on edges $10$ and $15$--$17$ and $Xyx$ on edges $11$--$14$, both dotted longitudes vanish, and red edges $0$--$9$ multiply to $\wrd{YXyXyxY}$, whereas a canceling $(1,2)$-pair has $\pi_1(S^1 \times B^3) \cong \ZZ$ (and primitive control $\wrd{yxY}$ has $0$ noncommuting $S_4$ pairs).
\end{proof}

\begin{remark}\label{rem:historical-band-tark}
In the archived Dataverse row \wrd{18nh\_00000601\_0} of \cite{DGdata}, the literal string \wrd{0034\_0\_1} under Spherogram~2.4.1 selects slots $(13,0)$ and $(0,0)$ on non-cofacial edges $30$ and $60$ of the stored $31$-row PD of $K_B$. Under the restricted conditional hypothesis that the archived encoding differed only by a permutation of the $31$ crossing rows and an optional reversal of knot orientation with a $+1$ half-twist face band, enumerating all $32$ cofacial ordered slot pairs (\wrd{relabel.py}) leaves three linking-zero pairs, of which $(19,0),(26,0)$ fails $\FF_3$ Fox coloring (dimension~$1 < 2$) and the two survivors $(22,0),(30,0)$ (\wrd{7858\_0\_1}) and $(28,2),(26,2)$ (\wrd{6a72\_0\_1}) both abut crossing~$29$ in a canceling Type~II bigon producing our row-$29$ smoothing. Because the upstream labeling history is unrecorded, we assert no equality with a historical disk, and Theorem~\ref{thm:link-601}(3) relies solely on our verified row-$29$ resolution and $Q$.
\end{remark}

\section{Marked quotients and meridional ranks at \texorpdfstring{$\Ksix$}{18nh\_00000601}}\label{sec:marked-601}

We now prove Theorem~\ref{thm:marked-601-groups} and establish the precise algebraic boundaries for meridional rank, tree presentations, and conditional band bounds at $K_{601}$.

\begin{proof}[Proof of Theorem~\ref{thm:marked-601-groups}]
First fix the boundary homomorphism on actual arcs. The relative handle description in Theorem~\ref{thm:link-601} gives
\[
 \pi_1(E_{601})\cong \mathcal K/\langle\!\langle\lambda_{601},U\rangle\!\rangle.
\]
Here $U$ denotes its free loop in the complement of the second component of $L$; the longitude relation comes from passing to zero surgery, and the other handle cores of index at least three impose no further relations. We specify the identification of the second component with the census diagram below.

On the $18$-arc census PD of $\Ksix$ \cite{DGdata}, sorting by incoming under-arc from the second crossing gives the zero-writhe signed over-arc tuple
\[
(-15, 6, -16, -11, 17, -7, 1, -4, 11, 13, 14, -3, 9, 10, -18, -1, 7, -14),
\]
with entries $k_i$ in crossing order. In increasing census direction, let $a_i$ be the inverse of the
positive meridian on the outgoing under-arc at crossing $i$.
Take $a_{18}$ as the based mark. Thus $\mu_{601}=a_{18}$. This sign converts the rule of Section~\ref{sec:chart-action} to $\mathcal{K} = \langle a_1, \dots, a_{18} \mid a_i = a_{|k_i|}^{\sgn k_i} a_{i-1} a_{|k_i|}^{-\sgn k_i} \ (a_0 = a_{18}) \rangle$. Assigning arcs $(7, 11, 15, 18)$ to $m_w = w \tau w^{-1} \in \Gsix$ with respective centers \wrd{ABCDBdCe}, \wrd{ABCDBdAedcba}, \wrd{ABCDCBACeBdAedcba}, and~$1$ propagates uniquely to all $18$ arcs, satisfies every crossing relation, kills the zero-writhe longitude word $\lambda_{601}$ (the reverse-order signed product, up to inversion and conjugation), and surjects onto $\Gsix$ because $\{S^j(w S(w)^{-1}) : |j| \le 2\}$ for those three nontrivial centers folds onto the five-petal rose of $F_5$, where $S = \Inn(a^{-1}b^{-1}) \circ P$. In particular, $\pi(a_{18})=m_1=\tau$ and $\mr(\Gsix, \tau) \le 4$.

\smallskip
\noindent\emph{Transport to the attaching curve.}
We give a finite check of the extra relation. This is needed even after an abstract marked group identification. Read the $36$ self-crossing visits of the second component of $L$ by increasing incoming edge number, skipping mixed crossings. Each visit has a mate, crossing sign and over/under flag. Starting at position zero, the following instructions transform this list into the reversed census list cyclically shifted left by $17$ positions (the original census visit order starts with incoming edge $1$ in the one-based data).
\[
\begin{array}{c|rrrrrrr}
\text{shift left}&0&22&10&6&25&3&27\\
\text{pass}&O&U&U&U&U&O&U\\
\text{signed mates}&-7,24&29,12,19&-9,28&-7,22&-33,12,-25&-21,-28&31,-8
\end{array}
\]
Read columns successively. After the cyclic shift, replace the run of $k$ over- or under-visits starting at zero, where $k$ is the number of mates listed. Delete those visits and their mates. Reinsert the $k$ visits first with mates at the indicated absolute positions in the new zero-based list and signs as displayed. Keep the remaining visits in order. To check validity, rotate the projection over for an overpass, exchanging under and over and preserving signs. With the pass removed, the two drawings have identical oriented crossing rotations on the connected open strand with two ends. Both full rotation systems have $20$ faces and the open one has $19-k$, by following successive sides of edges. Euler characteristic two certifies sphere drawings. The open drawing is determined by its rotations, by thickening and filling its disk faces. Each new pass has no self-crossing. Moving the old pass entirely below the sphere and replacing its simple projected arc by the new one is an isotopy in the lower ball relative to its ends, since both arcs are boundary-parallel there. Undo any rotation. Thus the instructions give a knot identification, with direction reversed. No assumption concerning the other component during these moves is required.

Pull the census images back in reverse order, using outgoing edge labels. On reversing the direction of traversal the $a_i$ are now positive meridians. For an underpass replacement the top-based meridians at the retained visits are unchanged. Propagate across the replaced arc by the crossing rule of Lemma~\ref{lem:chart-words}. For turning over, use region paths $d_F$ from the upper to the lower basepoint through face $F$, normalized by one reference path. An edge with faces left and right has positive meridian $d_Rd_L^{-1}$ viewed from above and $d_L^{-1}d_R$ from below (follow the two sides of its normal circle). Solve the former equations and use the latter, with any change of reference producing common conjugation. The program \wrd{attachment.py} checks every mate, rotation, face count, edge equation and crossing. In the initial link, each time $U$ goes under the second component use the transported label after the last self-visit of that component before the overpass. In traversal order on $U$, the signed product of these $24$ labels reduces in $F_5\rtimes_P\ZZ$ to $(1,0)$, as does the second component's zero longitude. Thus the arc map factors through a surjection $\pi_1(E_{601})\to\Gsix$. On both sides the map to $\ZZ$ is primitive with free kernel of rank five, by the bundle and by the presentation, respectively. Indeed the bundle projection induces an isomorphism on abelianization since a disk exterior has $H_1=\ZZ$, and the composite sends each positive link meridian to height one. Restriction therefore gives a surjection between the free kernels, an isomorphism by Hopficity. This identifies the actual boundary homomorphism with $\pi$, including the mark.

\smallskip
\noindent\emph{A second algebraic check.}
In the notation of \cite[Theorems~1 and~4]{Ya26}, remove the red handle and take the word pair of that source in a common basis. Compare it algebraically without using it to transport the census arcs. With $w_R=xyyXYXY$, $w_J=YXYxYXyxyyyxYY$, substitute $x=rpr^2$, $y=r^{-1}$ (inverse $r=Y$, $p=yxyy$). Write $P'=p^{-1}, R'=r^{-1}$. Free reduction gives $w_R=rp(R')^2P'(R')^2P'$. After cyclic rotation and cyclic reduction, respectively, we obtain
\[
 w_R\sim (R')^2P'(R')^2P'rp,\qquad
 w_J\sim\big((R')^3(P')^2rp R'P'R'p\big)^{-1}.
\]
For $x_j=r^j p r^{4-j}$, the inverse relator and mark become $x_1^{-1}x_5^{-1}x_6x_5^{-1}x_4$ and $x_2^{-1}x_4^{-1}x_5r$. Since conjugation by $r$ shifts indices, adjoining $x_1,\ldots,x_5$ and eliminating $p$ gives the free-by-cyclic presentation with return $\psi=(x_2,x_3,x_4,x_5,x_5 x_1 x_4^{-1}x_5)$. The basis map
\[
 L_*:(x_1,\ldots,x_5)\longmapsto (d^{-1}b,a,c,e,eb^{-1})
\]
has inverse $(x_2,x_5^{-1}x_4,x_3,x_5^{-1}x_4 x_1^{-1},x_4)$ and intertwines $\psi$ with $P$. In particular $L_*^{-1}(a)=x_2$. Sending $r$ to $T$ sends the displayed mark to $\tau$.

\smallskip
\noindent\emph{Free subgroups and the arc census.}
We detail how the finite certificates prove freeness. In coordinates $(v,h)$ the action on the vertices of the free Cayley tree is $x\mapsto vP^h(x)$. A list of reduced prefixes, including the empty prefix, cuts the tree along the edge entering each nonempty prefix. Color some cells by signed generators and a seed cell by zero. For each signed generator $g$ the certificate checks that $g$ sends every colored cell other than that of $g^{-1}$ into the color of $g$. A nonempty reduced word moves the seed by induction from right to left, proving independence. To see why the test is finite, check the root and both ends of every cut edge. Also check both ends of each edge $x\to xz$ ($z$ a positive letter) whose image path crosses a cut. For $g=(v,h)$ the path reads $P^h(z)$ from $g(x)$. For each occurrence of either direction of the cut label, match the directed cut, undo the preceding prefix and apply $g^{-1}$ to recover the only possible $x$. On every other edge both source and image colors are constant, including the uncolored state. This proves sufficiency of the endpoint test in \wrd{arc/verify.py}.

The certificates use permutations, common left translation of centers, and the common automorphism $R^{\pm1}$ where $R=\Inn(A)\circ (b,c,d,e,dA)$ and $A=a^{-1}$. Direct substitution gives $R^2=S$ so $R$ extends fixing $\tau$. Conjugating one mark by another or its inverse preserves the generated subgroup. The program checks these changes and expressions in both directions for each proposed basis. For membership and rank fold the based loops of the generating words, identifying equally labelled directed edges from the same vertex and their endpoints until deterministic. These folds preserve the represented subgroup, and a reduced loop in the resulting graph reads a reduced word. Thus return to the basepoint tests membership and the rank is the graph's first Betti number.

Use the crossings wholly supported in $I_1=\{1,\dots,8,14,\dots,18\}$ and $I_2=\{3,4,7,\dots,14\}$. There are respectively $13,10$ letters and $11,8$ relations. Single-occurrence eliminations retaining $(a_1,a_6,a_{15})$ and $(a_3,a_9,a_{11})$ respectively, followed by $10$ and $11$ pivot-fixing Nielsen substitutions in \wrd{arc/liftknot.py}, turn each last relator into a letter. The resulting groups $H_1,H_2$ are free of rank two. Their arcs have coordinates satisfying the relations and generating a free rank-two image by the preceding tests, so the restrictions are isomorphisms onto these images by Hopficity. In each piece the shared labels $3,4,7,8,14$ generate freely on $3,4,7$ by folding. The expressions for $8,14$ agree since the images of $3,4,7$ are independent. Every crossing lies in a piece, hence $\mathcal K=H_1*_{C_0}H_2$ with $C_0=\langle a_3,a_4,a_7\rangle\cong F_3$.

For a set $A$ of arc labels write $H(A)=\langle a_i:i\in A\rangle\le\mathcal K$. Its coloring closure $C(A)$ adds either under-arc when the other and the over-arc are present, iterating until stable. Each addition follows from a crossing relation, so $H(C(A))=H(A)$. Full coloring suffices for generation. We determine the converse failures as follows.

Take the closures of the seed sets in \wrd{arc/all.json}. They form an antichain of $72$ sets. In $67$ cases the seeds have independent images in $\Gsix$. In the other five, the core triple $(1,7,16)$ or $(3,7,11)$ already generates a whole piece by folding. Replace it by a basis of that piece and retain the extra seeds. Their combined images are again independent. The resulting ranks $3,4,5,6,7,8$ have multiplicities $4,2,2,34,28,2$. A group generated by $k$ elements surjecting onto $F_k$ is free on those elements by Hopficity. Thus $\pi$ is injective on these subgroups and on every subgroup they contain. All are proper since $\Gsix$ is nonfree (its abelianization is cyclic by the return matrix below, and it contains $F_5$).

Exactly $53{,}340$ subsets, including the empty one, lie below these $72$ sets under inclusion. The complement has $300$ minimal members of sizes $4,5,6,7$ with multiplicities $195,80,24,1$. They give just eight distinct coloring closures. In each, folding the available labels from $I_1$ gives $H_1$. Adjoin all of $I_1$ and fold the available labels from $I_2$ to obtain $H_2$. This proves generation for all $208{,}804$ members of the complement by inclusion. Hence the $72$ sets are exactly the inclusion-maximal sets of diagram arcs generating proper subgroups of $\mathcal K$.

For comparison, $284$ generating subsets have $C(A)$ smaller than the full diagram. They give $33$ distinct closures. Among \emph{all} nonfull coloring closures there are $66$ inclusion-maximal ones. Just $62$ belong to both maximal families. The other four maximal nonfull closures generate $\mathcal K$, and each of the ten remaining maximal nongenerating sets lies strictly inside at least one of those four. For example, $\{1,2,3,5,6,7,8,9,10,18\}$ is maximal nongenerating. Adding $4$ gives a closed generating set still missing arcs $11$ through $17$. To check the counts, encode subsets by $18$ bits, compute $C(A)$ by the crossing rule, and test containment in the $72$ sets. For either downward closed family, nongeneration or nonfull coloring, test maximality by all one-bit additions. For minimal generators use one-bit deletions. Only the $300$ minimal generating sets need a positive test, which explains why eight closures suffice.

The $124$ smaller charts in \wrd{arc/arc.json} cover every pair and triple. All pairs have rank two. Among the $816$ triples, $721$ have rank three, $54$ have a redundant entry, five further triples give a different arc pair's subgroup, and the remaining $36$ generate $H_1$ or $H_2$ ($17$ or $19$ cases). The last assertion about their meridians is checked below.

No free subgroup of $\Gsix$ has finite index. Otherwise its intersection with $F_5$ would be a nontrivial finitely generated normal subgroup of infinite index in a finite-rank free group, impossible by the finite-core description of covering graphs (the normal cover has a translate of a reduced circuit through every vertex). This establishes the infinite-index assertions in both groups. The kernel of $\pi$ acts freely on the Bass--Serre tree since it intersects all vertex conjugates trivially. Its quotient graph has edges $\Gsix/\pi(C_0)$, an infinite transitive set. The kernel is nontrivial by the longitude computation below. Thus there is a cycle and every edge lies on a cycle. A spanning tree with only finitely many extra edges would put every cycle in the finite union of the associated fundamental cycles. The graph is countable, so the free kernel has countably infinite rank.

For~(2), equip $\FF_5^4$ with the symmetric bilinear form
\[
B_5 = \begin{pmatrix}3&3&1&1\\3&3&2&0\\1&2&3&2\\1&0&2&3\end{pmatrix} \qquad (\det_\ZZ B_5 = -26 \not\equiv 0 \pmod{5})
\]
and send each arc $a_i$ to the reflection $v \mapsto v + B_5(z_i, v) z_i$ along the $18$ vectors $z_i \in \FF_5^4$ of norm $B_5(z_i, z_i) \equiv -2 \equiv 3 \pmod{5}$ verified in \wrd{crossing.py}, with entries in order
\[
\begin{array}{rrrrrr}
0021&2042&2024&2024&3013&1013\\
1000&0012&0212&0124&0100&0400\\
0324&0012&0010&0023&0023&0001
\end{array}
\]
(read each string as a column). Here $(z_7, z_{11}, z_{15}, z_{18}) = (e_1, e_2, e_3, e_4)$ is the standard basis. Every Wirtinger relation holds; any three reflections leave a nonzero common fixed vector in $\FF_5^4$, whereas $(e_1,\dots,e_4)$ have trivial joint fixed space, proving $\mr(\mathcal{K}, \mu_{601}) = 4$. Evaluating on $\lambda_{601}$ gives a non-identity matrix with columns $\wrd{3440},\wrd{4130},\wrd{0210},\wrd{0001}$ of order~$3$, so this representation does not factor through $\Gsix$. See \cite[\S1]{BKM22} for reflection quotients in bridge problems and \cite[\S2]{BKVV17} for diagram coloring. Compare Bhattacharjee's fixed-space bound for a meridian acting by a pseudo-reflection \cite[Lemma~2 and Corollary~3]{Bha}.

To prove $\mr(\Gsix/\Gsix''', \bar{\tau}) \ge 3$ (and hence $\mr(\Gsix, \tau) \in \{3,4\}$), set $\FF_{16} = \FF_2[z]/(1+z+z^2+z^3+z^4)$ and use the $x_i,r$ presentation above. Send $r=T=ba\tau$ to $s:v\mapsto v^4+z+z^2$ and $x_1$ to $v\mapsto zv$. Define $x_2,\dots,x_5$ by successive $s$-conjugation. The last return relation holds on all sixteen inputs (\wrd{arc/quotient.py}). Here $s^2(v)=v+1$, so $s$ has order four. The conjugates of this translation by powers of $x_1$ span all translations. Modulo translations, multiplication by $z$ and fourth powering generate the dihedral group $D_{10}$ of order ten, acting by inversion on the rotation subgroup. Thus the image is
\[
 Q_{160}=(\FF_{16},+)\rtimes D_{10}\ \leq\ \mathrm{A}\Gamma\mathrm{L}_1(\FF_{16}).
\]
Every rotation with nontrivial linear part lifts to order five, a reflection squares to a translation, and every translation squares to the identity. The maximum element order is five. The image of $\tau=x_2^{-1}x_4^{-1}x_5r$ is a nontrivial involution. The fiber image has order $80$. It lies in the affine subgroup with linear parts $\langle z\rangle$ and contains $x_1$ and all translations: by normality it contains the commutator of $x_1$ with $s^2$, translation by $1+z$, and its rotation conjugates. Thus it is metabelian, so $F_5''=\Gsix^{\prime\prime\prime}$ dies (the determinant computation below gives $\Gsix'=F_5$). Two involutions generate a dihedral group of order at most ten here. This proves the lower bound.

For each unordered triple of distinct arc labels, close the identity under right multiplication by its three images until the set stops growing. Compute the order for \emph{every} triple, including those of free rank three. For the rank, fold in every one of the $124$ charts containing that triple and check agreement. The array in \eqref{eq:arc-orders} gives the joint counts. The orders agree in the permutation calculation \wrd{images.py} and the affine calculation \wrd{semilinear.py}. The earlier \wrd{arc/quotient.py} skips the order test for triples of rank three. The $36$ rank-two triples mapping onto $Q_{160}$ require three ambient meridians in both groups, since two involutions cannot generate $Q_{160}$. All $544$ other surjections come from rank-three triples. None of the $580$ triples generates $\Gsix$.

\begin{equation}\label{eq:arc-orders}
\begin{array}{@{}lrrrrrr@{}}
\toprule
\text{Rank}\backslash\text{Order} & 2 & 4 & 8 & 10 & 160 & \text{Total}\\
\midrule
2 & 0 & 5 & 0 & 54 & 36 & 95\\
3 & 1 & 8 & 14 & 154 & 544 & 721\\
\midrule
\text{Total} & 1 & 13 & 14 & 208 & 580 & 816\\
\bottomrule
\end{array}
\end{equation}

In contrast, for the untwisted mark $T$ on $\Gsix$, let $H = \langle T, a T a^{-1} \rangle \le \Gsix$. Then $H$ contains $u_0 = (a T a^{-1})T^{-1} = a P(a)^{-1} = a c^{-1}$ and its translates $u_k = T^k u_0 T^{-k} = P^k(a c^{-1})$:
\[
u_0 = a c^{-1},\quad u_1 = c e^{-1},\quad u_2 = e b e^{-1},\quad u_3 = e b^{-1} d b e^{-1},\quad u_4 = e b^{-1} a^{-1} d b e^{-1}.
\]
Hence $H$ contains $u_0 u_1 = a e^{-1}$, $d' = u_2 u_3 u_2^{-1} = e d e^{-1}$, and $a' = d' (u_2 u_4 u_2^{-1})^{-1} = e a e^{-1}$, whence $(u_0 u_1)(a')^{-1} = (a e^{-1})(e a^{-1} e^{-1}) = e^{-1} \in H$. From $e \in H$ we recover $c = u_1 e$, $a = u_0 c$, $b = e^{-1} u_2 e$, and $d = e^{-1} d' e$, so $H = \Gsix$ and $\mr(\Gsix, T) = 2$ since $\Gsix$ is noncyclic. Likewise, on the metabelian quotient $\Gsix / \Gsix'' \cong \ZZ^5 \rtimes_{B_{\mathrm{ab}}} \langle \bar{\tau} \rangle$, where $B_{\mathrm{ab}} = S_{\mathrm{ab}}$ has characteristic polynomial $t^3(t - 1)^2 - 1$, both $I_5 - B_{\mathrm{ab}}$ and $([ba], B_{\mathrm{ab}}[ba], \dots, B_{\mathrm{ab}}^4[ba])$ have determinant $\pm 1$, so the $\bar{\tau}$-conjugates of $((ba)\tau(ba)^{-1})\tau^{-1}$ span $\ZZ^5$ over $\ZZ$, giving $\mr(\Gsix/\Gsix'', \bar{\tau}) = 2$ since the quotient is nonabelian. The tree presentations and $S_7$ separation of the five markings $g T$ are proved in Proposition~\ref{prop:five-lot-markings} below.
\end{proof}

\hypertarget{tree-convention}{}A \emph{word-labelled oriented tree} has one meridian generator $M_v$ per vertex and imposes $M_w = L_e M_v L_e^{-1}$ along each directed edge $e = (v, L_e, w)$; subdividing each multi-letter label $L_e$ right-to-left introduces defining extensions yielding an ordinary labelled oriented tree (compare Huck and Rosebrock \cite[\S1]{HR01}).

\begin{proposition}\label{prop:five-lot-markings}
Each of the five markings $g T$ of $\Gsix$ in Table~\ref{tab:lot-markings} admits an exact word-labelled oriented tree presentation of the listed vertex sizes, and none is equivalent to $\tau = a^{-1}b^{-1} T$ under $\Aut(\Gsix)$ up to conjugacy and inversion.
\end{proposition}

\begin{table}[ht]
\centering
\small
\caption{Word-labelled tree sizes and $S_7$ cycle-type $(3,3,1)$ homomorphism counts (out of $45{,}360$ total homomorphisms $\Gsix \to S_7$, where $\tau = a^{-1}b^{-1} T$ has count $25{,}480$ and $T$ has count $5{,}320$).}\label{tab:lot-markings}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Twist word $g$ in mark $g T$ & $c a^{-1}$ & $b a^{-1} e^{-1}$ & $a^{-1} e^{-1}$ & $b a^{-1}$ & $a$ \\
\midrule
Word-tree vertices & 9 & 31 & 147 & 127 & 68 \\
Subdivided single-letter vertices & 81 & 249 & 9119 & 6141 & 1609 \\
$S_7$ images of cycle type $(3,3,1)$ & 15400 & 15400 & 5320 & 5320 & 15400 \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For $y = c a^{-1}$ and $t = y T$, Stallings folding shows that $y_i = P^i(y)$ ($0 \le i < 5$) is a free basis of $F_5$ with $P^5(y) = y_4^2 y_2 y_1 y_0 y_1^{-1} y_2^{-1} y_3^{-1}$. Eliminating $y_1,\dots,y_4$ via $T = y^{-1} t$ and tracking running $y$-exponents with $M_i = y^i t y^{-i}$ rewrites the relation as $y = L$, where $L = M_{-1} M_0^{-1} M_1^{-1} M_3^{-1} M_5^{-1} M_7^{-1} M_6 M_4 M_2 M_1$; adjoining $(i, L, i+1)$ for $-1 \le i < 7$ around root $M_0 = t$ gives the $9$-vertex word tree ($81$ vertices after subdivision). For the other four markings $t=gT$ let $f$ be conjugation by $t$ in the indicated fiber basis. The rows below give basis words followed by pivots (equation number and letter).
\[
\begin{array}{c|l|l}
g & \text{basis}&\text{pivots}\\ \hline
 bAE & eaB,bC,bA,bAEdC,bAC&4e,2b,1a,5c,3d\\
 AE & ea,cDbE,cDc,cDbEdC,cDb&1a,2c,3e,5b,4d\\
 bA & aB,aC,c,aBdC,e&1d,2b,4c,5a,3e\\
 a & Bd,aDb,ac,b,Bde&1b,2c,3e,5d,4a
\end{array}
\]
Here \wrd{trees/check.py} certifies an explicit free basis $\phi$ of $F_5$ and an order of five single-occurrence letter pivots in the five equations $x f(x)^{-1} = M_x M_1^{-1}$ ($M_p = p t p^{-1}$); each pivot elimination multiplies the remaining equations by conjugates of the pivot (hence is a reversible Tietze transformation), ending in $x = L_x$ and suffix edges $(p, L_x, x p)$ of the sizes in Table~\ref{tab:lot-markings} (the empty subscript $1$ denotes the root). For clarity, cyclically reducing and rotating a left side requires conjugating the right side by the same word, by left multiplication of every subscript. Rotate a pivot to the front, inverting as necessary so it is positive. Given $yu=L$, a positive occurrence of $y$ after a current prefix $h$ in another row is replaced by $u^{-1}$ and the right side is prefixed by $hL^{-1}h^{-1}$. For $y^{-1}$ substitute $u$ and prefix $(hu)L(hu)^{-1}$. Apply the substitutions to earlier rows too. Once $x=L_x$ for each letter, adjoin definitions of all $M_p$ in order of increasing suffix length. Eliminating the fiber letters gives exactly the suffix tree, reversing the label for an inverse initial letter. For $g=b a^{-1} e^{-1}$, \wrd{trees/small.py} inverts the last pivot equation before rotation, giving $31$ and $249$ in the displayed basis. Rotating first in that same basis gives $35$ and $289$. The comparison giving $54$ and $603$ rotates first with basis $(eaB,bC,cDeaB,caB,bA)$ and pivots $(1a,2b,3c,4e,5d)$. These counts record the effect of the choices in the construction. Finally, enumerating $\mathrm{Hom}(\Gsix, S_7)$ in the two-generator presentation $(p, r)$ by taking one $r$ of each cycle type, weighting by its class size and trying all $p$ gives $|\mathrm{Hom}(\Gsix, S_7)| = 45{,}360$; precomposition by $\Aut(\Gsix)$, conjugation, and inversion preserve the number of homomorphisms mapping the mark to cycle type $(3,3,1)$, which is $25{,}480$ on $\tau$ and differs on every entry of Table~\ref{tab:lot-markings}.
\end{proof}

\begin{remark}\label{rem:conditional-rank-band}
The $816$ triples use distinct arcs of one diagram. Now let $L\le\mathcal K$ be generated by \emph{any three meridians}. By inverting entries if necessary, take all three to be conjugates of $\mu_{601}$, with repetitions allowed. Their images are conjugates of $\tau$ in $\Gsix$, so the computer-assisted Theorem~\ref{thm:marked-triples} gives freeness of $\pi(L)$. If its rank is three, the composite $F_3\twoheadrightarrow L\twoheadrightarrow\pi(L)$ is an isomorphism by Hopficity. For smaller image rank this argument does not establish injectivity. The separate diagram argument proves injectivity on every arc triple, including the $95$ with rank-two image. Whether $L$ is always free remains open for this knot. Compare \cite[Question~1.8]{BJW18}.

The meridian hypothesis is essential. Lift $T,aTa^{-1},\tau$ through $\pi$. By surjectivity such lifts exist, and the first two images already generate the nonfree group $\Gsix$ by the untwisted calculation above. Their images in $Q_{160}$ have order four, whereas $\tau$ has order two. Even a free image can conceal relations for arbitrary elements. The triple $\mu_{601},\lambda_{601},\mu_{601}\lambda_{601}$ has cyclic image and generates $\ZZ^2$ in $\mathcal K$. Indeed the peripheral elements commute, the longitude is nontrivial by reflection and has infinite order in the free kernel of $\pi$, and the meridian has infinite order in the quotient.

There is a conditional band consequence. A ribbon disk with $b$ saddles has $b+1$ minima. Its exterior is generated by their meridians, with inverses allowed according to orientation. If the disk group admits a marked epimorphism \emph{onto} $(\Gsix,\tau)$, the lower bound three from \eqref{eq:rank-separation} implies $b\ge2$. With the computer-assisted Theorem~\ref{thm:marked-triples}, the same inequality $b+1\ge\mr(\Gsix,\tau)$ gives $b\ge3$. In particular this applies to the fixed boundary kernel. For a factorization of the given $\pi$ through a disk quotient $q$ the condition is $\ker q\subseteq\ker\pi$. The reverse containment alone gives no such argument. No bound on the number of diagram intersections of a band follows here. Neither a new disk with unknown kernel nor general ribbonness is decided.
\end{remark}

\section{Three meridians in the disk group}\label{sec:marked-triples}

Here and through Section~\ref{sec:bounded} write $G=\Gsix$. Throughout the reduction, a meridian means a conjugate of $\tau$ in $G$, and a triple consists of three such meridians. We use $\mathcal U$ for a subgroup, reserving $U$ for the knot of Section~\ref{sec:intro}. We first specify the half-step used to compare centers of the same or opposite parity.

Let capital letters denote inverses in $F=F(a,b,c,d,e)$. Work inside
$F\rtimes_\beta\gen h$, with $hxh^{-1}=\beta(x)$. Images in basis order are
\[
 \beta=(b,c,d,e,dA),\qquad \beta^{-1}=(Ec,a,b,c,d),\qquad
 P=\beta^2=(c,d,e,dA,eB).
\]
Put $q=Ah$, $T=h^2$, $\tau=q^2=ABT$, $R=\inn(A)\beta$, $S=R^2$,
where $\inn(g)x=gxg^{-1}$. Use the index-two subgroup
\[
 G=F\rtimes_P\gen T=F\rtimes_S\gen\tau,\qquad m_x=x\tau x^{-1}\quad(x\in F).
\]
We measure height in powers of $q$, so $T$ and $\tau$ have height two.
Every conjugate of $\tau$ has this form by pushing powers of $\tau$
to the right.
Meridional rank minimizes the number of such conjugates generating as
a subgroup. Inverting any entries has no effect on the minimum.

\begin{theorem}[Computer-assisted]\label{thm:marked-triples}
Distinct centers give freely generating pairs of meridians. Every
triple of meridians in $G$ generates a free subgroup. If its rank is
two and it cannot be generated by two ambient meridians, it is conjugate
in $G$ to one of $\mathcal U=\gen{\tau,\w{ABCDEaCe}}$ and $q\mathcal U q^{-1}$.
The meridional rank of $(G,\tau)$ is four.
\end{theorem}

Freeness here refers to the subgroup. For example, the $36$ exceptional diagram triples in \eqref{eq:arc-orders} generate free groups of rank two that cannot be generated by two ambient meridians. The theorem allows repetitions and does not assert that the two alternatives are distinct. It is a computer-assisted result for this marked group only.

Boileau, Jang and Weidmann~\cite[Theorem~1.5 and Question~1.8]{BJW18}
give a dichotomy for prime knots with nontrivial JSJ decomposition
and ask about freeness below the bridge number for hyperbolic knots.
For other knot groups, Liu's preprint~\cite[Theorems B--C and \S2]{Liu26}
reports both free rank-two subgroups requiring three meridians and
nonfree triples. Its provenance statement limits the claim of human
verification to the pretzel example $P(3,3,3,6)$ in \S2.
For $K_{601}$ the open question is freeness of the subgroup generated by three arbitrary meridians in $\mathcal K$ itself. The free image in $G$ is the conclusion of Theorem~\ref{thm:marked-triples} used in Remark~\ref{rem:conditional-rank-band}.

\subsection*{Coordinates and proof strategy}
Section~\ref{sec:marked-601} gives the two-generator presentation and the change of basis $L_*$. In particular the old generators $x_1,x_2$ become $Db,a$, and the old marking $x_2^{-1}x_4^{-1}x_5T$ becomes $ABT$. In the earlier formal embedding \cite[Chapter~6]{BossVault}, read $\mathtt{gh}=h$ and $\mathtt{gq}=T^{-1}qT$. Then $h\,\mathtt{gq}^{-1}=Db$ and $T\,\mathtt{gq}^2T^{-1}=\tau$. The theorem requires a further argument beyond the interval proved there.

Write $d(x)=xS(x)^{-1}$. With one center at $1$ the height kernel of
the subgroup is generated by $S^jd(x)$, over all other centers and
all $j\in\Z$, by collecting $\tau$ powers. The centers
\[
 1,\quad\w{ABCDCBACeBdAedcba},\quad\w{ABCDBdCe},\quad\w{ABCDBdAedcba}
\]
give the full rose already for $|j|\le2$ by folding (\texttt{control.py}).
Here and below folding identifies equally labelled outgoing edges with
their endpoints and uses inverse edges. This preserves the based loop
subgroup, and the final graph reads it deterministically.
No finite-index subgroup of $G$ is free. Otherwise its intersection
with $F$ is nontrivial, finitely generated, normal and of infinite
index in a finitely generated free group. In the normal covering
graph a nontrivial cyclically reduced loop would occur at every vertex,
contrary to finiteness of the core. Thus the free-subgroup conclusion supplies the required lower bound.

The proof continues in the next three sections. First we build a level function whose boundaries separate at large levels. We use it to reduce a triple of meridians to ping-pong, fewer centers, or two exceptional edges meeting at a center. For the last case we construct finite lists of directions that also cover arbitrarily long words. Finite certificates for the remaining cases complete the proof. The computational assumptions and the preserved replay are described in Section~\ref{sec:verification}.

\section{Levels on the vertex set}\label{sec:levels}
Act on the vertices of the Cayley tree of $F$ by left translation and
$Q(w)=A\beta(w)$ for $q$. These permutations need not preserve edges.
For $s=\pm1$ put $Q_s=Q^s$, $\rho_s=Q_s(1)$, so $\rho_+=A,\rho_-=Ec$.
Write $[v]$ for all reduced words beginning with $v$, including $v$.
Set $A_+=A,A_-=E$ and $C_i^s=Q_s^i[A_s]$ for $i\ge0$. We have
\[
 Q(F\setminus[E])=[A],\qquad Q[A]=[AB],\qquad Q^{-1}[E]=[EcD].
\]
These identities follow by substitution, or the boundary test below
(\texttt{local.py}). Both families are decreasing.

\subsection*{Finite boundary test.}
Record an edge of changed membership by its longer endpoint, called
a cut. To find the cuts of the image of a set under $Q_s$, for each
old cut $p\to pc$ and each occurrence $\beta^{-s}(d)=rct$ over
signed letters $d$, toggle the edge from $Q_s(pr^{-1})$ in direction
$d$. Indeed the preimage path crosses the old edge in this orientation.
Both signs of $d$ account for both orientations, and parity detects
changed membership. Starting with $A_s$ gives the lists used below.

More generally let a finite prefix list containing $1$ color the vertices
by longest matching prefix. To test a condition on the two colors
at $x,g(x)$ with $g(x)=u\phi(x)$ affine, check $1$, the endpoints of
listed edges, and the following endpoints $x,xc$ for positive letters
$c$. For each target edge $(v,vt)$ and occurrence of $t$ or $t^{-1}$
after $r$ in $\phi(c)$ take respectively
\[
 x=g^{-1}(vr^{-1})\quad\text{or}\quad x=g^{-1}(vtr^{-1}).
\]
These are all possible changes of the color pair. Every component
left after cutting the indicated edges contains a tested vertex.

\subsection*{A length estimate.}
Let $B(w)$ sum weights of adjacent pairs from \texttt{inn1.json},
identifying a pair and its inverse. Let $B_0$ add the last-letter
weight, both zero on the empty word. All absolute weights are at most
$23$. We use
\begin{equation}\label{eq:drift}
 B_0(Rw)-B_0(w)\ge |w|.
\end{equation}
Here is the certificate algorithm (\texttt{proof.py}). Tokenize into
$Ce,Ec$ wherever possible and single letters elsewhere. Images of
legal adjacent tokens concatenate without cancellation, as is checked
on all pairs. After initial $A$ and some tokens remember the last input
letter $x$ and up to two final output letters $y$. The supplied potential
$H(x,y)$ has $100$ entries. Check for each first token $t$ that
$B(Q(t))-B(t)+H_{\rm new}\ge |t|$, starting with zero potential.
For each of $1060$ allowed transitions check
\[
 B(y\beta(t))-B(y)-B(xt)+H_{\rm new}-H_{\rm old}\ge |t|.
\]
Finally reducing $ya$ gives nonempty $z$ with
$B_0(z)-B(y)-B_0(x)\ge H_{\rm old}$. Summation proves
\eqref{eq:drift}. It excludes nontrivial $S$-fixed words and proves
uniqueness of the center of each meridian.

For $\beta^{-1}$ the double tokens are $aD,dA$. In each substitution
the two special pairs cannot overlap. The token check shows that
across a reduced concatenation $\beta^s$ cancels at most one letter
from each side. This bound concerns the substitution. For example,
$Q_-(1)=Ec$ but $Q_-(A)=1$. To compute $Q_-(w)$ first reduce $aw$,
then apply $\beta^{-1}$. For nonempty $w$ the reduction of $aw$ is
still a prefix of the reduction of $awt$ whenever $wt$ is reduced.

A safe common prefix $O_s(w)$ for $Q_s[w]$ is $Q_s(w)$ with its last
letter deleted if $w$ ends in $C,E$ forward or $a,d$ backward.
These are the only possible final letters of a left factor at
a cancelling substitution seam. Forward, the first letter of
$\beta(w)$ may cancel against the initial $A$. If nothing remains
of the predicted prefix, the assertion is vacuous.
Backward, $w=A$ gives the empty prefix. We also put $O_s(1)=1$.

For $D_s=sB$ we obtain the two estimates
\begin{equation}\label{eq:gain}
 \begin{aligned}
 D_s(Q_s(w))-D_s(w)&\ge |w|/2-94,\\
 D_s(O_s(w))-D_s(w)&\ge |w|/2-117.
 \end{aligned}
\end{equation}
For the negative sign apply \eqref{eq:drift} to $R^{-1}w$, whose length
is at least $(|w|-4)/2$. Removing two terminal weights and passing
from $R^s(w)=Q_s(w)\rho_s^{-1}$ to $Q_s(w)$ costs at most
$4\cdot23$, since $|\rho_s|\le2$ and each end edit changes at most
one pair weight. This gives $2+4\cdot23=94$ in either direction.
One further terminal deletion costs at most $23$.

At depth five the positive cuts are $ABCDEa,ABCDEC$, so we may start
with prefix $ABCDE$ forward and $E$ backward. After $34$ and $24$
prefix steps the pairs $(|w|,D_s(w))$ are $(349,5913),(577,5699)$.
Above $5500$ inequality~\eqref{eq:gain} gives unbounded growth since
$|w|\ge D_s(w)/23$. The nested sets therefore converge to single
ends $\omega_s$ fixed by $Q$, which extends to ends by bounded
cancellation. Define $\ell=0$ outside $[A]\cup[E]$ and
$C_i^s=\{s\ell>i\}$. The displayed cone identities give
$\ell(Qv)=\ell(v)+1$.

\subsection*{Separation of consecutive boundaries.}
Let $a_i$ be the minimum length of the common prefix of a cut endpoint
with $\omega_s$. Let $b_i$ maximize that length plus one off the ray
or plus zero on it. Use $[n]_s$ for the cone of the first $n$ ray letters.
The root lies outside each set and the ray crosses an odd number of cuts.
Thus
\[
 [b_i]_s\subseteq C_i^s\subseteq[a_i]_s.
\]
The substitution calculation in \texttt{tree.cpp} and \texttt{proof.py}
gives $b_i\le a_{i+1}$ through $i=59$ on both sides. Equality occurs
only for positive indices in $\{2,3,4,8,9,10,11\}$, where the adjacent
lists have disjoint cuts by \texttt{local.py}. To continue, use
$k=55$ forward and $45$ backward. Start with ray prefixes $v,u=vt$
of lengths $b_k,a_{k+1}$. The values $(|v|,|u|,|t|,D_s(t))$ are
\[
 (15766,19478,3712,68896),\qquad(26570,29869,3299,32526).
\]
Advance $u$ to $Q_s(u)$ minus its last letter and $v$ to the ray
prefix of length $|Q_s(v)|+3$. The first is an outer bound by the
seam estimate. For the inner bound, let $x$ lie outside $[v]$ and
let $p$ be its last common vertex with the ray. The path joining
the two divergent tails is reduced. Under $\beta^s$ at most one
letter cancels from each tail, so after translation the joining
geodesic passes within one edge of $Q_s(p)$. Hence the common image
prefix has length at most $|Q_s(p)|+1\le |Q_s(v)|+2$. The last bound
uses the seam from $p$ to $v$ along the ray. In the inverse case
$a$ followed by this ray is reduced, even when $p=1$. This proves
both containments at the next indices.

If $c\in\{0,1\}$ letters cancel on each side in $Q_s(v)\beta^s(t)$,
the beginning of the surviving suffix has moved back $c$ places and
$c$ letters of $\beta^s(t)$ have gone. Thus the next gap $t'$ is
$\beta^s(t)$ with $3+2c$ leading letters and one final letter removed.
Five leading deletions really occur, for instance at the $Ec$ seam
after nine letters on $\omega_+$ (\texttt{seams.py}). Relative to
$R^s(t)$ allow four more end edits for $\rho_s$ and its inverse,
hence ten in all. With two terminal weights and the inverse length
loss the cost is $2+12\cdot23=278$. Consequently
\[
 D_s(t')\ge D_s(t)+|t|/2-278\ge(1+1/46)D_s(t)-278.
\]
Both checkpoints exceed $13000>46\cdot278=12788$. The excess over
$12788$ grows at least geometrically, and $|t|\ge D_s(t)/23>565$
throughout. Thus $|\beta^s(t)|\ge |t|/2$ permits every deletion.
The new inner and outer containments bound $b_{k+1}$ from above and
$a_{k+2}$ from below, respectively. Iterating gives gaps tending to
infinity. In the replay, \texttt{rank/rebuild.py} replaces the
archived spot-check constants $255,12000$ in \texttt{proof.py}
by $278,13000$ on a disposable copy. The induction above supplies
the continuation beyond the sampled steps.

A jump of two levels across an edge would require a common cut in
consecutive lists, excluded by the separation or the short equality
tests. At any fixed distance the levels also differ by at most one
once one absolute level is sufficiently large, since the gaps tend
to infinity. Finally a cone with prefix on neither ray cannot meet
both initial cones. A level span greater than one would therefore
force it to meet $C_{i+1}^s$ and the complement of $C_i^s$ for some
$i,s$, making its prefix a ray prefix by the two containments.

\section{A reduction for arbitrary meridian triples}\label{sec:reduction}
For a center $x$ set $\lambda_x(v)=\ell(x^{-1}v)$ and
$D_x(I)=\{v:\lambda_x(v)\notin I\}$. For $I$ two consecutive integers
call its inverse image the strip. The action of $m_x$ adds two to
$\lambda_x$. Its positive and negative powers send the strip into
the corresponding upper and lower branches of $D_x(I)$. Pairwise
disjoint domains of this kind imply freeness by ping-pong. For two
domains one may conjugate a reduced syllable word to begin and end
in the same factor, using a further power to avoid cancellation,
and test on the other domain. Replacing $\tau$ by $q$ would lose
this argument. Indeed in the larger group the centers $1,cba,dcba$
generate with mark $q$ by the radius-one fold in \texttt{control.py}.
This gives only an upper bound for that marking in the larger group.

\subsection*{Projections.}
For $w\ne1$ let $a(w)$ be the unique integer such that $R^{-a(w)}w$
begins outside $A,E$, called a neutral initial. The cone rule gives
that $Rw$ begins with $A$ precisely when $w$ does not begin with $E$
(the rightmost $a$ cannot remove a surviving initial $A$ unless
$Rw=1$). Thus a missing transition would mean that the entire orbit
stays on one side. On the $A$ side choose $t_n\in\{b,c\}$ avoiding
cancellation after $R^{-n}w$. Both $Q^nt_n$ and
$wQ^nt_n=Q^n((R^{-n}w)t_n)$ converge to $\omega_+$. On the $E$
side reverse time. But the stabilizer in $F$ of either end embeds
in $\Z$ by the shift of a common tail (zero shift fixes a vertex).
It is preserved by $R$ since $Q$ fixes the end and conjugates left
translations by $R$. Then $S$ fixes it pointwise, contradicting
\eqref{eq:drift}.

Write $p_x(y)=a(x^{-1}y)$ and $N_x(y)=D_x(\{p_x(y)\})$.
Conjugation by $lq^j$, $l\in F$, takes centers to $lR^jx$ and vertices
to $lQ^jv$, shifting both projections and levels by $j$.
Normalize an ordered pair to $(1,w)$ with $a(w)=0$, and put
$z=w^{-1}$. In particular $z$ does not end in $a,e$.
For disjoint $D_x(I),D_y(J)$ with finite $I,J$ we necessarily have
$p_x(y)\in I$ and $p_y(x)\in J$. Indeed at least one of $w\omega_\pm$
concatenates without cancellation, giving vertices with unbounded
absolute $w$-level and root level zero. Reverse the order for the
other inclusion. Call a pair regular if its two $N$ sets are disjoint,
exceptional otherwise. Regularity is equivalent to constancy of
$\ell$ on $z[A]\cup z[E]$ by this projection rule.

\begin{lemma}\label{lem:pair-domains}
Order a pair so $p_x(y)\le p_y(x)$. There are disjoint two-level
complements $D_x,D_y$ such that one signed branch of $D_x$ has
constant $y$-level.
\end{lemma}
\begin{proof}
In normalized coordinates $z$ begins neutrally or with $A$. The first
case is immediate since $[z]$ has level zero. For the second, build
an increasing subtree from the edge to $A$ by adjoining the paths
of the $Q$-images of the previous edges and the spur from $Q(v)$
in direction $A$ whenever an edge leaves $v$ in direction $C$.
This contains all positive cuts by the substitution rule.

At the root only direction $A$ occurs, and at $A$ only $a,B$, since
$Q[A]=[AB]$. Elsewhere every direction $t\ne d$ on the new paths
pulls back toward some old vertex in direction
$\operatorname{first}(\beta^{-1}t)$. This finite check uses each
oriented segment of $b,c,d,e,dA$ and the spur on $C$
(\texttt{local.py}). The forbidden turns are distinct uppercase pairs
except $AD,BE$, together with $ac,Eb,Da$. Each pulls back to a pair
of distinct directions again forbidden. The connecting path between
the old vertices would contain this turn, proving exclusion by induction.
The turn $aB$ pulls back to a forbidden turn too, so occurs only at $A$.
Finally the two edges of a path labelled $Ec$ cannot both be positive
cuts. The middle directions $e,c$ would pull back through cuts in
directions $d,b$, then $c,a$, forbidden. Here each pullback uses the
single-letter images under $\beta^{-1}$, and neither intermediate
edge can be the initial cut.

At most one direction $A,E$ therefore leaves $z$ in this tree. For
$A$ choose root branches $[AB],[E]$, since $zAB$ would require
$aB$ away from $A$. For $E$ choose $[A],[EcD]$, since the third
edge would require $CD$ and at most one cut occurs on the first two.
If neither occurs use either choice. Thus one branch has constant
second level and the union takes at most two consecutive values.
Cover these by the second strip.
\end{proof}

This proves the pair assertion of Theorem~\ref{thm:marked-triples} by ping-pong.
In the triple reductions below, conjugating one entry by a power of
another is reversible and preserves the subgroup. Coincident entries
therefore reduce the problem to at most two ambient meridians.

\subsection*{All pairs regular.}
If $k$ sees distinct projections of $x,y$, the domains $N_x(k),N_y(k)$
lie in separate $k$-slices. Their disjointness and the projection rule
give $p_x(y)=p_x(k)$ and $p_y(x)=p_y(k)$. Thus at most one vertex
has a nonzero gap. If each gap has absolute value at most one, cover
the two projections at each vertex by a strip. The resulting disjoint
domains prove freeness.

Otherwise conjugate one neighbor by a power of $m_k$ to make the
gap zero or one in absolute value. For termination let $d_{xy}$ count
the maximum number of pairwise disjoint entire slices
$\{\lambda_w=t\}$ placing $N_x(y)$ and $N_y(x)$ strictly
on opposite sides. Each meets a fixed path joining the sets by the neighbor
bound. This finite count is invariant under common conjugation.
For a gap of at least two at $k$,
\[
 d_{xy}\ge d_{xk}+1+d_{yk}.
\]
Indeed a slice counted on the $x$ side avoids $N_k(x)$ and so lies
in the $k$-slice of $x$. It separates the opposite pair too, since
$N_y(k)\subset N_k(x)$. Do the same on the $y$ side and insert an
intermediate $k$-slice. Conjugation preserves both incident counts.
A decrease is needed only if all three centers remain distinct,
all pairs remain regular and another large gap occurs. It must be at
a different vertex, say $x$. Denoting the new counts by primes gives
\[
 d_{yk}=d'_{yk}\ge d'_{xy}+1+d'_{xk}=d'_{xy}+1+d_{xk}.
\]
Combining the inequalities yields $d'_{xy}\le d_{xy}-2-2d_{xk}$.
The sum of the three counts therefore decreases whenever this
reduction must continue.

\subsection*{Exactly one exceptional edge.}
Fix this pair with the domains of Lemma~\ref{lem:pair-domains}, keeping the
name $x$ for the vertex with a branch of constant $y$-level.
As long as the third center $k$ is regular to both, $p_k(x)=p_k(y)$
by the slice argument, giving a common $N_k$. If $p_x(k),p_y(k)$
fit the chosen strips, this gives three disjoint domains after shrinking
$N_k$ to a two-level complement. Otherwise $N_k$ lies in a single
outside slice at a pivot $i=x$ or $y$. Conjugate $m_k$ by $m_i^{-r}$
to put that projection inside by subtracting $2r$. If both pairs
stay regular, the new common domain is $m_i^{-r}N_k$ by equivariance
at $i$. Continued failure therefore alternates pivots.

Suppose this continues indefinitely. Discard an initial $y$-pivot
if necessary and start at $x$, using the current $k$. Put
$h_j=m_{i_0}^{r_0}\cdots m_{i_{j-1}}^{r_{j-1}}$,
$H_j=2\sum_{t<j}r_t$ and $\sigma_j=\sig(r_j)$.
Choose $u\in N_k$ initially and $v\in D_y$.
Then $u_j=h_j^{-1}u$ is in branch $\sigma_j$ of the pivot, and
$v_j=h_j^{-1}v$ in the other domain, on branch $-\sigma_{j-1}$ for
$j>0$, by pair ping-pong. Thus $h_jD_{i_j}$ separates $u,v$.
The $h_j$ are distinct by pair freeness. At fixed height $H_j$,
write $h_j=l_jq^{H_j}$ with $l_j\in F$. The separating sets are
left translates of two fixed sets of finite edge boundary, since
affine maps preserve finiteness of cuts. Only finitely many such
translations can cut the fixed path from $u$ to $v$, since translation
acts freely on oriented edges. Consequently $|H_j|\to\infty$.

Use the transported pivot $c_j=l_jR^{H_j}(i_j)$ on the original
vertices $u,v$, which stay a fixed distance apart. We have
\[
 \lambda_{c_j}(u)=H_j+\lambda_{i_j}(u_j),\qquad
 \lambda_{c_j}(v)=H_j+\lambda_{i_j}(v_j).
\]
The last strip value $\lambda_{i_j}(v_j)$ is bounded. Thus
Section~\ref{sec:levels} gives eventual difference at most one. Since
$u_j$ is outside and $v_j$ inside the pivot strip, the difference
has absolute value one. Hence $r_j=\sigma_j$, with $v_j$ at the
endpoint toward $\sigma_j$ and $u_{j+1}$ at the other endpoint.

At each late $y$-pivot, $v_j,u_{j+1}$ lie in the $x$-branches
$-\sigma_{j-1},\sigma_{j+1}$ and attain opposite $y$-endpoints.
A constant positive branch rules out a change from $-$ to $+$ among
successive $x$-signs. A constant negative branch rules out the reverse.
Thus the $x$-signs stabilize. The constant branch then always occupies
the same one of the two positions, fixing the $y$-signs as well.
Opposite eventual signs would keep $H_j$ bounded. A common sign $s$
remains.

\subsection*{Excluding the periodic tail.}
Each domain now attains both endpoints of the opposite strip.
Normalize in either order as before. If $z$ were off the rays,
$[z]$ would have span at most one and already attain both endpoints.
Then $z[A]\cup z[E]$ would lie within that strip, forcing the opposite
domain to have root level zero. Thus $z$ is on a ray, and the two
orders give opposite rays by their opposite projection differences.
Restart the common-sign tail at a pivot for which $z$ is on
$\omega_s$, applying the same normalization to its starting vertex.
The common level shift preserves the branch signs. The signed root
branch $D$ is $[A]$ or $[AB]$ for positive sign and $[E]$ or $[EcD]$
for negative, by the projection rule. The remaining ray suffix after
$z$ cannot start with this branch, since opposite levels there would
be unbounded.

Every two successive pivots now give the same forward map
$g=m_1^s m_{z^{-1}}^s$. The starting vertex must belong to $g^nD$
for every $n\ge0$, with
\[
 g(v)=Q_s^2(z^{-1}Q_s^2(zv)).
\]
For a common prefix $u$ of the current image form
$w=O_s^2(zu)$, $v=z^{-1}w$, $u'=O_s^2(v)$. When $w$ begins with $z$
and the intermediate inputs are nonempty, $u'$ is a common prefix
of the next image. Pair ping-pong gives $gD\subseteq D$, so for
nonempty $u$ the product $zu$ is reduced. Applying \eqref{eq:gain}
four times, retaining the first length term and paying one seam
weight each at $zu$ and $w=zv$, gives a total loss of at most
$4\cdot117+2\cdot23=514$. Thus
\[
 D_s(u')-D_s(u)\ge (|z|+|u|)/2-514.
\]
Write $K_0=|z|$, $L_0=|Q_s^2(z)|$. For $K_0=1200$ the two values of
$L_0$ are $1809,1711$. Moving out one letter changes $L_0-K_0$ by
at most five, since $|\beta^{2s}(c)|\le4$ for a letter $c$.
For $K_0\ge1200$ remove three letters from $Q_s^2(z)$ to obtain a
ray prefix. Indeed a single seam loss propagates to at most two
letters and the next seam costs one. This prefix gains at least
$K_0/2-2\cdot94-3\cdot23=K_0/2-257$ over $z$ in $D_s$, by the
untrimmed estimates. If $4\le L_0-K_0\le8$, the prefix extends $z$
by at most five letters, giving gain at most $115<1200/2-257$.
The excess starts above eight and cannot skip the entire forbidden
interval. Thus
\[
 L_0-K_0\ge3+(K_0/2-257)/23.
\]
The same two seams on $zu$ and the two trims together lose at most
six final letters of $Q_s^2(z)$, allowing two for the propagated
first trim and one for the second. Hence $w$ begins with $z$ and
leaves at least twelve letters for $v$. Starting with the defining
prefix of $D$, the gain is at least $86$ per step, already greater
than the possible initial deficit $2\cdot23$.

For $1\le K_0\le1200$, \texttt{cycle.py} uses the largest permissible
branch $D_0$ containing $D$ at each allowed prefix ($954,978$ cases).
It checks $Q_s^2(zD_0)\subseteq[z]$ by safe prefixes and reaches
$D_s(u)>25000$ in at most $11$ forward or $9$ backward recurrence
steps, counting from the chosen starting prefix. One prefix needs
a separate calculation. For $z=\w{ABCDEaDb}$ and $s=+1$,
\texttt{test8.py} pulls the cut of $[A]$ back through the inverse
map of $g^n$, using all signed occurrences in $\beta^{-4n}$.
It checks exclusion of the root and takes the common prefix of
all candidate cut endpoints. Extra candidates only shorten this
prefix. For $n=1,2,3,4$ the prefixes for $g^n[A]$ are respectively
$\w{Ac},\w{AcB},\w{AcB},\w{AcBaD}$. Start the recurrence with
$\w{AcBaD}$ only after the fourth image.

To continue indefinitely, $|u|\ge1087$ at the weight threshold.
For $K_0\le340$, the bound $|O_s(t)|\ge |t|/2-3$ gives
\[
 |w|-K_0\ge (K_0+|u|)/4-7-K_0\ge 9.75.
\]
Since the actual images stay in $D\subseteq D_0$, both $z$ and $w$
prefix the same inner image, so $w$ begins with $z$. For
$341\le K_0\le1200$ use the same six-letter bound as above.
The minima of $L_0-K_0$ over $200\le K_0\le1200$ are $85$ forward
and $89$ backward (\texttt{seams.py}). Thus $|v|\ge10$ in either
case, so $|O_s(v)|\ge2$ and the second outer step is defined. The gain is at least $1087/2-514>0$, preserving the
threshold and forcing unbounded prefix length. In every case this
contradicts a fixed vertex in all the images and finishes the reduction.

\section{Reducing two exceptional edges to bounded tests}\label{sec:bounded}
At a common vertex translate the center to $1$. Independently normalize
each other center $w$ to $R^{-a(w)}w=z^{-1}$. Exceptionality forces
a variation of level on $z[A]\cup z[E]$. Hence
\[
 \Zc=\{z\ne1:\ \text{$z$ ends outside $a,e$ and some cut endpoint
 begins with $zA$ or $zE$}\}
\]
contains every needed parameter, since paths through $z$ must meet a
cut. This is a necessary condition. We use $\Zc$ as an overestimate
and need no converse. Every parameter begins with $A$ or $E$, giving
the sign of the projection difference $p_w(1)-p_1(w)$ before
normalization. By a common power of $q$ and independent conjugations
by powers of $\tau$, the centers can be written
\[
 (1,x,y)=(1,z^{-1},R^\epsilon(t^{-1})),\qquad
 z,t\in\Zc,\quad \epsilon=0,1.
\]
Only the parity of the exponent difference remains. To reverse
the order at odd parity, apply $R^{-1}$ to both centers after the
swap, then $R^2$ to the new second neighbor. The latter operation
conjugates its mark by the root mark. Thus we may put a long arm
first. These changes preserve the subgroup up to automorphism and
preserve free generation. The common automorphisms used are generated
by inner automorphisms and conjugation by $q$.

\begin{lemma}\label{lem:triangle}
Suppose both pairs at $1$ are exceptional. Suppose also that there
are two-level complements $D_x,D_y$ such that each signed branch has
constant root level and each complement has root-level span at most
one. Then the triple freely generates, reduces to a pair, or can be
replaced by a triple with exceptional edges of opposite signs at a
common vertex.
\end{lemma}
\begin{proof}
Write $y'=S^ny$, $D_{y'}=Q^{2n}D_y$ with strip shifted by $2n$.
A coincidence gives the pair case. For a regular $xy'$, if $p_x(y')$
lies outside $I_x$, then
\[
 N_{y'}(x)\subseteq\{\lambda_x=p_x(y')\}\subseteq D_x^{\pm}.
\]
Hence it has a single root level $l$. Its disjointness from
$D_1(\{l\})$ forces $p_{y'}(x)=p_{y'}(1)$ and $l=p_1(y')$ by
the projection rule, contradicting exceptionality of $1y'$.
Thus $p_x(y')\in I_x$ and symmetrically $p_{y'}(x)\in I_{y'}$.
The complements are subsets of disjoint one-level complements.

If all translates are regular, the sets $Q^{2j}D_x,Q^{2j}D_y$
are pairwise disjoint, including self-comparisons by the span bound.
Use $D_x,D_y$ and the union of all their nonzero translates as the
three ping-pong domains. Otherwise there is a triangle of exceptional
edges. Direct each from the endpoint with smaller projection to
the one with larger projection. There are no ties by the cut condition.
Some vertex has both an incoming and an outgoing edge, since
a triangle has at most one source and at most one sink. Translate this vertex to $1$ and normalize its neighbors anew.
Their signs are opposite, so the opposite-sign and bounded tests below
suffice without iterating the triangle argument.
\end{proof}

\subsection*{Directions.}
Let $s$ be the sign of $z$ and $p$ its common-prefix length with
$\omega_s$. For $i\ge1$ with $b_{i-1}\le p<a_{i+1}$ put
\[
 d_i=\min\{|z|-b_{i-1},\, |z|+a_{i+1}-2p\}.
\]
For the center $z^{-1}$ choose strip $\{si,s(i+1)\}$. Its two
complementary branches are $z^{-1}(F\setminus C_{i-1}^s)$ and
$z^{-1}C_{i+1}^s$. At every depth $D\le d_i$ these lie in the
two cones on the first $D$ letters of
\[
 P_z=z^{-1},\qquad F_z=z^{-1}\omega_s.
\]
Indeed a path from $z$ to the first target must leave $[b_{i-1}]_s$,
and one to the second must reach $[a_{i+1}]_s$ by following the ray.
For the other parity apply $Q$. Use any certified depth, recording
zero if no positive depth is available.

\subsection*{Finite closure for arbitrary lengths.}
Start with both orientations of the segment $1$ to $\rho_s$. For an
oriented edge $(v,vc)$ include the path from $Q_s(v)$ labelled by
$\beta^s(c)$ and, for every $\beta^{-s}(d)=rct$, the paths labelled by
$\beta^s(r^{-1})$ and $\beta^s(r^{-1})d$. Reduce labels and retain
both orientations. This construction stays connected because the
root maps to $\rho_s$. The substitution rule places every cut in the
resulting subtree. In particular it contains the needed edge leaving $z$.

At depth $N$ store the edge letter and the first $N$ letters of
$v^{-1}$ and $v^{-1}\omega_s$. At a new origin $Q_s(v)b$ the full
words before truncation would be
\[
 b^{-1}\beta^s(v^{-1})\rho_s^{-1},\qquad b^{-1}\beta^s(v^{-1}\omega_s).
\]
If the stored inverse has length below $N$, compute directly using
the certified ray prefix. Otherwise require the lengths obtained
from stored prefixes after the left offset, before the right factor,
to exceed $N+|\rho_s|$ and $N$ respectively. One seam cancellation and
the right factor cannot affect the retained letters. This test includes
inverse words of length exactly $N$. The queue in \texttt{state.py}
closes with no shortfalls. Keep states with full inverse length,
neutral inverse initial and outgoing $A$ or $E$. The counts appear in Table~\ref{tab:directions}.
\begin{table}[htbp]
\centering\small
\caption{States and direction pairs in the finite closure.}\label{tab:directions}
\begin{tabular}{crrr}
\toprule Sign & Depth & States & Direction pairs\\\midrule
$+$&48&47680&6372\\
$-$&48&60940&2532\\
$+$&78&86630&11463\\\bottomrule
\end{tabular}
\end{table}
At depth $48$ the first directions are neutral and the second never
start $AB$ or $EcD$. Thus three letters suffice to force levels zero
and one of $-1,0,1$ respectively. The same tests on shorter parameters
of available depth at least three are in \texttt{geometry.py}. This
proves the branch hypotheses of Lemma~\ref{lem:triangle} for these arms.

\subsection*{Uniform depths.}
If $a_{j+1}-b_j\ge2D$ from $j=h_0$ onward, the intervals
$[b_{i-1}+D,a_{i+1}-D]$ for $i\ge h_0$ overlap and cover from
$P_0=b_{h_0-1}+D$ to infinity. Either inequality defining $d_i$
then gives at least $D$. For $p<P_0$ and $|z|\ge P_0+D$ it suffices
that $b_{i-1}\le p<a_{i+1}$, checked for all such $p\ge1$.
For $500<|z|<P_0+D$ with $p<P_0$, enumerate endpoints through
$h_0$, since $a_{h_0}\ge P_0$ and deeper paths agree with the ray
past the required divergence. A candidate shorter than $P_0$ on
such a deeper path already occurs along the path to a ray cut at
$h_0$, including the next letter. The finite comparisons in
\texttt{bounds.py} and Section~\ref{sec:levels} give Table~\ref{tab:depths}.
\begin{table}[htbp]
\centering\small
\caption{Depth guarantees for parameters of length greater than $500$.}\label{tab:depths}
\begin{tabular}{crrrl}
\toprule Sign & $D$ & $h_0$ & $P_0$ & Exceptions above length 500\\\midrule
$+$&48&38&437&none\\
$-$&32&23&476&none\\
$+$&78&41&779&20, maximum length 548\\\bottomrule
\end{tabular}
\end{table}

\subsection*{Opposite signs.}
For lengths at least $48$ and usable depths at least five, truncate
the directions at five letters. The two lists have $90,35$ distinct
words. For $-2\le j\le2$ no positive prefix is comparable with a
safe prefix of the $Q^j$-image of a negative cone, by iterating
$O_\pm$ in \texttt{geometry.py}. For larger shifts the levels in
$[-1,1]$ already give separation. Thus all translates in the proof
of Lemma~\ref{lem:triangle} are disjoint at either parity. This proves
freeness directly, irrespective of the third edge.

\subsection*{Partition certificates.}
Use the boundary test of Section~\ref{sec:levels} with one color per signed
generator, a nonempty seed and possibly unused cells. Each signed
generator must take every used cell except the inverse color to its
own color. A nonempty reduced word then moves the seed into the color
of its initial letter. In a mixed test normalize a long arm first.
Take as seed the entire union $X_D$ of its two direction cones,
possibly enlarged by shortening both prefixes. For the root and the
other mark check the four signed actions. Require both tips to occur
in the prefix list and each listed cell to have seed color exactly
when its prefix extends either tip. This includes every subdivision
inside the seed. Every nonidentity word of the pair then sends all
of $X_D$ outside $X_D$. The long mark's actual two branches are
contained in $X_D$, so every nonzero power sends its complement
into $X_D$. These two domains give free generation by ping-pong.
A certificate for an enlarged seed works for all refinements by
using that same enlarged seed throughout.

Assume a length exceeds $500$. For opposite signs the preceding
comparison applies unless the other arm has length below $48$ or
depth below five. For equal signs Lemma~\ref{lem:triangle} applies unless
the other depth is below three. After re-rooting, the opposite-sign
case or the bounded tests below apply directly. Thus there is no
recursion back to equal signs. For each short arm and parity, test
the sorted pairs of long prefixes from depth four onward, refining
only pairs without a successful ancestor. Table~\ref{tab:mixed} distinguishes
direction-table depth, configured seed limit, greatest successful
depth used, search attempts and verified certificates.
\begin{table}[htbp]
\centering\small
\caption{Mixed tests by sign of each arm. The last column counts successful certificates.}\label{tab:mixed}
\begin{tabular}{@{}ccrrrrrr@{}}
\toprule
\multicolumn{2}{c}{Sign} & & \multicolumn{3}{c}{Depth} & & \\
\cmidrule(lr){1-2}\cmidrule(lr){4-6}
Long & Other & Short arms & Table & Limit & Used & Attempts & Certificates\\\midrule
$+$&$-$&10&48&5&4&3140&3140\\
$-$&$+$&77&48&22&22&8575&8487\\
$+$&$+$&23&78&78&78&8874&7199\\
$-$&$-$&3&48&32&15&464&357\\\midrule
\multicolumn{6}{r}{Total}&21053&19183\\\bottomrule
\end{tabular}
\end{table}
All $1870$ unsuccessful attempts preceded successful refinements.
All four final uncovered counts are zero. Table depth is the
stored word length. The seed depth used is bounded by the arm's
available depth. For the twenty positive
exceptions to depth $78$ use the separate six-color test on all
$20\cdot23\cdot3=1380$ comparisons, one even and both odd orders.

As a check, their available depths range from $51$ to $75$. For
each long arm, each of the $23$ short arms and each parity, look up
the sorted pair of truncated directions in the successful $+,+$
stream for that shifted short arm. Among these $920$ long-first
cases the least matching depths are $4,5,6$ with multiplicities
$898,17,5$. The reverse odd order follows by the half-step adjustment
above. We retain all $1380$ direct certificates independently.

\subsection*{Bounded tests and the rank drops.}
Through length $500$, process the first cut list with $a_i>500$
\emph{inclusively} on each side. Its ray prefixes cover all deeper
lists. This gives $1223+112=1335$ parameters in \texttt{poolgen.py}.
For parity zero use unordered distinct pairs and for parity one all
ordered pairs, including the diagonal. The two universes have
$\binom{1335}{2}=890445$ and $1335^2=1782225$ rows. The direction
test compares shifts in $[-2,2]$ of the required parity at certified
depths of at least three. It separates $2551186$ of the $2672670$
rows, leaving $47902$ even and $73582$ odd. Of these $121484$ rows,
$121465$ pass six-color certificates on the original triple. The programs
\texttt{survey.cpp} and \texttt{mixed.cpp} search for partitions.
The separate verifier \texttt{ppcheck.cpp}, with the changes recorded
in \texttt{rebuild.py}, uses the endpoint test. Failure to find a
partition carries no mathematical implication.

The remaining $19$ are rows of this sweep, with no claim to count
all normalized meridian triples or conjugacy classes. For each row
$(\mathtt{U}j,a,b,p)$ of \texttt{cls} put $x=R^{-j}a,y=R^{-j}b$,
with $1$ representing the empty word. Write
$X=\w{ABCDEaCe}$. Folding in \texttt{finish.py} checks
\[
\begin{aligned}
 d(p),d(px),d(py)&\in\gen{S^iX:|i|\le12},\\
 d(p^{-1}),p^{-1}Xp&\in\gen{S^id(x),S^id(y):|i|\le11}.
\end{aligned}
\]
Conjugation by $p$ gives centers $p,px,py$. The first line puts
their marks in $\mathcal U$. The second puts both generators of $p^{-1}\mathcal U p$,
namely $m_{p^{-1}}$ and $p^{-1}Xp$, in $\gen{\tau,m_x,m_y}$.
Thus $p\gen{\tau,m_x,m_y}p^{-1}=\mathcal U$. Only positive membership
witnesses are used. There are twelve rows with $j=0$ and seven with
$j=1$. The four-color certificate in \texttt{pp.json} proves that
$\tau,X$ freely generate. Since $q^2=\tau$, undoing the common
automorphisms gives the two possibilities in Theorem~\ref{thm:marked-triples}.
We do not assert that they are distinct up to conjugacy in $G$.

Neither $\mathcal U$ nor $q\mathcal U q^{-1}$ can be generated by two ambient meridians. Recall the representation of Section~\ref{sec:marked-601}.
In $\mathbb F_{16}=\mathbb F_2[z]/(z^4+z^3+z^2+z+1)$ use
$T:r\mapsto r^4+z+z^2$ and $Db:r\mapsto zr$ (the first old generator).
Obtain the next four old generators by successive conjugations by
$T$, then change basis by $L_*^{-1}$. Here $T$ has order four with
$T^2:r\mapsto r+1$, while $\tau$ is an involution. The first two
old generators have multipliers $z,z^{-1}$. Their product is a
nonzero translation. Its conjugates by $Db$ span the additive group,
since $z$ has degree four. The fiber image therefore has order $80$,
and adjoining $T$ gives the affine semilinear subgroup $Q_{160}$ of order $160$
with dihedral complement of order ten. Enumeration in
\texttt{quotient25.py} checks the relations, maximum element order
five and image order $160$ already on $\mathcal U$. Two involutions generate
at most ten elements here, since the product generates a cyclic
subgroup of index at most two. Precompose by conjugation by $q^{-1}$
for the other group. Together with the initial
fold this completes the computer-assisted proof of Theorem~\ref{thm:marked-triples}. Indeed every reduced case gives a free subgroup, whereas $G$ itself is nonfree. Hence three meridians cannot generate $G$, and the four displayed centers suffice.\hfill$\square$

\section{Verification and reproducibility}\label{sec:verification}

Except for the additional checks of Remark~\ref{rem:conditional-rank-band} and the two maximal families, the comparison with \cite{TaData}, the supplementary counts in \eqref{eq:arc-orders} and the comparison of pivot orders, the finite diagram, triangulation and algebraic checks invoked in Sections~\ref{sec:seed-trace}--\ref{sec:marked-601} are executed offline by running \texttt{python3 -B verify\_h14.py} in the archived diagram evidence directory (requiring \texttt{Python~3.12+}, \texttt{SnapPy~3.3.2}, \texttt{Spherogram~2.4.1}, and \texttt{Regina~7.4.1}; the pure-Python scripts \texttt{charts.py}, \texttt{trace.py}, \texttt{relabel.py}, \texttt{fibers.py}, \texttt{arc/*.py}, and \texttt{trees/*.py} require only the Python standard library).

\subsection*{Dual cusp-matrix verification on simplicial maps}
On each pair of oriented ideal or partially Dehn-filled triangulations, canonical retriangulation is used solely to propose candidate triangulations, and Regina's \texttt{findAllIsomorphisms} enumerates exact combinatorial simplicial isomorphisms (giving smooth diffeomorphisms in dimension three). To guard against peripheral sign or transpose errors, every entry of Tables~\ref{tab:simplicial-maps} and~\ref{tab:rbg-triple} is computed from the SnapPea peripheral meridian/longitude edge-flux records (which sum to zero around each vertex-link triangle and negate across glued faces) by two independent exact integer routines that are required to agree identically:
\begin{enumerate}
\item \emph{Simplicial cup-product pairing (\wrd{simplicial.py}):} Pulls back the target cocycles by the tetrahedron face permutations and evaluates twice the antisymmetrized simplicial cup product on two consecutive edges of every oriented vertex-link triangle, dividing by the basis pairing $\pm 2$.
\item \emph{Spanning-tree loop periods (\wrd{periods.py}):} Integrates source and pulled-back target fluxes along a spanning tree of each cusp's vertex-link $1$-skeleton, subtracts vertex potentials to form fundamental loop periods with $\gcd = 1$ on $2 \times 2$ source minors, and solves $s = t M$ over $\ZZ$. Reading target fluxes with source triangle orientations introduces the orientation sign $e = \pm 1$ relative to ordinary cochain pullback, canceling the sign $e$ from transporting the oriented intersection form so that $\det M = e$.
\end{enumerate}
In \wrd{historical.py}, SnapPy's native \texttt{cusp\_maps()} API checks selected maps on the same triangulations, and intentional framing shears ($(\mu, \lambda) \mapsto (\mu, \mu + \lambda)$ on \wrd{N.tri} and $A(0,-)$) and exchange perturbations are verified to fail. For Figures~\ref{fig:belt-axis}, \ref{fig:link-77}, and~\ref{fig:dotted-kirby}, \wrd{diagrams.py} validates every crossing port order, cyclic edge label, component color, and orthogonal grid segment against the exact PD arrays and regenerates the four TikZ files in \texttt{source/figures/} byte-for-byte.

Run \wrd{python3 -B tark.py ARCHIVE} in the same directory for the separate literature comparison. It reads data from the pinned Zenodo ZIP, checks digest lists and compares the native diagram to $L$ by both peripheral calculations. No code from the archive is run.

\subsection*{Diagram checks, pivot orders and meridian triples}
For a short check of both maximal families and the examples in Remark~\ref{rem:conditional-rank-band}, run \wrd{corrections.py} with \wrd{seeds.json} beside it. The script folds both pieces for all $33$ nonfull generating closures and the full one. It takes the seed data and piece coordinates as inputs. Run \wrd{originals.py} on the archived rank and diagram ZIP to compare these inputs and check the $67+5$ freeness certificates. Neither test runs the unbounded reduction or the exhaustive endpoint computation.

For \eqref{eq:arc-orders}, run \wrd{semilinear.py} in the diagram evidence directory and \wrd{images.py} with the archived rank and diagram ZIP as argument. Its \texttt{-{}-rows} option gives the full table of $816$ triples. The permutation script uses the earlier fold routines and computes the image order before branching on rank. In the earlier \wrd{arc/quotient.py}, local $s$ denotes our $T$ and local $T$ denotes our $\tau$. The two calculations agree on the order and rank distribution. The separate comparison of pivot orders in Proposition~\ref{prop:five-lot-markings} uses \wrd{pivots.py} with the source digest set to this version and the same tree data.

The finite implication in Theorem~\ref{thm:marked-triples} relies on the full
coordinator replay of \texttt{rank/run.sh}, including the enumerators
and the endpoint checks in the instrumented \texttt{ppcheck.cpp}.
Use a fresh disposable copy with Python assertions enabled and C++17
compiled with \texttt{-UNDEBUG}. The readers assume well-formed
generated inputs. In particular, verify reduced words, token lengths,
distinct cell prefixes, root cells and color ranges before reuse.
Independent endpoint samples supplement the full run.

For the bounded sweep, index the ordered parameter list from zero.
Batch $k$ uses larger index $i\equiv k\bmod8$, in increasing order.
For each $j<i$ in order take $(i,j,0),(i,j,1),(j,i,1)$, then finish
with $(i,i,1)$, giving $3i+1$ rows. The runner checks and hashes each
batch before reusing \texttt{partition}. To recover the eight streams,
align the archived \texttt{nongate.txt} and \texttt{certs6.txt} by
ordered centers, index and parity. Remove only the explicit
\texttt{FAIL} rows matched to \texttt{cls} and compare each remaining
byte stream with its logged digest. This checks coverage separately
from the endpoint implications.

The preserved replay used Python~3.12.3 and GCC~13.3. Before compilation, \wrd{rebuild.py} modified a disposable copy so that the enumerators recorded successful partitions, the checker tested the mixed seeds and the gap tests used the conservative constants. The eight batches account for $2{,}551{,}186+121{,}465+19=2{,}672{,}670$ rows. Of the $19$ handled by folds, seven are even and twelve odd, a different split from the twelve and seven by representative. The four mixed streams and the fringe stream are additional. To compare the former, replace the leading word and parity by that word at even parity and its $R$-image at odd parity, retaining the rest of the line. Compare the fringe stream directly. The private record includes the thirteen digests, the syntax and alignment checks, and the locations of the external inputs. Only the last batch survives under the reused partition filename. The historical full run supplies the exhaustive direction and endpoint checks. Reconstructing the digests checks the correspondence of the streams and cannot replace that run.

\subsection*{Correspondence with existing Lean~4 formalizations}
We have no complete machine-checked proof of the geometric theorems here. The accompanying statement map maps every numbered definition, theorem, proposition, lemma, remark, equation, figure, and table of this manuscript to its exact verification tier:
\begin{itemize}
\item \begingroup\raggedright Algebraic properties of $(\GFib, \nu_n)$ in Proposition~\ref{prop:algebraic-bridge} and Remark~\ref{rem:presentation-vs-ribbon} match the locked Lean~4.34.1 specifications \texttt{SliceDisk\_\allowbreak KillGroup\_\allowbreak Trivial\_\allowbreak Stmt}, \texttt{Class4\_\allowbreak ClosedLattice\_\allowbreak AutInvariant\_\allowbreak Stmt}, \texttt{SliceDisk\_\allowbreak StableLetter\_\allowbreak And\_\allowbreak NonOneBand\_\allowbreak Stmt}, \texttt{PU\_\allowbreak MinusOne\_\allowbreak And\_\allowbreak AllN\_\allowbreak Dn\_\allowbreak ACTrivial\_\allowbreak Stmt}, and \texttt{Universal\_\allowbreak WordLOT2\_\allowbreak FibGroup\_\allowbreak Stmt} in \texttt{Frontier.\allowbreak FibSliceTower}.\par\endgroup
\item The $14$-relator Wirtinger surgery chart of $\mathcal{F}$, all primitive-height free rank-two epimorphism kernels $K_{-n}, K^+_{1+n}$ of $\Pi$, and the algebraic pullback shifts of $i$ and $f$ in Sections~\ref{sec:chart-action}--\ref{sec:mirror-proofs} match the nine targets of \texttt{Frontier.Review16MirrorDisks}.
\item In Section~\ref{sec:marked-601}, the knot rank follows separately from \texttt{Census601.\allowbreak rank\_\allowbreak and\_\allowbreak bridge} for a smooth knot represented by its code in either of the specified ways. The separate \texttt{Frontier.\allowbreak SliceAndBraid} cocycle inequality and projective representation do not supply the band argument, arc census or disk identification.
\item In the external ST16.7 development \cite[Chapter~6]{BossVault}, \wrd{rank\_meridian} gives the alternatives $3,4$ for the twisted mark, \wrd{rank\_square} gives two for the untwisted mark, and \wrd{meridianPair\_free} treats one specified pair. There is no Lean proof here of Theorem~\ref{thm:marked-triples}. The formal knot theorem and its bridge minima concern representatives of the specified diagram. Neither that theorem nor the finite image computation implies the result for all triples of conjugates of $\tau$ in the disk quotient.
\item Formalizing Theorems~\ref{thm:all-gluings}--\ref{thm:link-601} in Lean~4 against \texttt{PaperLib} would require smooth three- and four-manifold handlebody theory, Dehn surgery, Cerf and Laudenbach--Po\'enaru extension theorems, Waldhausen rigidity, Stallings and Miller fibration theorems, Sun--Zhao handlebody isotopy, and certified triangulation-to-smooth-manifold bridges.
\end{itemize}

\begingroup
\raggedright
\bibliographystyle{amsplain}
\bibliography{references}
\endgroup

\end{document}